\documentclass[11pt]{amsart}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmr.tex}{}{}
\fi
\usepackage{lmodern,amsmath,amsfonts,amssymb,amsthm,mathrsfs,mathtools}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,patterns,calc,decorations.pathreplacing}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\bookmarksetup{depth=2}
\hypersetup{pdftitle={Formation of singularities for the surface quasi-geostrophic equation}}
\definecolor{band}{RGB}{24,85,109}
\definecolor{marking}{RGB}{142,60,27}
\tikzset{every picture/.style={line cap=round,line join=round,>=Stealth,font=\small}}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lemma}[thm]{Lemma}
\theoremstyle{definition}

\newtheorem{remark}[thm]{Remark}
\numberwithin{equation}{section}

\newcommand{\norm}[1]{\left\Vert#1\right\Vert}
\newcommand{\abs}[1]{\left\vert#1\right\vert}

\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}

\newcommand{\To}{\longrightarrow}
\newcommand{\grad}{\nabla}
\newcommand{\lap}{\Delta}
\newcommand{\dd}{\,\mathrm{d}}

\newcommand{\U}{\mathcal U}
\newcommand{\cD}{\mathcal D}
\newcommand{\cK}{\mathcal K}
\newcommand{\cA}{\mathcal A}
\newcommand{\cM}{\mathcal M}
\newcommand{\cL}{\mathcal L}
\newcommand{\cN}{\mathcal N}
\newcommand{\cV}{\mathcal V}

\newcommand{\cI}{\mathcal I}
\newcommand{\cJ}{\mathcal J}
\newcommand{\sg}{\mathfrak j}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\id}{\mathrm{Id}}

\DeclareMathOperator{\supp}{supp}

\DeclareMathOperator{\sign}{sign}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Rea}{Re}

\DeclareMathOperator{\spec}{spec}

\title[Singularities for the SQG equation]{Formation of singularities for the surface quasi-geostrophic equation}
\author{Luis Silvestre}

\date{Preliminary version, December 2026}

\begin{document}

\begin{abstract}
We study the inviscid surface quasi-geostrophic equation with periodic boundary conditions.
We show that there is a smooth initial datum with zero average for which the solution develops a singularity in finite time.
The construction is based on the difference between the rate of growth of a small perturbation of a shear flow
and the rate at which the resulting velocity stretches a curve through the origin.
\end{abstract}

\maketitle

\noindent { \it \textbf{Note.}  This article was produced using AI. See Section \ref{s:ai-disclosure} for a detailed account of the procedure. }

\section{Introduction}

We consider the initial value problem for the surface quasi-geostrophic equation (SQG)
\begin{equation}\label{e:main}
\begin{aligned}
 \theta_t+u\cdot\grad\theta&=0,\\
 u&=\grad^\perp(-\lap)^{-1/2}\theta,\\
 \theta(0,\cdot)&=\theta_0.
\end{aligned}
\end{equation}
Here $\theta$ is a real valued function of time and two space variables. We take periodic boundary conditions in both variables, with period $2\pi$. We write $\T=\R/(2\pi\Z)$ and $\grad^\perp=(-\partial_2,\partial_1)$. We set the Fourier multiplier of $(-\lap)^{-1/2}$ equal to zero at the origin.

Our main result is the following.

\begin{thm}\label{t:main}
There is a function $\theta_0\in C^\infty(\T^2)$ with zero average such that the maximal time of existence $T_*$ of the smooth solution of \eqref{e:main} is finite. In particular,
\[
 \int_0^{T_*}\norm{\grad\theta(t,\cdot)}_{L^\infty}\dd t=+\infty.
\]
Moreover, we can take $\theta_0$ satisfying
\[
 \theta_0(-x)=\theta_0(x)<\theta_0(0)\quad\text{for every }x\ne0,
 \qquad
 \partial^\alpha\theta_0(0)=0\quad\text{for every }|\alpha|>0.
\]
\end{thm}

The solution of \eqref{e:main} is constant along the trajectories of the vector field $u$. Since $u$ is divergence free, the measure of every superlevel set of $\theta$ is constant in time. In particular, the average of $\theta$ and all its $L^p$ norms, including the $L^\infty$ norm, stay constant up to the time the solution blows up.

When $\theta$ is even, $u$ is odd and the origin stays fixed. Thus, in our example, all the derivatives of positive order of $\theta$ at the origin are zero as long as the solution is smooth. We will estimate the contribution to the derivative of the \emph{velocity} at the origin coming from outside a small disk. It is worth pointing out that our proof does not tell us where the solution first becomes singular.

\subsection{Some related results}

Constantin, Majda and Tabak \cite{CMT} pointed out a number of similarities between \eqref{e:main} and the three dimensional Euler equation. For example, the vector $v=\grad^\perp\theta$ satisfies
\[
 v_t+u\cdot\grad v=v\cdot\grad u.
\]
This is the same equation as the one for the vorticity in the three dimensional Euler equation. In either case the gradient of the velocity is given by singular integrals of $v$. The continuation criterion used in Theorem~\ref{t:main} is also in \cite{CMT}.

An interesting possibility suggested by the numerical computations in \cite{CMT} was the closing up of the angle of a hyperbolic saddle in the level sets of $\theta$. D. C\'ordoba \cite{Cordoba} ruled out a simple hyperbolic blow-up of this type. C\'ordoba and Fefferman \cite{CF} obtained a lower bound on the distance between two level curves under a semi-uniform collapse assumption. Here the saddle point that we take advantage of is in the flow of $u$. Already for one strip it is located in an open set where the scalar is constant. In passing from one strip to the next, both the difference of the values of the scalar and the length of the portion of the level curves under consideration tend to zero.

On the plane, Castro and C\'ordoba \cite{CC} observed that taking $\theta(t,x_1,x_2)=x_2\,v(t,x_1)$ leads to the De Gregorio equation for $v$. Chen, Hou and Huang \cite{CHH} proved finite time blow-up for this equation on the line with smooth initial data of compact support. See also Hou, Qin, Sire and Wu \cite{HQSW} for self-similar profiles. These examples have infinite energy and the scalar is unbounded in the second variable.

Kiselev and Nazarov \cite{KN} obtained arbitrarily large growth of high Sobolev norms by perturbing a stable shear flow. Jeong and Kim \cite{JK} proved strong ill-posedness in the critical space $H^2(\T^2)$, including norm inflation for smooth data. For Theorem~\ref{t:main} we need successively larger growth in a bounded time interval for a \emph{single} smooth initial datum.

The instability of a thin strip of constant temperature is particularly relevant to our proof. Held, Pierrehumbert, Garner and Swanson \cite{HPGS} pointed out that the growth rate for a filament of a given shape and amplitude is inversely proportional to its width. Juckes \cite{Juckes} studied the interaction of waves on the two sides of a strip. See also Hunter, Shu and Zhang \cite{HSZ} for the equations for two fronts. Harvey and Ambaum \cite{HA} studied the effect of an exterior strain and shear on this instability. Scott and Dritschel \cite{SD} observed numerically a succession of instabilities of thinner and thinner filaments in the evolution of a patch. In our construction all the strips are present at time zero, with very different amplitudes. Each one stretches the next while the perturbation of its own level sets stays small.

Friedlander and Shvydkoy \cite{FS} studied the spectrum of the linearized SQG equation and gave an example with unstable eigenvalues. Castro, Faraco, Mengual and Solera \cite{CFMS} used the instability of smooth vortices in their study of nonuniqueness with forcing and global smooth solutions without forcing.

The idea of superimposing layers is related to recent constructions for the incompressible porous media equation. See C\'ordoba and Mart\'{\i}nez-Zoroa \cite{CM} and Alp\"oge, Buckmaster and Coiculescu \cite{ABC} for the problem with a source, and Dai \cite{Dai} and Zheng \cite{Zheng} for the unforced equation. For a forced generalized SQG equation with a more singular velocity, see C\'ordoba, Dom\'{\i}nguez, Lucas-Manch\'on and Mart\'{\i}nez-Zoroa \cite{CDLM}. We wish to emphasize that the works \cite{CDLM,CM} predate the widespread use of AI to solve problems of this kind.

Let us point out a difficulty with superimposing layers for SQG\@. If we replace the gradient of the background by a constant $p$, the term $\U f\cdot p$, where $\U=\grad^\perp(-\lap)^{-1/2}$, has multiplier $i\xi^\perp\cdot p/|\xi|$. It can change the phase of an oscillation but leaves its amplitude unchanged. To get growth we will use the interaction of two different parts of the same layer.

\subsection{The main idea of the proof}

Let us start with a very simple observation. Assume $\theta$ depends only on the second variable $y$. The velocity will be of the form $(U(y),0)$. We can easily arrange that $\theta$ is identically one in a neighborhood of $y=0$ and
\[
 U(0)=0,\qquad U'(0)=1.
\]
In fact, we can take an even bump function decreasing on the positive half of the circle, constant near zero, then multiply by a constant and add a constant.

We would like to perturb this solution so that the derivative of its velocity at the origin becomes approximately
\begin{equation}\label{e:saddleintro}
 \grad u(t,0)\approx\begin{pmatrix}0&1\\ r&0\end{pmatrix},
 \qquad 0<r\ll1.
\end{equation}
If the matrix in \eqref{e:saddleintro} were exact and constant in time, the image of the horizontal vector $(1,0)$ under the linearized flow would be
\[
 \big(\cosh(t\sqrt r),\sqrt r\sinh(t\sqrt r)\big).
\]
Thus we would like to produce a perturbation which stays of about the same size for a time much longer than $1/\sqrt r$.

It turns out that we can perturb the shear by a wave of amplitude $r$ whose linear growth rate is comparable to a very small number $\mu$. The smallness of $\mu$ is obtained by choosing the wavelength of the perturbation very close to the endpoint of an interval of unstable wavelengths. We will take
\begin{equation}\label{e:balance}
 \mu=L^{-12},\qquad r=L^{-22},\qquad
 \frac{\sqrt r}{\mu}=L,\qquad \frac r\mu=L^{-10},
\end{equation}
where $L$ is a large number. The wave has about the same size for a time comparable to $1/\mu$. During this time the vertical displacement is very small and the increase in length of the line element is exponential in $L$. See Figure~\ref{f:wave}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.01cm,y=1.06cm]
\begin{scope}
 \clip (-5.35,-1.72) rectangle (5.35,1.72);
 \foreach \i in {-1,1} {
 \fill[band!16] plot[domain=-5.4:5.4,samples=130] (\x,{\i*(1.24-.25*cos(67*\x))})
 -- plot[domain=5.4:-5.4,samples=130] (\x,{\i*(.91-.25*cos(67*\x))}) -- cycle;
 \foreach \h in {.91,1.075,1.24}{
   \draw[band,thin] plot[domain=-5.4:5.4,samples=130] (\x,{\i*(\h-.25*cos(67*\x))});
 }
 }
 \draw[gray,densely dashed] (-5.35,0)--(5.35,0);
 \foreach \i in {-1,1}{
 \draw[marking,->,thick] (0,0)--({\i*1.28},{\i*.39});
 \draw[marking,->,thick] ({\i*1.28},{-\i*.39})--({\i*.27},{-\i*.082});
 \draw[->,thick,band] ({\i*2.1},{\i*.68})--({\i*3.55},{\i*.68});
 }
 \fill (0,0) circle(1.4pt);
\end{scope}
\node at (-3.45,.24) {$\theta=1$};
\node at (3.65,1.77) {$\theta=0$};
\end{tikzpicture}
\caption{The two regions where the scalar varies are drawn in blue. A wave which brings them closer together above and below the origin gives the desired sign in \eqref{e:saddleintro}. The two eigendirections of the velocity derivative are drawn near the origin. The size of the wave and the angle between these directions are exaggerated.}\label{f:wave}
\end{figure}

What do we gain by stretching a line in a region where the scalar is constant? We can place a second, much thinner, horizontal strip in this region at time zero. If the line element is stretched by a factor $R$, the width of the strip near the origin is divided by $R$, by incompressibility. Let $w$ be its initial width and $a$ its amplitude. The new strip will contribute an amount of order $aR/w$ to the derivative of the velocity. We can make this quantity large and still make $a/w^m$ very small for any fixed $m$. For example, for $R$ exponential in $l$ we take
\[
 w=\exp(-\sqrt l),\qquad a=H w/R,
\]
where $\log H=o(\sqrt l)$.

Now we want to repeat the construction. We have to put a wave on the second strip so as to stretch a third strip, and so on. There are two related difficulties.

First, at the time we want to use the instability of the second strip, the wavelength has to be comparable to $w/R$. Thus its initial wavelength has to be of order $w/R^2$. If we put in the wave with relative amplitude $r$ as in \eqref{e:balance}, its first derivative at time zero would have size of order
\[
 ar\frac{R^2}w=HrR .
\]
This is very large since $R$ is exponential in $l$ and $L$ will be a power of $l$. In particular, we cannot put the desired perturbation in at time zero, even though it seems so small at the time when we intend to use it.

We solve the equation for this perturbation backwards for part of the time. On an interval in which its wavelength varies very little, we get an extra factor $\exp(-cL)$ in the size of the wave. This factor compensates for \emph{any fixed number} of derivatives at the scale $w/R^2$, provided $l=o(L)$. As we go further back in time the wavelength changes appreciably and we have to go across the endpoint of the interval of instability. We will have to show that in doing so we lose very little of what we have gained.

Second, even if we know which wave to put on an infinite strip, we only have a finite region where the flow produced by the preceding strips is approximately linear. The ends of the strip, as well as the following strips, produce small errors in the velocity. There are waves growing much faster than the one we want to use. A small error in their initial values can completely change the evolution. We prescribe some of the components of the solution at a later time. For this reason we have to choose the initial values of all the strips simultaneously.

There is also a question of fitting all these constructions into a finite time interval. The equation for a strip of width $\delta$ and amplitude $a$, in units of its width, has a factor $a/\delta$ multiplying the velocity. At the time when we use the strip, this factor is approximately $H$. Thus, the time of order $L^{12}$ that we need for the increase in length amounts to a time of order $L^{12}/H$ in the original variables. We can make these times very small at every step after the first one, keeping $\log H=o(\sqrt l)$.

Let us explain how we know that at least one initial datum blows up. We consider a compact convex set of possible choices of the initial strips. If all the corresponding solutions of \eqref{e:main} were smooth up to a certain time $T$, we could use their flows to determine the effect of the exterior of each strip on its central part. Our construction in one strip would then give a new choice of its initial value. At a fixed point, consider the sum of the first $j$ strips at time $T$. Subtract its value at zero and omit a small disk around the origin in the integral for the velocity gradient there. We will show that the matrices obtained in this way are unbounded as $j\to\infty$. On the other hand these partial sums would all be transported by the same smooth flow. They would have uniformly bounded second derivatives and, by symmetry, zero gradient at the origin. A Taylor expansion then gives a bound for the integral independent of the radius of the disk. This is where we get a contradiction.

Here is how the proof is organized. In Section~\ref{s:setup} we state two propositions concerning a single strip. We use them in Sections~\ref{s:stretch}--\ref{s:fixedpoint} to prove Theorem~\ref{t:main}. We prove Proposition~\ref{p:first} in Section~\ref{s:nonlinear} and Proposition~\ref{p:one} in Section~\ref{s:finish}. It is only at the end of the proof of Proposition~\ref{p:one} that we obtain the smallness of the derivatives at time zero. We give a \hyperref[s:index]{list of notation} at the end of the paper.

\subsection{Statement of AI-use}

\label{s:ai-disclosure}

This paper was generated using AI over the course of a few days. Here, I describe how it was produced.

On the morning of December 11th, I was sitting in a lecture by Wojciech O\.{z}a\'nski in the Courant Institute. We were discussing the construction of a singular solution of the incompressible porous medium equation (IPM) with a smooth initial data. It is a proof that is also obtained as a superposition of layers of different scales. The linearized flow of each layer amplifies the next layer by a combination of two effects: the advection of the smaller layer by the background increases its frequency due to the obliqueness between layers, and the advection of the background by the new layer creates a favorable amplification term. I observed that the first of these two effects would be the same for the SQG equation, but the amplification term may not be as favorable. I wondered if we could use a similar construction to produce a singular solution to the SQG equation. I asked ChatGPT Astra 6.2 in Ultra mode to figure out if this construction could be worked out.

After approximately three hours, ChatGPT reported that the same mechanism did not work, and was not able to produce a proof. A few hours later, Astra 6.3 was released and I tried again for one more hour. It produced a convincing outline and an incomplete proof. The following day, I launched a swarm of Gemini Carbon agents to work out the details of the proposed construction. After several hours, it reported a finished proof. The paper was then written using ChatGPT, with instructions to include drawings and certain formatting guidelines. I asked the model to modify the wording of a few sentences.

The Lean verification was produced with Gemini Neon on Sunday December 13th. It took several hours. The code corresponding to this version of the manuscript is available at \url{https://github.com/luissilvestre/sqg-lean}.

The final proof turned out quite different to what I could have imagined in the first prompt. It introduces significant new ideas compared with the proof for the IPM equation. I claim no credit in coming up any of these ideas. I would welcome independent study of the argument and further work toward a more conceptual exposition. I am circulating this paper to inform the mathematical community of this new result. I have no intention to submit this paper for publication to a peer-reviewed journal.

\setcounter{tocdepth}{1}
\begingroup\small
\tableofcontents
\endgroup

\section{The problem in one strip}\label{s:setup}

Let us imagine for a moment that we know the motion of the first $j-1$ strips. We want to insert the $j$-th strip in a small neighborhood of the origin and estimate its effect on the motion of the $(j+1)$-st strip. In this section we state precisely the problem that we will solve for this purpose.

We will keep track of three different lengths. These are the width of the strip at time zero, its width at time $t$ and the length of the part of the strip where we can compare the solution with a perturbation of a shear. It will be convenient to measure lengths in units of the second one.

\subsection{The velocity}

We write $\U=J\grad(-\lap)^{-1/2}$ where $J(z_1,z_2)=(-z_2,z_1)$. In $\R^2$ the kernel of $(-\lap)^{-1/2}$ is $1/(2\pi |z|)$. Here and in all kernel formulas we use Lebesgue measure. We use Fourier series with the usual normalization so that the Fourier coefficient of a constant at zero is the constant itself.

Let $\varrho$ be an even function in $C^\infty_c((-1,1))$, with values in $[0,1]$, equal to one in $[-1/2,1/2]$. We choose it so that
\begin{equation}\label{e:gevrey}
 \|\varrho^{(n)}\|_\infty\le C^{n+1}(n!)^2.
\end{equation}
For example, we can use a primitive of a rescaling of $\exp(-1/(1-t^2))$ on $(-1,1)$, extended by zero. The estimate for the bump follows by applying the Cauchy estimate in a disk of radius $(1-|t|)/4$ and maximizing $r^{-n}\exp(-c/r)$.

We split off a part of the velocity using the operator
\begin{equation}\label{e:near}
 K_df=J\grad(G^{\rm cut}_d*f),\qquad G^{\rm cut}_d(z)=\frac{\varrho(z_1/d)\varrho(z_2/d)}{2\pi|z|}.
\end{equation}
We use this formula also on a torus, provided the square fits in a coordinate chart. On a cylinder we can also periodize this kernel. When we work in an orthonormal frame, the sides of the square are parallel to the vectors in that frame. Note that $K_df$ is divergence free. Cutting off the kernel of the \emph{velocity} in a square would cause a problem here.

We recall a few simple estimates. Denote by $k$ the periodic kernel of $\U$ and by $k_d=J\grad G^{\rm cut}_d$. Then, with $n=|\alpha|$ and $d<1/4$,
\begin{align}
 |\partial^\alpha k(z)|&\le C^{n+1}n!\,|z|^{-2-n},\label{e:k}\\
 |\partial^\alpha(k-k_d)(z)|&\le C^{n+1}(n!)^2(d+|z|)^{-2-n}.\label{e:kfar}
\end{align}
Here $|z|$ means the distance to zero on the torus. Indeed, periodize the Euclidean kernel, grouping opposite translates together. Away from the term at zero, on $|z|<1$, this gives a convergent series of analytic functions, since the first derivative decays like $|z|^{-3}$. The periodization gives the multiplier $iJ\xi/|\xi|$ at $\xi\in\Z^2\setminus\{0\}$, as one sees also by periodizing the gradient of the Gaussian in the heat kernel formula for $(-\lap)^{-1/2}$. The average is zero by oddness. This proves \eqref{e:k} and, using \eqref{e:gevrey}, also \eqref{e:kfar}.

We will use
\begin{equation}\label{e:riesz}
 \|K_d f\|_2\le C\|f\|_2,\qquad
 \|\U f\|_p\le Cp\|f\|_p\quad (3\le p<\infty).
\end{equation}
The first constant is independent of $d$, also in the plane or with just one periodic variable. By scaling we can take $d=1$ in the Euclidean multiplier. At low frequencies use oddness, and at high frequencies subtract the full Riesz transform and use the integrability of the first derivatives of the discarded kernel. We can restrict this bounded multiplier to the corresponding frequencies on any cylinder or torus. The second inequality is the usual Riesz transform bound, by the weak $L^1$ estimate, interpolation and duality.

\subsection{The parameters}

Fix $L_1$ sufficiently large. The common time interval is $[0,T]$, where $T=L_1^{12}$. We choose
\begin{equation}\label{e:scales}
 \begin{gathered}
 L_j=L_{j-1}^{5/4},\qquad Q_j=\exp((\log L_j)^2),\\
 H_1=1,\qquad H_j=Q_j H_{j-1},\qquad
 w_j=\exp(-\sqrt{L_{j-1}})\qquad (j\ge2).
 \end{gathered}
\end{equation}
We use the formula for $Q_j$ also when $j=1$. The number $H_j$ will measure the contribution of strip $j$ to the velocity gradient at time $T$, with a small disk omitted as explained in the introduction. Observe that $H_j\le Q_j^3$, since $\sum_{i\ge0}(4/5)^{2i}=25/9$.

For the moment let us fix any $j\ge2$. We drop the subscript $j$ and write
\[
 L=L_j,\quad l=L_{j-1}=L^{4/5},\quad Q=Q_j,\quad
 H=H_j,\quad H_p=H_{j-1},\quad w=w_j.
\]
Here and below $c,C$ are positive constants which may change from line to line. We write $f\asymp g$ when $cg\le f\le Cg$. We use $C_m$ for constants allowed to depend on an order of differentiation. All estimates are uniform in $j$ for $L_1$ large enough. If an estimate is asserted at each fixed order, the lower bound on $L$ for that estimate may depend on the order.

We use the following lengths and accuracy parameter
\begin{equation}\label{e:boxes}
 D=\exp(.001\sqrt l),\qquad D_*=D^{100},\qquad
 \cM=Q^{10000},\qquad d=\frac D{100\cM},\qquad d_1=\gamma/4.
\end{equation}
We will choose a small fixed $\gamma>0$ in terms of two fixed shear profiles. We use $\cM_1=Q_1^{10000}$ as well. The particular large powers used here are of little significance. The following comparisons will be useful throughout the paper. For any fixed $C,\epsilon>0$,
\begin{equation}\label{e:separations}
 L^C=o(Q),\qquad Q^C=o(D^\epsilon),\qquad
 \exp(C(\log Q)^2)=o(D^\epsilon),\qquad
 \exp(Cl)=o(\exp(\epsilon L)).
\end{equation}
In particular, a loss of a fixed power of $Q$ can be allowed in many of the estimates. We will be careful to indicate those in which a power of $L$ matters.

\subsection{The linear part of the exterior velocity}\label{s:frame}

Suppose for the moment that the velocity produced by the preceding strips near the origin is $M(t)z$, for some continuous trace free matrix $M$. Let $F$ solve $\dot F=MF$, $F(0)=\id$. Let us write
\begin{equation}\label{e:frame}
 \begin{gathered}
 g=|Fe_1|,\quad R=g(T),\quad \mathbf e=Fe_1/g,\quad \mathbf e^\perp=J\mathbf e,\quad O=(\mathbf e,\mathbf e^\perp),\\
 \chi=\mathbf e\cdot M\mathbf e,\qquad b_*=\mathbf e\cdot M\mathbf e^\perp+\mathbf e^\perp\cdot M\mathbf e.
 \end{gathered}
\end{equation}
The first vector in this orthonormal frame is tangent to the image of the horizontal axis. In particular, $\dot g/g=\chi$ and $\dot{\mathbf e}=(\mathbf e^\perp\cdot M\mathbf e)\mathbf e^\perp$. We set
\begin{equation}\label{e:coords}
 \binom{X}{Y}=\frac{O^tz}{\delta},\qquad
 \delta=\frac wg,\qquad a=\frac{Hw}R,\qquad
 \nu=\frac a\delta=H\frac gR,\qquad s=-\int_t^T\nu(u)\dd u .
\end{equation}
We denote transpose by a superscript $t$. Since $\det F=1$,
\[
 O^t F=\begin{pmatrix} g & \mathbf e\cdot Fe_2\\ 0&1/g\end{pmatrix}.
\]
Thus the distance between the images by $F$ of the lines $z_2=0$ and $z_2=w$ is exactly $\delta$, independently of the size of the upper right entry. At time $T$ a segment parallel to the strip, of length $w/R^2$ initially, has length $\delta(T)$. See Figure~\ref{f:stretch}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
 \begin{scope}[shift={(-3.7,0)}]
 \fill[band!11] (-2.4,-1.38) rectangle (2.4,1.38);
 \foreach \y in {-1.38,1.38}{\draw[band] (-2.4,\y)--(2.4,\y);}
 \draw[gray,densely dashed] (-2.5,0)--(2.5,0);
 \fill[marking!26] (0,0) rectangle (.22,1.38);
 \draw[marking,thick] (0,0) rectangle (.22,1.38);
 \draw[<->] (-1.95,.04)--(-1.95,1.34) node[midway,right] {$w$};
 \fill (0,0) circle (1.3pt);
 \draw[marking] (.11,-.04)--(.11,-.38)--(.61,-.71)
      node[below right,inner sep=1pt] {$w/R^2$};
 \node[above] at (0,1.47) {$t=0$};
 \end{scope}
 \draw[->,thick] (-.85,0)--(.85,0) node[midway,above] {$F(T)$};
 \begin{scope}[shift={(3.7,0)}]
 \fill[band!11] (-2.4,-.55) rectangle (2.4,.55);
 \foreach \y in {-.55,.55}{\draw[band] (-2.4,\y)--(2.4,\y);}
 \draw[gray,densely dashed] (-2.5,0)--(2.5,0);
 \filldraw[fill=marking!26,draw=marking,thick] (0,0)--(.55,0)--(1.18,.55)--(.63,.55)--cycle;
 \fill (0,0) circle (1.3pt);
 \draw[<->] (-1.95,.035)--(-1.95,.515) node[midway,right] {$w/R$};
 \draw[marking] (.275,-.04)--(.275,-.38)--(.775,-.71)
      node[below right,inner sep=1pt] {$w/R$};
 \node[above] at (0,1.47) {$t=T$};
 \end{scope}
\end{tikzpicture}
\caption{The change of scale in the linear flow. We use the moving frame to draw the picture on the right. The two shaded quadrilaterals have the same area. The base and height on the right are equal even if the parallelogram is very slanted.}\label{f:stretch}
\end{figure}

In the coordinates \eqref{e:coords} the operator $\partial_t+Mz\cdot\grad_z$ becomes
\begin{equation}\label{e:affine}
 \cA=\partial_t+(2\chi X+b_*Y)\partial_X .
\end{equation}
Indeed, the angular velocity cancels the lower left entry of $O^tMO$, and the change of scale adds $\chi$ to both diagonal entries. The fact that there is no $\partial_Y$ in \eqref{e:affine} will be particularly useful.

Here are the assumptions we make on $M$. There are constants $c,C>0$ and a small $\tau>0$, independent of $j$, such that
\begin{align}
 |M|&\le C H_p,\qquad e^{cl}\le R\le e^{Cl},\qquad
 \sup_{0\le u\le t\le T}g(u)/g(t)\le L,\label{e:old}\\
 \chi&\asymp H_p/l^{11},\qquad b_*\asymp H_p
 \quad\text{for }T-\tau l^{12}/H_p\le t\le T. \label{e:lastold}
\end{align}
On this last interval we are also given a Lipschitz function $b_0$ satisfying
\begin{equation}\label{e:nominal}
 |b_*-b_0|\le 2\exp(-l^{1/10}),\qquad
 |\dot b_0|\le C H_p^2/l^{22}.
\end{equation}
We use $b_0$ only for an estimate on a linear equation. The velocity in \eqref{e:affine} uses $b_*$.

It follows from \eqref{e:old}--\eqref{e:lastold} that $g/R\le1$, and that it is exponentially small in $l$ before the last interval. Indeed, if $t_*$ is the left endpoint of that interval, then $g$ is increasing from $t_*$ to $T$ and $g(t_*)/R\le e^{-cl}$ by integration of $\chi$. For $t<t_*$ we have $g(t)/R\le Lg(t_*)/R$. In particular $\nu\le H$. We have $|\log\delta|+|\log a|\le Cl$ and $g\ge L^{-1}$.

We will compare solutions on rectangles in the physical variables defined by
\begin{equation}\label{e:rect}
 \begin{split}
 B_*(t)&=\frac{g(t)^2}{R^2}+\int_t^T\frac{g(t)^2}{g(u)^2}(2+2Q^{100})\dd u,\\
 \Omega_\xi(t)&=\{z: |X|<\xi B_*(t),\ |Y|<\xi\}.
 \end{split}
\end{equation}
We have $1/2\le B_*\le Q^{500}$. For the lower bound observe that $\dot B_*=2\chi B_*-(2+2Q^{100})$ and $B_*(T)=1$. The upper bound follows from \eqref{e:old}. We take $\xi\le 2D_*$. In particular all the rectangles lie well inside the local coordinate chart.

\subsection{A change of time and horizontal variable}\label{s:times}

The number $\lambda_f$ below is bounded above and below by positive constants. It depends on $L$ and will be determined in Section~\ref{s:spectrum}. Set
\begin{equation}\label{e:phase}
 \lambda(t)=\lambda_f R^2/g(t)^2,\qquad x=\lambda(t)X .
\end{equation}
Thus $\cA x=\lambda b_*Y$. This has the advantage that the horizontal variable $x$ can be made periodic. In the time variable $s$, the horizontal frequency corresponding to $\exp(ikx)$, in units of the width of the strip, is $k\lambda$.

Let $t_0$ be the time when $\lambda=Q^{3000}$. There is exactly one such time, in the interval of \eqref{e:lastold}. Put $s_0=s(t_0)$. On $[0,t_0]$,
\begin{equation}\label{e:tinyself}
 \nu\le C Q^{3-1500}.
\end{equation}
On $[s_0,0]$, define
\[
 B=b_0/\nu,\qquad \widehat B=b_*/\nu,\qquad \eta=-\lambda_s/\lambda .
\]
In this interval we have
\begin{equation}\label{e:rates}
 \nu=H\sqrt{\lambda_f/\lambda},\quad
 B\asymp\frac{\sqrt\lambda}Q,\quad
 \eta=\frac{2\chi}\nu\asymp\frac{\sqrt\lambda}{Q l^{11}},\quad
 -B_s\asymp\eta B,\quad
 |\widehat B-B|\le e^{-l^{1/10}/2}.
\end{equation}
For the fourth estimate use $|\dot b_0|/b_0\le C H_p/l^{22}=o(\chi)$. We deduce by integration that $|s_0|\asymp Q l^{11}$. On any terminal interval of length at most $L^C$,
\begin{equation}\label{e:freeze}
 |\lambda-\lambda_f|+|\lambda_s|+|\widehat B|+|B|
 \le L^{C'}/Q
\end{equation}
for some fixed $C'$ depending on $C$.

We divide the interval $[s_0,0]$ in two. We write
\begin{equation}\label{e:intervals}
 \begin{gathered}
 \mu=L^{-12},\qquad h=\lambda_f\mu,\qquad r_0=L^{-22},\qquad r(s)=r_0 e^{hs},\\
 S=(\log Q)^2/h,\qquad s_e=-S,\qquad
 \cI=[s_0,s_e],\qquad \cJ=[s_e,0].
 \end{gathered}
\end{equation}
On $\cI$ the wave will be very small, even compared to any inverse power of $Q$. On $\cJ$ we use \eqref{e:freeze}. It is on the last part of $\cJ$ that the increase in length described in the introduction takes place.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
 \draw[thick,->] (0,0)--(12.65,0);
 \foreach \timepos/\timeabove/\timebelow in {0/0/{},4/{t_0}/{s_0},8.45/{}/{-S},12.2/T/0}{
  \draw[thick] (\timepos,-.095)--(\timepos,.095);
  \node[above] at (\timepos,.09) {$\timeabove$};
  \node[below] at (\timepos,-.09) {$\timebelow$};
 }
 \draw[band,very thick] (4.08,0)--(8.37,0);
 \draw[marking,very thick] (8.53,0)--(12.12,0);
 \node at (2,.39) {$\nu\ll 1$};
 \node[band] at (6.23,.39) {$\cI$};
 \node[marking] at (10.34,.39) {$\cJ$};
 \node[font=\footnotesize] at (2,-.88) {Initial preparation};
 \node[font=\footnotesize] at (6.23,-.88) {Changing wavelength};
 \node[font=\footnotesize] at (10.34,-.88) {Growing wave};
 \draw[dashed,gray] (4,-.59)--(4,-1.09);
 \draw[dashed,gray] (8.45,-.59)--(8.45,-1.09);
\end{tikzpicture}
\caption{The times above the line are in the variable $t$, and the ones below it in the variable $s$. In physical time both $\cI$ and $\cJ$ fit inside the last interval of \eqref{e:lastold} for the preceding strip. The lengths are not drawn to scale.}\label{f:time}
\end{figure}

\subsection{What we need to construct}\label{s:localstatement}

In addition to $M$ and $b_0$ we are given two odd vector fields $V_0,V_1$ in the variables $(X,Y)$. They are continuous in $t$. Put $R_b=D Q^{1000}$. On the square $|X|,|Y|\le 2 R_b$, for every multi-index $\alpha$, $n=|\alpha|$, assume
\begin{equation}\label{e:givenfields}
 \begin{split}
 |\partial^\alpha V_0|&\le D^{-9/10} C^{n+1}(n!)^2d^{-n},\\
 |\partial^\alpha V_1|&\le e^{-c_1 L} C^{n+1}(n!)^2.
 \end{split}
\end{equation}
The constant $c_1$ can be any small positive constant. The fields are velocities divided by $\delta$. The first includes the part of the velocity of this same strip left over after subtracting the operator $K_d$. The second comes from the subsequent strips.

\begin{prop}\label{p:one}
Under the assumptions \eqref{e:old}--\eqref{e:nominal} and \eqref{e:givenfields}, for $L$ sufficiently large, there is a centrally even scalar $W(t,X,Y)$ on $|X|,|Y|<R_b/10$ with the following properties.
\begin{enumerate}
\item $0\le W\le1$, $W=1$ for $|Y|\le4\gamma$, and $W=0$ for $|Y|\ge3$. On $\Omega_{3D}$ we have $|\grad_{X,Y}W|\le Q^{100}$ and
\begin{equation}\label{e:one}
 \left|\cA W+(\nu K_d W+V_0+V_1)\cdot\grad_{X,Y} W\right|\le e^{-2\cM}.
\end{equation}
Also
\begin{equation}\label{e:drift}
 \int_0^T\sup_{\Omega_{3D}\cap\{|Y|\le 3\gamma\}}
 |(\nu K_d W+V_0+V_1)_2|\dd t\le\gamma/4 .
\end{equation}
\item There is a smooth even function $q^0$ with values in $[0,1]$ in the initial physical variables, supported in $|z|<R_b w$, zero for $|z_2|\ge3w$ and equal to one in $|z|\le 3\gamma w$. On $\Omega_{2D}(0)$ we have
\[
 \abs{q^0(z)-W(0,z_1/w,z_2/w)}\le e^{-2\cM}.
\]
For any fixed integer $m$ we can require
\begin{equation}\label{e:initialbounds}
 w^i\|D^i q^0\|_\infty\le C_i,\qquad 0\le i\le m,
\end{equation}
when $L$ is large enough depending on $m$. At every order $i$ we have a bound possibly depending also on $L$.
\item Let
\[
 A(t)=D_{X,Y}(K_d W)(t,0)=
 \begin{pmatrix}\alpha&\beta\\ \zeta&-\alpha\end{pmatrix}.
\]
Up to $s_e$, $A$ differs from a fixed matrix $\left(\begin{smallmatrix}0&\beta_0\\0&0\end{smallmatrix}\right)$, $\beta_0>0$, by at most $C_n Q^{-n}$ for any fixed $n$. On $\cJ$,
\begin{equation}\label{e:matrixwave}
 c\le\beta\le C,\qquad
 |\alpha|\le C r+L^{-100},\qquad
 cr-L^{-100}\le\zeta\le Cr+L^{-100}.
\end{equation}
We have $|\partial_s A|\le C L^{-22}$ for $-2\tau L^{12}\le s\le0$.
\end{enumerate}
The scalar $W$ is continuous, with bounded first derivatives on each of the three time intervals in Figure~\ref{f:time}, and \eqref{e:one} is required away from the joining times. On any compact set of the given histories we can make the choices so that $q^0$ and $A$ depend continuously on them, in $C^\infty$ and $C([0,T])$, respectively.
\end{prop}

All topologies for the given histories are uniform in time. For the vector fields we use uniform convergence of every spatial derivative. The constants $c,C$ in \eqref{e:matrixwave} and the bound on $\partial_s A$ can be fixed in terms of the shear alone, before choosing the constants in \eqref{e:old}--\eqref{e:nominal}. This will be clear from the proof.

Let us explain the different sizes of the errors in this proposition. For fixed $c_1>0$ and large $L$ we have
\[
 e^{-2\cM}\ll e^{-c_1 L}\ll D^{-9/10}\ll L^{-100}.
\]
The last number is small enough for the estimate on the matrix. It would be much too large as an error in the equation. Indeed, if we estimate the difference between two solutions by an energy inequality using only the bound on $\grad W$, we may lose an exponential of a power of $Q$. In Section~\ref{s:localization} we make this comparison on about $\cM$ successively smaller rectangles. The distance between two consecutive boundaries has to be larger than the size $d$ of the kernel, in units of the width. This explains both the choice of $d$ and the accuracy required in \eqref{e:one}.

In particular, even the velocity of the subsequent strips in \eqref{e:givenfields} is too large to discard. We include it in the equation for $W$ and take advantage of its smallness when returning to the initial time. For $V_0$ we will use the smallness of its higher derivatives to first solve a problem with no wave. This is done in Section~\ref{s:slow}.

For the very first strip we use the following simpler version. The operator $\U$ is now the full velocity operator on the square torus. We take $s=t-T$, $L=L_1$, $\lambda_f=1$ and use the same $r(s)$.

\begin{prop}\label{p:first}
Fix $c_1>0$ and constants $C_i$ for $i\ge0$. For $L_1$ sufficiently large there are a constant $a_1\asymp1$ and a smooth even $q_1^0:\T^2\to[0,1]$, equal to one for $|z_2|\le4\gamma$, with the following property. For any continuous odd field $V$ with $\|V\|_{C^i}\le C_i e^{-c_1 L_1}$ in the space variables at every fixed order, there is a solution
\begin{equation}\label{e:square}
 \partial_t W_1+(a_1\U W_1+V)\cdot\grad W_1=0,\qquad W_1(0)=q_1^0
\end{equation}
on $[0,T]$, with uniformly bounded gradient. It is even, equals one for $|z_2|\le4\gamma$ and satisfies \eqref{e:drift} there with the velocity in \eqref{e:square}, taking the supremum over $|z_2|\le3\gamma$. The matrix $a_1 D\U W_1(t,0)$ is continuous in $V$ and satisfies \eqref{e:matrixwave} and the derivative estimate of Proposition~\ref{p:one} on $[0,T]$.
\end{prop}

In Proposition~\ref{p:first} the initial value is independent of the exterior field. For the subsequent strips this would be a very restrictive requirement.

\section{The increase in length}\label{s:stretch}

We explain how the estimates on the matrices in Propositions~\ref{p:one} and~\ref{p:first} allow us to apply Proposition~\ref{p:one} repeatedly. We include an error in each matrix. This will allow us to use the velocity of the solution of \eqref{e:main} at the following step.

Set $\widehat M_1=a_1 D\U W_1(t,0)$. For $j\ge 2$ use $M=M_{j-1}$ in \eqref{e:frame} and~\eqref{e:coords}. With subscripts restored we denote $F,g,R$ by $F_{j-1},g_{j-1},R_{j-1}$ and $O,\delta,a,\nu$ by $O_j,\delta_j,a_j,\nu_j$. Set
\begin{equation}\label{e:newmatrix}
 \widehat M_j=M_{j-1}+\nu_j O_j A_j O_j^t .
\end{equation}
At each step including $j=1$ we allow
\begin{equation}\label{e:matrixerr}
 \begin{gathered}
 M_j=\widehat M_j+\mathcal R_j,\qquad \tr\mathcal R_j=0,\qquad
 |\mathcal R_j|\le\rho_j=\exp(-L_j^{1/10}),\\
 |\dot{\mathcal R}_j|\le H_j^2 L_j^4
 \quad\text{on } I_j=[T-\tau L_j^{12}/H_j,T].
 \end{gathered}
\end{equation}
We use the Euclidean norm of the entries of a matrix. The error is continuous everywhere and Lipschitz on $I_j$. All derivative inequalities for Lipschitz functions are understood almost everywhere.

\begin{lemma}\label{l:stretch}
The matrices $M_j$ satisfy \eqref{e:old}--\eqref{e:nominal} for the application of Proposition~\ref{p:one} to strip $j+1$. In \eqref{e:nominal} we take $b_0$ to be the expression for $b_*$ in \eqref{e:frame} with $\widehat M_j$ in place of $M_j$, keeping the frame determined by $M_j$. Moreover,
\[
 |M_j(T)|\ge cH_j,\qquad
 |\dot{\widehat M}_j|\le C H_j^2/L_j^{22}\quad\text{on }I_j.
\]
We have $g_{j-1}/g_j\le C$ on $[0,T]$, with $g_0=1$.
\end{lemma}

\begin{proof}
We first consider $j=1$. Write $v=F_1 e_1$ and $z=v_2/v_1$. We have
\begin{equation}\label{e:riccati}
 \dot z=(M_1)_{21}-2(M_1)_{11}z-(M_1)_{12}z^2,\qquad
 \frac{\dd}{\dd t}\log v_1=(M_1)_{11}+(M_1)_{12}z.
\end{equation}
Since $s\in[-L_1^{12},0]$, we have $r(s)\asymp L_1^{-22}$. It follows from \eqref{e:matrixwave} and the first equation in \eqref{e:riccati} that $0\le z\le C L_1^{-11}$. Moreover, $z$ reaches $c L_1^{-11}$ by time $C L_1^{11}$ and stays above it afterwards. Indeed, up to this height $\dot z\ge c' L_1^{-22}$, for $c$ sufficiently small. The bounds on $z$ and the second equation show in particular that $v_1$ stays positive. We obtain
\[
 e^{cL_1}\le g_1(T)\le e^{CL_1},\qquad
 \sup_{u\le t}g_1(u)/g_1(t)\le C .
\]
On $I_1$ the logarithmic rate of growth of $g_1$ is comparable to $L_1^{-11}$, since the rate for $v_1$ differs from it by $z\dot z/(1+z^2)=O(L_1^{-33})$ in absolute value. The angle of $v$ changes at speed $O(L_1^{-22})$. This and Proposition~\ref{p:first} give the assertions concerning $b_*,b_0$ and $\dot{\widehat M}_1$.

Assume now that the estimates hold up to strip $j-1$. We use the notation of Section~\ref{s:setup} for strip $j$. Consider the vector
\[
 v=O^t F_j e_1/g .
\]
Note that $v(0)=e_1$. Using \eqref{e:newmatrix} we obtain
\begin{equation}\label{e:relative}
 \dot v=\left[\begin{pmatrix}0&b_*\\0&-2\chi\end{pmatrix}
       +\nu A+O^t\mathcal R_j O\right]v .
\end{equation}
Until $s_e$ we can replace $A$ by the constant shear in Proposition~\ref{p:one} and drop the error, at a cost bounded by $C_n Q^{-n}$ in the matrix for any fixed $n$. The evolution with this replacement is upper triangular. From $u$ to $t$ its diagonal entries are $1$ and $g(u)^2/g(t)^2$, and the off-diagonal entry is bounded by $CT(H_p+H)L^2$. It fixes $e_1$. The formula of variation of constants therefore gives
\[
 v=e_1+O_n(Q^{-n})\qquad (s\le s_e)
\]
for every fixed $n$. We used a bound by a power of $Q$ for the triangular evolution. Exponentiating the integral of the absolute value of the shear would give a useless estimate.

On $\cJ$ we write \eqref{e:relative} in the time variable $s$ as $v_s=C(s)v$. By \eqref{e:freeze}, $\nu/H=1+O(L^{C'}/Q)$ and both entries of the first matrix in \eqref{e:relative} divided by $\nu$ are $O(1/Q)$. Thus
\[
 C_{12}\asymp 1,\quad |C_{11}|+|C_{22}|\le C(r+L^{-100}),\quad
 cr-2L^{-100}\le C_{21}\le Cr+2L^{-100}.
\]
For $z=v_2/v_1$ we get
\begin{equation}\label{e:barriers}
 z_s=C_{21}+(C_{22}-C_{11})z-C_{12}z^2,\qquad
 -L^{-30}\le z\le C(\sqrt r+L^{-30}).
\end{equation}
Indeed the upper barrier is increasing and the right hand side of the equation is negative on it for $C$ large enough. Up to a first contact with the lower barrier one can estimate the negative part by integration. The negative source and the quadratic term cost at most $C S(L^{-100}+L^{-60})$, and $\int_\cJ (r+L^{-100})\dd s=o(1)$. This proves the lower bound. These estimates again justify the division by $v_1$.

We have
\[
 \int_\cJ\sqrt r\dd s\le 2L^{-11}/h\le CL .
\]
On $[-L^{12}/2,0]$ we have $r\asymp L^{-22}$, so $z$ reaches $c L^{-11}$ within $C L^{11}$ units of time and stays above this value. Integrating $(\log v_1)_s=C_{11}+C_{12}z$ gives
\begin{equation}\label{e:gain}
 e^{cL}\le |v(T)|\le e^{CL},\qquad
 \sup_{u\le t}|v(u)|/|v(t)|\le C.
\end{equation}
Here we have returned to the original time variable. Using just $z\le C L^{-11}$ over the whole of $\cJ$ would have introduced an extra factor $(\log Q)^2$ in the upper exponent.

Since $g_j=g_{j-1}|v|$, this proves the bounds on the length. In fact $\sum_{i=1}^j L_i\le 2 L_j$, and the loss in the ratio of an earlier to a later length is at most $C^j\le L_j$ for all $j$ if $L_1$ is large enough. On $I_j$, taking $\tau$ sufficiently small, $-2\tau L^{12}\le s\le0$. There $z\asymp L^{-11}$ and $|z_s|\le C L^{-22}$. The logarithmic derivative of $g_j$ is
\[
 \chi+\nu\left(C_{11}+C_{12}z+\frac{zz_s}{1+z^2}\right)
 \asymp H/L^{11}.
\]
The new tangent makes an angle $O(L^{-11})$ with $\mathbf e$. It follows that the sum of the off-diagonal entries in this new frame is comparable to $H$, by \eqref{e:matrixwave}. In particular $|M_j(T)|\ge cH$. The global upper bound $|M_j|\le CH_j$ follows by summing \eqref{e:newmatrix} and \eqref{e:matrixerr}.

Finally, $I_j\subset I_{j-1}$. Differentiating \eqref{e:newmatrix} on $I_j$, using $\dot\nu=\chi\nu$ and $|\dot O|\le C H_p$, gives
\[
 |\dot{\widehat M}_j|\le C(H_p^2 l^4+H H_p+H^2 L^{-22})\le C' H^2 L^{-22}.
\]
The angular speed of the new tangent is at most $C(H_p+H L^{-22})$. We obtain \eqref{e:nominal} at the next step by omitting just $\mathcal R_j$ in the off-diagonal sum. The derivative of this error could be large compared to the derivative we need in \eqref{e:nominal}.

All the constants in the last interval bounds can be chosen uniformly. In fact the contributions from the preceding strips divided by the new rates tend to zero. We may first fix the constants for \eqref{e:matrixwave}, then choose the lower and upper bounds in \eqref{e:old}--\eqref{e:nominal} with room to spare in the preceding estimates, and finally take $L_1$ sufficiently large.
\end{proof}

\section{Comparison with a solution of SQG}\label{s:localization}

In the next two sections we work with a smooth solution of \eqref{e:main}. The only estimates on that solution we will need in this section are bounds on the values of certain functions transported by its velocity. In particular we do not need an estimate on how fast two nearby particles separate.

We fix a strip $j\ge2$ and use the notation of Section~\ref{s:setup}. All integrals in this section are in the physical variables $z$, even when the domain of integration is specified in terms of $X,Y$. We write, up to an additive constant,
\begin{equation}\label{e:three}
 \theta=P+aq+a\epsilon v,\qquad
 -C\le P\le0,\qquad 0\le q,v\le1,\qquad 0<\epsilon\le e^{-cL}.
\end{equation}
The functions $P,q,v$ are even and transported by the same velocity $u=\U\theta$. They represent, respectively, the preceding strips, the strip under consideration, and the subsequent strips. We assume that initially
\begin{equation}\label{e:threeinitial}
 P=0\text{ in }\Omega_{2D_*},\qquad
 q=0\text{ for } |Y|\ge3,\qquad v=0\text{ for }|Y|\ge\gamma
\end{equation}
in the chart, with the last two functions supported in the chart. We can take $v=0$ if there are no subsequent strips.

Let $\psi$ be a smooth even function, possibly depending on time, equal to zero in a disk of radius $r_*/2$ and one outside $B_{r_*}$, with $0\le\psi\le1$. We assume
\begin{equation}\label{e:previousmass}
 r_*\ge D_*^2\delta,\qquad
 \int_{B_{r_*}} |P|\dd z\le e^{-\sqrt{\cM}},\qquad D\U(P\psi)(0)=M .
\end{equation}
The hypotheses in Section~\ref{s:setup} on the linear flow are in force. We will use the following Taylor estimate for $V=\U(P\psi)$,
\begin{equation}\label{e:taylorprevious}
 \delta^{-1}|V(t,z)-M(t)z|\le D_*^{-2}\qquad (|z|\le D_*^{3/2}\delta).
\end{equation}
Both \eqref{e:previousmass} and \eqref{e:taylorprevious} will follow from the estimates at the preceding steps.

\subsection{The part of the older scalar that enters the rectangle}

We use a simple property of the rectangles in \eqref{e:rect}. Given $0<b<\xi/4$, take a product cutoff equal to one on $\Omega_{\xi-b}$ and zero outside $\Omega_\xi$, decreasing in $|X|/B_*$ and in $|Y|$. We may take its first and second spatial derivatives bounded by $C/(\delta b)$ and $C/(\delta b)^2$. Its material derivative for the velocity $Mz$ is nonpositive. In fact $\cA Y=0$ and, on the transition of the horizontal cutoff,
\[
 \cA\frac{|X|}{B_*}
 =\frac1{B_*}\left((2+2Q^{100})\frac{|X|}{B_*}
                  +\sign(X)b_*Y\right)\ge0.
\]
This is the reason for the choice of $B_*$.

\begin{lemma}\label{l:oldmass}
For all $t\in[0,T]$ we have
\[
 \int_{\Omega_{D_*}(t)} |P(t,z)|\dd z\le e^{-\cM^2}.
\]
\end{lemma}

\begin{proof}
Let $n=\lceil\cM^3\rceil$ and put $\xi_i=2D_*-iD_*/n$ for $0\le i\le n$. Write $m_i$ for the supremum in time of the mass of $|P|$ in $\Omega_{\xi_i}$. All these rectangles are in $B_{r_*/2}$. In particular $m_0\le e^{-\sqrt\cM}$.

Test the equation for $-P$ with a nonnegative cutoff $f$ as above, one on $\Omega_{\xi_i}$, with transition of width $b=D_*/(4n)$ and support separated from the boundary of $\Omega_{\xi_{i-1}}$ by at least $\delta b$. The integral of $-Pf$ starts at zero. The linear flow gives a nonpositive term in its derivative. The remainder in \eqref{e:taylorprevious} contributes at most $C D_*^{-2}m_{i-1}/b$.

Let $P'$ denote $P$ restricted to $\Omega_{\xi_{i-1}}$ and extended by zero. We use the oddness of the velocity kernel to estimate
\begin{align*}
 \abs{\int P'\grad f\cdot\U P'\dd z}
 &=\frac12\abs{\iint P'(z)P'(z')(\grad f(z)-\grad f(z'))\cdot k(z-z')\dd z'\dd z}\\
 &\le \frac C{(\delta b)^2}\iint\frac{|P'(z)P'(z')|}{|z-z'|}\dd z'\dd z
 \le \frac{C m_{i-1}^{3/2}}{(\delta b)^2}.
\end{align*}
For the last inequality split the inner integral at distance $\sqrt{m_{i-1}}$ and use $\|P\|_\infty\le C$. The identity follows first for symmetrically truncated kernels and then by $L^2$ convergence. The rest of $P(1-\psi)$ is separated from the support of $f$. It contributes at most $C e^{-\sqrt\cM}m_{i-1}/(\delta b)^3$. Both terms are very small even after division by $m_{i-1}$, since $|\log\delta|\le Cl$.

For the remaining velocity we have $\|\U(aq+a\epsilon v)\|_p\le Cpa$ by \eqref{e:riesz}. H\"older's inequality gives a contribution at most $C p\nu m_{i-1}^{1-1/p}/b$. Take $p=\cM^4$. Integrating in time and using $T,\sup\nu\le Q^{100}$ and \eqref{e:separations}, we obtain
\[
 m_i\le Q^{-1}m_{i-1}^{1-1/p}.
\]
Iterating and using $\sum_{i=0}^{n-1}(1-1/p)^i\ge n/2$ proves the lemma.
\end{proof}

\subsection{How much of the strip can move far in the vertical direction?}

The ends of the strip need not remain in the region of comparison. We will estimate their contribution to the velocity near the origin by looking backwards along the trajectories which end in a somewhat larger region.

\begin{lemma}\label{l:far}
We have, uniformly in time,
\begin{equation}\label{e:confine}
 \int_{\{|X|+|Y|\le D_*^{1/2},\ |Y|\ge\cM^5\}}q\dd z\le e^{-\cM^{3/2}} .
\end{equation}
On $|X|,|Y|\le 2R_b$ the following estimate holds for $\partial^\alpha$ in $(X,Y)$, $n=|\alpha|$,
\begin{equation}\label{e:farq}
 \abs{\partial^\alpha[(\U-K_{\delta d})q](\delta O(X,Y)^t)}
 \le C^{n+1}(n!)^2 d^{-n}
 \left(\frac{\cM^5}d+\frac{R_b}{D_*^{1/2}}+e^{-\cM}\right).
\end{equation}
Here and in what follows we use the frame $O$ to orient $K_{\delta d}$.
\end{lemma}

\begin{proof}
Set $P_{\rm in}=P\mathbf1_{\Omega_{D_*}}$. By Lemma~\ref{l:oldmass},
$\|\U P_{\rm in}\|_2\le C e^{-\cM^2/2}$. On $|X|+|Y|\le D_*^{3/4}$ the remaining older velocity differs from $Mz$ by at most
\[
 \delta D_*^{-2}+C\delta^{-2}e^{-\sqrt\cM}
\]
by \eqref{e:taylorprevious} and separation from the support of $P(1-\psi)-P_{\rm in}$.

Fix an observation time $t$. Discard the trajectories along which the integral from $0$ to $t$ of $|\U(aq+a\epsilon v)|/\delta$ exceeds $\cM^4$, or the integral of $|\U P_{\rm in}|/\delta$ exceeds one. The area discarded is at most
\[
 \left(\frac{CpT\sup\nu}{\cM^4}\right)^p+
 \left(\frac{CT e^{-\cM^2/2}}{\inf\delta}\right)^2
 \le e^{-\cM^{3/2}},\qquad p=\cM^2.
\]
Indeed, the flow preserves area, so we can use the integral inequality of Minkowski, \eqref{e:riesz} and Chebyshev's inequality.

Follow any remaining trajectory backwards from $|X(t)|+|Y(t)|\le D_*^{1/2}$. As long as it stays in the larger region $|X|+|Y|\le D_*^{3/4}$ its vertical displacement is at most $\cM^4+2$, by \eqref{e:affine}. The horizontal equation can be integrated backwards with factor $g(u)^2/g(u')^2\le L^2$ for $u\le u'$. The term $b_*Y$ costs at most $C L^2 TH_p(D_*^{1/2}+\cM^4+2)$ in the resulting integral. These bounds keep the trajectory strictly inside the larger region all the way back to time zero. If $|Y(t)|\ge\cM^5$, then $|Y(0)|>3$ and $q$ vanishes on this trajectory. This proves \eqref{e:confine}.

For \eqref{e:farq}, use \eqref{e:kfar} with the extra factor $\delta^n$ from differentiation. In the part of the larger strip $|Y|\le\cM^5$ inside $|X|+|Y|\le D_*^{1/2}$ we integrate first in the horizontal variable and get $C^{n+1}(n!)^2 d^{-1-n}\cM^5$. The remaining mass there satisfies \eqref{e:confine}. Outside $|X|+|Y|\le D_*^{1/2}$ the bound for $n\ge1$ follows by integrating the differentiated kernel from distance $c\delta D_*^{1/2}$ outwards. For $n=0$ we first subtract the value of this last integral at the origin, which is zero by symmetry, and use the first derivative estimate. This gives the factor $R_b/D_*^{1/2}$.
\end{proof}

\subsection{The comparison in the smaller rectangle}

For a scalar $W$ as in Proposition~\ref{p:one}, written also in physical variables, consider the velocity
\begin{equation}\label{e:velocitysharp}
 u^\sharp=\U(P-P_{\rm in})
      +a\big((\U-K_{\delta d})q+K_{\delta d}W\big)
      +a\epsilon(\U-K_{\delta d_1})v
\end{equation}
on $\Omega_{2D}$. Here $P_{\rm in}$ is as in the preceding proof. Note that the expression uses the \emph{actual} $q$ for the part of its velocity coming from far away.

\begin{lemma}\label{l:comparison}
Suppose the fields in \eqref{e:one} are such that, in physical variables, the transport operator there is $\partial_t+u^\sharp\cdot\grad_z$. Assume also that $q(0,\cdot)$ is the initial value provided by Proposition~\ref{p:one}. Then, for all $0\le t\le T$,
\begin{equation}\label{e:comparison}
 \int_{\Omega_D}|q-W|^2\dd z+
 \int_{\Omega_D\cap\{|Y|\ge 2\gamma\}} v\dd z\le e^{-\cM/8}.
\end{equation}
\end{lemma}

\begin{proof}
We have the exact identity
\begin{equation}\label{e:veldiff}
 u-u^\sharp=\U P_{\rm in}+aK_{\delta d}(q-W)+a\epsilon K_{\delta d_1}v .
\end{equation}
The last term presents a small difficulty. The estimate $O(\epsilon)$ would be far too large compared to the right hand side of \eqref{e:comparison}. But where $\grad W\ne0$, the kernel $K_{\delta d_1}$ uses only values of $v$ outside the central strip $|Y|< 2\gamma$. We estimate how much of $v$ can get there at the same time as we estimate $q-W$.

Let $n=\lceil\cM\rceil$, $\xi_i=2D-iD/n$, $0\le i\le n$. Take product cutoffs $\alpha_i$ as in the beginning of the section, one on $\Omega_{\xi_i}$, supported in $\Omega_{\xi_i+D/(3n)}$. The enlargement of this support by either of the squares in \eqref{e:veldiff} is contained in $\Omega_{\xi_{i-1}}$. Let $f(t)$ be the supremum in \eqref{e:drift} and put
\[
 y_i(t)=\gamma+\frac{i\gamma}{2n}+\int_0^t f(u)\dd u,\qquad
 \gamma\le y_i(t)\le 7\gamma/4 .
\]
Let $\beta_i$ be a smooth increasing cutoff in $|Y|-y_i(t)$, zero up to $-\gamma/(4n)$ and one from zero on. It has spatial derivative bounded by $C_\gamma n/\delta$. Its material derivative with velocity $u^\sharp$ is nonpositive, since $|(\partial_t+u^\sharp\cdot\grad_z)Y|\le f$ in its transition region. On the support of $\beta_i$, $|Y|\ge y_{i-1}$. See Figure~\ref{f:rectangles}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
 \foreach \i in {-1,1}{
    \fill[band!10] (-4.5,{\i*1.27}) rectangle (4.5,{\i*2.16});
    \draw[marking,dashed] (-4.5,{\i*.36})--(4.5,{\i*.36});
    \draw[marking] (-3.7,{\i*.535})--(3.7,{\i*.535});
 }
 \draw[gray,dashed] (-4.85,0)--(4.85,0);
 \draw[band] (-4.5,-2.16) rectangle (4.5,2.16);
 \draw[thick] (-3.7,-1.8) rectangle (3.7,1.8);
 \foreach \h in {1.39,.5}{
   \draw[draw=band,fill=band!17] (-2.45,{\h-.18}) rectangle (-2.09,{\h+.18});
   \fill[band] (-2.27,\h) circle(1.25pt);
 }
 \node[band,font=\footnotesize] (kr) at (-1.39,.975) {$K_{\delta d_1}$};
 \draw[thin,band] (kr.west)--(-2.095,1.21);
 \draw[thin,band] (kr.west)--(-2.095,.675);
 \node[marking,above,inner sep=1.5pt] at (2.08,.54) {$y_i$};
 \node[marking,below,inner sep=1.5pt,fill=white] at (2.65,.35) {$y_{i-1}$};
 \node[fill=white,inner sep=2pt] at (0,0) {$W=1$};
 \draw[thin] (3.7,-1.18)--(4.83,-1.18) node[right] {$\Omega_{\xi_i}$};
 \draw[thin,band] (4.5,-1.88)--(4.83,-1.88) node[right] {$\Omega_{\xi_{i-1}}$};
 \node[band] at (.35,1.52) {$|Y|\ge 4\gamma$};
\end{tikzpicture}
\caption{Two consecutive rectangles and the heights used to test the mass of $v$. The upper square illustrates the support of the kernel in the last term of \eqref{e:veldiff} at a point where $\grad W\ne0$. It stays above $y_{i-1}$. The lower square, at the transition of $\beta_i$, can reach below $y_{i-1}$. The separation of the two heights is exaggerated.}\label{f:rectangles}
\end{figure}

Write
\[
 E_i(t)=\int_{\Omega_{\xi_i}}|q-W|^2\dd z,\qquad
 m_i(t)=\int_{\Omega_{\xi_i}\cap\{|Y|\ge y_i(t)\}}v\dd z.
\]
Test the equation for $q-W$, transported by $u$, with $\alpha_i(q-W)$, and the equation for $v$ with $\alpha_i\beta_i$. We explain the estimates on the two integrals.

In either case the derivative of $\alpha_i$ along $Mz$ has the right sign. For the remaining terms in $(\partial_t+u\cdot\grad_z)\alpha_i$, the Taylor error is bounded by \eqref{e:taylorprevious}, the field of $P_{\rm in}$ by Lemma~\ref{l:oldmass} in $L^2$, and the field of $P(1-\psi)-P_{\rm in}$ by separation as in the proof of Lemma~\ref{l:far}. For $a\U(q+\epsilon v)$, by H\"older's inequality, the integral costs at most
\[
 C p\nu\frac nD\, x^{1-1/p},\qquad
 x=E_{i-1}\ \text{or}\ m_{i-1}.
\]
Here we used $|q-W|,v\le1$. With $p=\cM^2$ we have $x^{1-1/p}\le 2x+2e^{-\cM}$, as one sees by splitting at $e^{-\cM}$. Since $D$ is larger than any fixed power of $Q$, all these cutoff terms together cost at most $C x+e^{-3\cM/4}$.

For the interior term in the equation for $q-W$ we use \eqref{e:one} and \eqref{e:veldiff}. On the support of $\alpha_i$, the $L^2$ norm of $K_{\delta d}(q-W)$ is at most $C\sqrt{E_{i-1}}$. On the intersection with the support of $\grad W$, the $L^2$ norm of $K_{\delta d_1}v$ is at most $C\sqrt{m_{i-1}}$, by the observation at the start of the proof. In physical variables $|\grad_z W|\le Q^{100}/\delta$. Using the initial matching and Cauchy--Schwarz gives
\begin{equation}\label{e:Eiteration}
 E_i(t)\le C Q^{600}\int_0^t(E_{i-1}+\epsilon^2 m_{i-1})\dd u+e^{-\cM/2}.
\end{equation}

For the term involving $\beta_i$ we need only estimate the integral of $\alpha_i v(u-u^\sharp)\cdot\grad\beta_i$. In the transition region, with the horizontal cutoff, we have $\|v\|_2\le\sqrt{m_{i-1}}$. The middle term of \eqref{e:veldiff} therefore costs at most $C_\gamma n\nu\sqrt{E_{i-1}m_{i-1}}$. This time $K_{\delta d_1}v$ can involve all of $v$. We use $\|K_{\delta d_1}v\|_p\le Cp$, uniformly in the radius. This follows as in \eqref{e:riesz} from the uniform $L^2$ estimate and the size and first derivative bounds $C|z|^{-2}$, $C|z|^{-3}$ for the kernel. The cost is at most $C_\gamma n\nu p\epsilon\,m_{i-1}^{1-1/p}$. We can use the same $p=\cM^2$ since $np\epsilon=o(1)$. The initial integral is zero, so we obtain
\begin{equation}\label{e:miteration}
 m_i(t)\le C_\gamma Q^{600}\int_0^t
 (m_{i-1}+n\sqrt{E_{i-1}m_{i-1}})\dd u+e^{-\cM/2}.
\end{equation}

Take $\epsilon'=\max(\epsilon,e^{-\cM/20})$ and $A_i=E_i+(\epsilon')^2m_i$. The mixed term in the resulting inequality is bounded by $n\epsilon' A_{i-1}/2$ and $n\epsilon'\to0$. Thus
\[
 A_i(t)\le Q^{700}\int_0^t A_{i-1}(u)\dd u+2e^{-\cM/2}.
\]
As $A_0\le C$, iteration gives
\[
 A_n\le C\frac{(TQ^{700})^n}{n!}+2e^{-\cM/2}\exp(TQ^{700})
 \le e^{-\cM/3}.
\]
Dividing by $(\epsilon')^2$ proves \eqref{e:comparison}.
\end{proof}

\begin{remark}\label{r:firstcompare}
For the first strip use $q=q_1$, $a=a_1$, $W=W_1$, $\delta=1$, $P=0$ and $V=a_1\epsilon(\U-K_{d_1})v$ in Proposition~\ref{p:first}. The same proof works on the entire torus with $Y$ the vertical variable modulo $2\pi$, and $|Y|$ its distance to zero. Take $\alpha_i=1$ and use $\U(q_1-W_1)$ in place of $K_{\delta d}(q-W)$. The quantity $E_i$ is now the same global integral at every step. Equations \eqref{e:Eiteration} and \eqref{e:miteration} still hold. In particular $\|q_1-W_1\|_2^2\le e^{-\cM_1/8}$.
\end{remark}

\section{Choosing the initial data}\label{s:fixedpoint}

In this section we prove Theorem~\ref{t:main} assuming Propositions~\ref{p:one} and~\ref{p:first}. The estimates in the preceding two sections are uniform in the number of strips. We can use all of them at once.

\subsection{Local existence and continuation}\label{s:continuation}

Let us recall briefly the facts we use about smooth solutions of \eqref{e:main}. For any integer $m\ge4$,
\begin{equation}\label{e:energy}
 \frac{\dd}{\dd t}\|\theta\|_{H^m}
 \le C_m\big(\|\grad u\|_\infty+\|\grad\theta\|_\infty\big)\|\theta\|_{H^m}.
\end{equation}
Indeed, differentiate the equation, integrate the transport term by parts and use the product estimate for the commutator, together with $\|\U\theta\|_{H^m}\le\|\theta\|_{H^m}$. At order four the right hand side is at most $C\|\theta\|_{H^4}^2$. The same inequalities hold for orthogonal Fourier truncations of the equation. They give a common short time interval with bounds at every higher order for smooth initial data, and hence a smooth solution by compactness. For uniqueness, the $L^2$ norm of the difference grows at a rate bounded by the Lipschitz norm of either smooth solution times the norm of the difference. Similarly if the difference from a smooth solution $\Theta$ is $f$, then
\[
 \frac{\dd}{\dd t}\|f\|_{H^m}
 \le C_m(\|\Theta\|_{H^{m+1}}+\|f\|_{H^m})\|f\|_{H^m}.
\]
This proves continuity in the smooth topology on any closed interval of smooth existence.

Each dyadic piece of $\grad u$ is bounded in $L^\infty$ by $C\|\grad\theta\|_\infty$, since the multiplier localized to an annulus has a kernel uniformly bounded in $L^1$. The sum of the pieces above level $n$ is bounded by $C2^{-2n}\|\theta\|_{H^4}$ by Cauchy--Schwarz on the Fourier coefficients. Taking $n$ of order $\log(2+\|\theta\|_{H^4})$ in \eqref{e:energy} gives
\[
 \frac{\dd}{\dd t}\log(2+\|\theta\|_{H^4})
 \le C+C\|\grad\theta\|_\infty\log(2+\|\theta\|_{H^4}).
\]
Consequently at a finite maximal time the integral in Theorem~\ref{t:main} must diverge.

\subsection{A compact set of initial data}

We specify the order of the choices. The two shear profiles determine the constants for \eqref{e:matrixwave} and how small to take $\gamma$ and $\tau$. By Lemma~\ref{l:stretch} we can now fix the constants for \eqref{e:old}--\eqref{e:nominal}. We will take $L_1$ sufficiently large for these choices. The same $L_1$, and hence the same $T$, is used regardless of how far we go in the sequence of strips.

We use the first term $a_1q_1^0$ from Proposition~\ref{p:first}. For $j\ge2$ let the amplitude and the initial scalar $a_j,q_j^0$ vary independently. Take
\begin{equation}\label{e:amplitude}
 e^{-C_2 L_{j-1}}\le a_j\le e^{-c_2 L_{j-1}}
\end{equation}
with $c_2$ small and $C_2$ large, so the value in \eqref{e:coords} is in this interval by Lemma~\ref{l:stretch}. Then
\begin{equation}\label{e:tail}
 \sum_{i>j}a_i\le e^{-c_2 L_j/2}
\end{equation}
for every $j$, including $j=1$. We fix $0<c_1<c_2/4$ in \eqref{e:givenfields} and Proposition~\ref{p:first}. We use a fixed sufficiently large constant $C$ in \eqref{e:givenfields} for the kernel estimates \eqref{e:kfar}, \eqref{e:farq} and the Taylor estimates below. The smallness required in Propositions~\ref{p:one} and~\ref{p:first} can now be achieved by increasing $L_1$.

We let $q_j^0$ vary over smooth even functions with values in $[0,1]$, supported in $|z|\le R_b w_j$, zero for $|z_2|\ge3w_j$, and equal to one for $|z|\le3\gamma w_j$. We impose \eqref{e:initialbounds} through an order $m_j$ tending to infinity, with each $C_i$ fixed independently of $m_j$. More precisely, use nondecreasing thresholds $L(m)$ in Proposition~\ref{p:one} and take the largest $m\le j+m_0$ for which $L_j\ge L(m)$, with a fixed sufficiently large $m_0$ and $L_1\ge L(m_0)$. In choosing $L(m)$ we require also that the conclusions used in Lemma~\ref{l:stretch} hold with the same fixed constants, and the bounds by inverse powers of $Q$ there hold through exponent $m$. This is possible by increasing the threshold for each $m$. Since $L(m)$ is finite for every $m$, we have $m_j\to\infty$ even if $L(m)$ increases arbitrarily fast. At higher orders impose the bounds depending on $j$ given by the same proposition. We can increase the bounds to include a fixed rescaling of a smooth cutoff. This describes a nonempty compact convex set in $C^\infty$ by the theorem of Arzel\`a and Ascoli and a diagonal argument.

Let $\mathcal X$ be the product of all these compact convex sets and intervals. For every element of $\mathcal X$ we set
\begin{equation}\label{e:sumdata}
 \theta_0=\sum_{j=1}^\infty a_j q_j^0 .
\end{equation}
This is a continuous map to $C^\infty$. Indeed for any fixed order $m$ and all sufficiently large $j$,
\[
 a_j\|D^m q_j^0\|_\infty\le C_m\exp(-c_2 L_{j-1}+m\sqrt{L_{j-1}}).
\]
Each summand is constant in some neighborhood of the origin. Thus all derivatives of positive order vanish there. Moreover the origin is the unique maximum since $a_j>0$ and the supports shrink to zero.

Suppose, towards a contradiction, that every initial datum in \eqref{e:sumdata} gives a smooth solution on $[0,T]$. For each element of $\mathcal X$ transport the $q_j^0$ by the velocity of this solution and denote the results by $q_j$. We have
\[
 \theta=\sum_{j=1}^\infty a_j q_j,\qquad
 P_j=\sum_{i\le j}a_i(q_i-1),\qquad
 v_j^+=\sum_{i>j}a_i q_i .
\]
For each fixed $j$ these functions depend continuously on the element of $\mathcal X$, in the smooth spatial topology uniformly in time. This follows from the continuity just proved for \eqref{e:main} and the ordinary differential equation for the flow. All scalars remain even, with $0\le q_j\le1$. In particular the origin is fixed.

\subsection{A continuous map into the same set}

There is a point in this construction which is easy to overlook. Given an arbitrary element of $\mathcal X$, the velocity it produces need not satisfy any of the estimates of the preceding sections near the smaller strips. We have to define our map also on these elements. We do this with two projections. We will show that at a fixed point neither projection changes its argument.

Start with the field $(\U-K_{d_1})v_1^+$ in Proposition~\ref{p:first}. It satisfies the required bounds by \eqref{e:kfar} and \eqref{e:tail}. Compute $\widehat M_1$ as in Section~\ref{s:stretch}. At every step after computing $\widehat M_i$, put
\begin{equation}\label{e:measured}
 r_i=\gamma\delta_i,\qquad
 M_i^o=D\U(P_i\psi_i)(0),\qquad
 M_i=\widehat M_i+\Pi_i(M_i^o-\widehat M_i),
\end{equation}
where $\delta_1=1$. The function $\psi_i$ is a fixed smooth radial cutoff rescaled to vanish on $B_{r_i/2}$ and equal one off $B_{r_i}$, with values in $[0,1]$. All the matrices are trace free. The map $\Pi_i$ is a continuous retraction onto the set of errors in \eqref{e:matrixerr}. For example, project each value onto the ball of radius $\rho_i$. Then on $I_i$ take the nearest element in $L^2(I_i)$ of the closed convex set satisfying the two bounds in \eqref{e:matrixerr}. This projection is continuous in the uniform topology by compactness of the range in that topology and uniqueness of the nearest element. On the preceding interval add the change of value at the joining time to the values obtained after the first projection and project again onto the ball. This gives the desired retraction.

At strip $j\ge2$, use $M_{j-1}$ and the function $b_0$ in Lemma~\ref{l:stretch} to determine the frame, the lengths and the new amplitude $\widetilde a_j=H_j w_j/R_{j-1}$. In the square $|X|,|Y|\le 2R_b$ take the following fields, evaluated at $z=\delta O(X,Y)^t$,
\begin{equation}\label{e:measurefields}
 \begin{split}
 V_0^o&=\frac{O^t}\delta
 \left[\U(P_{j-1}\mathbf1_{\Omega_{D_*}^c})(z)-M_{j-1}z+
 a_j(\U-K_{\delta d})q_j(z)\right],\\
 V_1&=\frac{O^t}\delta(\U-K_{\delta d_1})v_j^+(z).
 \end{split}
\end{equation}
Here the quantities $a_i,q_i,P_i,v_i^+$ are always obtained from the \emph{input} of the map. The frames, the widths and the sets $\Omega_\xi$ use the matrices already computed. Both fields are odd and divergence free. They depend continuously on the input. For the sharp spatial cutoff in the first term the kernel and all its derivatives are smooth at the required distances and the symmetric difference of nearby rectangles has small area.

The second field satisfies \eqref{e:givenfields} automatically. Indeed before division by $\delta$ we lose at most $C_\gamma(1+|\log\delta|)$ at order zero and $C_\gamma^{n+1}(n!)^2$ at order $n>0$ from \eqref{e:kfar}. The loss $\delta^{-1}\le e^{Cl}$ is harmless in view of \eqref{e:tail}. For $V_0$ take the nearest point to $V_0^o$ in spatial $L^2$ on the square, among odd divergence free fields satisfying the first inequality in \eqref{e:givenfields}. This is a compact convex set in the smooth topology. Again the projection is continuous in that topology, and we can use it at each time.

Now apply Proposition~\ref{p:one} to obtain $\widetilde q_j^0$ and $A_j$. Form $\widehat M_j$ by \eqref{e:newmatrix}, apply \eqref{e:measured} and continue. The histories at each fixed step range in a compact set by induction, so the continuity assertion of Proposition~\ref{p:one} applies. By Lemma~\ref{l:stretch} the procedure works for all $j$. It defines a continuous map
\[
 \mathcal X\To\mathcal X,\qquad
 (a_j,q_j^0)_{j\ge2}\longmapsto(\widetilde a_j,\widetilde q_j^0)_{j\ge2}.
\]
The product is a compact convex subset of a locally convex space. By the Schauder--Tychonoff fixed point theorem this map has a fixed point. One can also freeze the tail and apply Schauder's theorem to the first $n$ factors in the uniform norm. On these compact sets the uniform topology agrees with the smooth topology. A convergent subsequence in the product as $n\to\infty$ then gives a fixed point, by considering each factor separately.

\subsection{The projections at a fixed point}

From now on we use a fixed point. The amplitudes are the ones given by \eqref{e:coords}. We claim that, uniformly on $[0,T]$,
\begin{equation}\label{e:recovery}
 \mathfrak m_i:=\int_{B_{r_i}}|P_i|\dd z\le e^{-\cM_i/30},\qquad
 |M_i^o-\widehat M_i|<\rho_i/2,\qquad M_i=M_i^o
\end{equation}
for every $i$. We first record how to check the Lipschitz condition in the last equality.

\begin{lemma}\label{l:lip}
If the mass bound in \eqref{e:recovery} is known up to $j-1$, then
\[
 \abs{\frac{\dd}{\dd t}M_j^o}\le C H_j^2(1+|\log r_j|)^2 .
\]
\end{lemma}

\begin{proof}
The lengths are well separated. In fact for $i\ge2$, by Lemma~\ref{l:stretch},
\begin{equation}\label{e:radii}
 \frac{\delta_i(t)}{\delta_{i-1}(t)}\le e^{-.9\sqrt{L_{i-1}}}.
\end{equation}
For $i>2$ use $w_i/w_{i-1}$ times $g_{i-2}/g_{i-1}$, and for $i=2$ use $w_2/g_1$. For $r_j/4\le r\le 10$ we have
\begin{equation}\label{e:hessianmass}
 \|P_j\|_{L^2(B_r)}+
 \left\|\sum_{i=1}^\infty a_i(q_i-1)\right\|_{L^2(B_r)}\le C H_j r^2 .
\end{equation}
For $r\ge r_1/4$ this follows from boundedness. For $r_{i+1}/4\le r<r_i/4$ use $\|P_i\|_{L^2(B_r)}\le C\sqrt{\mathfrak m_i}$, which is negligible compared to $r_{i+1}^2$ since $|\log r_{i+1}|\le C L_i$. The remaining terms have amplitude at most $2a_{i+1}\le C H_j r$ by \eqref{e:coords}, \eqref{e:amplitude} and \eqref{e:tail}.

It follows that
\[
 \|u\|_{L^2(B_r)}\le C H_j r^2(1+\log^+(1/r)).
\]
Indeed, on $B_{2r}$ use the $L^2$ bound for $\U$ applied to the scalar with the constants subtracted. The velocity of each outer dyadic annulus vanishes at zero by symmetry. Thus an annulus of radius $r'\ge2r$ contributes at most $Cr(r')^{-3}\cdot r'\cdot H_j(r')^2$ pointwise on $B_r$.

Differentiate the integral defining $M_j^o$. The derivative of the cutoff costs at most $C H_{j-1}H_j$ by \eqref{e:hessianmass} and $|\dot r_j|/r_j\le C H_{j-1}$, and is zero for $j=1$. Use the transport equation for $P_j$ and integrate by parts in the remaining term. On an annulus of radius $r\gtrsim r_j$ the derivative of the test kernel is bounded by $Cr^{-4}$. By Cauchy--Schwarz the contribution of this annulus is at most $C H_j^2(1+\log^+(1/r))$. Summation proves the lemma.
\end{proof}

In view of Lemmas~\ref{l:stretch} and~\ref{l:lip}, the Lipschitz constant of $M_j^o-\widehat M_j$ on $I_j$ is at most $C H_j^2 L_j^2$, smaller than the one in \eqref{e:matrixerr}. It suffices to prove the first two estimates in \eqref{e:recovery} at each step. For $j=1$ this follows from Remark~\ref{r:firstcompare}, since $W_1-1$ vanishes in the omitted disk and the differentiated kernel times $\psi_1$ is bounded.

Suppose now that \eqref{e:recovery} holds for $i<j$. We first check that $V_0^o$ satisfies \eqref{e:givenfields}. It is important to do this \emph{before} comparing $q_j$ and $W$. In the notation of Section~\ref{s:localization} take
\[
 P=P_{j-1},\quad q=q_j,\quad a\epsilon=\sum_{i>j}a_i,\quad
 v=v_j^+/(a\epsilon),\quad \psi=\psi_{j-1},\quad r_*=r_{j-1}.
\]
The assumptions \eqref{e:three}--\eqref{e:previousmass} hold. Indeed $\cM_{j-1}=Q^{6400}$, so the preceding mass is less than $e^{-\sqrt\cM}$. By \eqref{e:radii}, $D_*^2\delta\ll r_{j-1}$. At time zero all older scalars equal one on $\Omega_{2D_*}$ and all subsequent ones have support inside $B_{\gamma w}$.

For the Taylor estimate on $V=\U(P_{j-1}\psi_{j-1})$, telescope the inputs of the operator as follows
\[
 P_{j-1}\psi_{j-1}
 =\sum_{i<j}a_i(q_i-1)\psi_i+
   \sum_{2\le i<j}P_{i-1}(\psi_i-\psi_{i-1}).
\]
On $|z|\le r_{j-1}/4$, the contributions to $D_z^n V$ for $n\ge1$ are bounded, respectively, by
\[
 C^{n+1} n!\,\frac{a_i}{r_i^n},\qquad
 C^{n+1} n!\,\frac{\mathfrak m_{i-1}}{r_i^{2+n}} .
\]
This follows from \eqref{e:k} by integration and separation. Note the use of the mass at the \emph{preceding} radius. We have $a_i/r_i\le C H_i$ and $\mathfrak m_{i-1}/r_i^3\ll1$. Thus, for $n\ge2$,
\begin{equation}\label{e:telescope}
 \delta^{n-1}|D_z^n V|\le C^{n+1}n!\,Q^{100}(\delta/r_{j-1})^{n-1}.
\end{equation}
Since $V(0)=0$ and $DV(0)=M_{j-1}$, the order two bound proves \eqref{e:taylorprevious}, using $Q^{100}D_*^5\delta/r_{j-1}\ll1$. On $|X|,|Y|\le 2 R_b$ the Taylor remainder divided by $\delta$ satisfies the first inequality in \eqref{e:givenfields}, with room to spare. Use the order two bound times $C R_b^2$ and $C R_b$ for orders zero and one, and \eqref{e:telescope} directly for the rest. Replacing $V$ by $\U(P_{j-1}\mathbf1_{\Omega_{D_*}^c})$ there costs, at rescaled order $n$ after division by $\delta$, at most
\[
 C^{n+1}n!\,\mathfrak m_{j-1}\delta^{-3} D_*^{-2-n}.
\]
The difference of the inputs is supported at distance at least $c\delta D_*$ and has mass at most $\mathfrak m_{j-1}$.

Lemma~\ref{l:far} now applies. Its estimate \eqref{e:farq} multiplied by $\nu$ verifies the remaining bound in \eqref{e:givenfields}, since
\[
 H\left(\frac{\cM^5}d+\frac{R_b}{D_*^{1/2}}+e^{-\cM}\right)
 \le Q^{C}/D=o(D^{-9/10}).
\]
We conclude that $V_0=V_0^o$. By homogeneity of the velocity kernel with the cutoff rescaled, the operator in \eqref{e:one} is precisely the one with velocity \eqref{e:velocitysharp}. Lemmas~\ref{l:oldmass} and~\ref{l:comparison} give
\[
 \int_{\Omega_{D_*}}|P_{j-1}|\dd z\le e^{-\cM^2},
 \qquad\int_{\Omega_D}|q_j-W|^2\dd z\le e^{-\cM/8}.
\]
The first assertion in \eqref{e:recovery} follows since $W=1$ on $B_{r_j}$.

We finish the induction by comparing $M_j^o$ with \eqref{e:newmatrix}. The difference of the old contributions is $D\U(P_{j-1}(\psi_j-\psi_{j-1}))(0)$ and costs at most $C\mathfrak m_{j-1}/r_j^3$. For the new contribution write $\U=(\U-K_{\delta d})+K_{\delta d}$. The derivative of the far part applied to $a_j(q_j-1)$ is bounded by \eqref{e:farq} at order one times $\nu$. Omitting its input on the central disk changes this derivative by at most $Ca_j r_j^2$, since there the far kernel is the smooth periodic remainder. For the near part subtract $W-1$, which already vanishes on that disk. The error is exactly the derivative at zero of
\[
 a_j K_{\delta d}((q_j-W)\psi_j).
\]
The differentiated kernel times $\psi_j$ has $L^2$ norm at most $C_\gamma\delta^{-2}$ and uses only $\Omega_D$. Thus
\[
 |M_j^o-\widehat M_j|\le
 C\left(\frac{\mathfrak m_{j-1}}{r_j^3}
      +a_j\delta^{-2}e^{-\cM/16}+D^{-9/10}+a_jr_j^2\right)<\rho_j/2.
\]
The cutoff at the origin is essential in this last use of the $L^2$ estimate. This proves \eqref{e:recovery}.

\subsection{Proof of Theorem~\ref{t:main}}

At time $T$, Lemma~\ref{l:stretch} and \eqref{e:recovery} give $|M_j^o(T)|\ge cH_j\to\infty$. On the other hand the partial sums $P_j(0,\cdot)$ have uniformly bounded second derivatives. By assumption they have all been transported up to time $T$ by one and the same smooth flow. Consequently $\sup_j\|P_j(T,\cdot)\|_{C^2}<\infty$. The values and first derivatives vanish at zero, so that
\[
 |M_j^o(T)|\le C\int_{\T^2}|z|^{-3}|P_j(T,z)|\dd z
 \le C'\int_{\T^2}|z|^{-1}\dd z<\infty
\]
uniformly in $j$. This is a contradiction.

Thus at least one initial value $\theta_0$ in \eqref{e:sumdata} has maximal smooth time at most $T$. To obtain zero average we simply replace $\theta_0$ by
\[
 \theta_0(x)-\frac{1}{(2\pi)^2}\int_{\T^2}\theta_0(y)\dd y .
\]
Since $\U$ annihilates constants, this amounts to subtracting the same constant from the solution at every time. The velocity and the maximal time of existence are unchanged. The new initial datum is still even and has a strict maximum at the origin where all its derivatives of positive order vanish. The integral in Theorem~\ref{t:main} diverges by Section~\ref{s:continuation}. This proves Theorem~\ref{t:main} once we establish Propositions~\ref{p:one} and~\ref{p:first}.

\section{Writing an equation for the level sets}\label{s:graphs}

We turn to the proofs of Propositions~\ref{p:one} and~\ref{p:first}. An advantage of writing an equation for the level sets is that we can work entirely in the two regions where the shear profile varies. The horizontal velocity is bounded away from zero there. Another advantage is that the linearized equation has a useful symmetry.

We will solve two different problems for the graphs. In the first we prescribe the size of the wave in one period. In the second we put many copies of this wave side by side. We allow a different error in each period, due for example to the far ends of the strip. Even though the error is small, we cannot use the estimate for the first problem in the second one. Indeed, by making the period large we introduce a whole set of unstable frequencies between zero and the frequency of the wave. This is the reason for keeping track of the period in the estimates below.

\subsection{Graphs}

Let $b$ be a smooth even function of $y$ and let
\[
 p=-b',\qquad \varphi=\sqrt{|p|},\qquad \sg(y)=\sign y.
\]
We will use two choices of $b$. In one, $y\in\R$ and $b$ is a bump function. In the other, $y\in\T$ and we take $-\pi<y\le\pi$. In both cases $p$ has support in two closed intervals $E_+$ and $E_-=-E_+$, at positive distance from zero and, in the periodic case, from $\pi\Z$. We write $E=E_+\cup E_-$. On the interior of $E_+$, $p$ is positive, and $p=\sg\varphi^2$. We take $\varphi$ smooth, flat at the endpoints of the two intervals. Throughout the rest of the paper $E$ in the graph equation denotes this set of labels.

For a real function $Z(x,y)$ on $y\in E$, small in $C^1$, define a scalar $\theta_Z$ by
\begin{equation}\label{e:graph}
 \theta_Z(x,y+Z(x,y))=b(y).
\end{equation}
Fill the gaps with the corresponding constants. For the solutions we construct, $Z(-x,-y)=-Z(x,y)$ and consequently $\theta_Z$ is even. We allow general variations of $Z$ in the estimates below. One can extend $Z$ across the gaps with small $C^1$ norm and use \eqref{e:graph} everywhere. The scalar is independent of the extension. When estimating a finite number of derivatives we use a bounded linear extension in the full $C^i$ and $H^i$ norms up to the required order, commuting with horizontal translations and reflection. For instance at a left endpoint one can extend by $\sum_{j=1}^{m+1}c_j Z(x,y_0+j(y_0-y))$ near the endpoint, where $\sum c_j(-j)^i=1$ for $0\le i\le m$, then multiply by a cutoff. Use reflection for the opposite interval. We can require the extension to vanish outside a fixed neighborhood of $E$. If $F\in H^m(E)$, the zero extensions of $pF$ and $\varphi F$ are in $H^m$, by flatness and the same extension.

In the time variable $s$ and the horizontal variable $x$ of \eqref{e:phase}, the spatial gradient in units of the width is $(\lambda\partial_x,\partial_Y)$. We take $x\in\R/(2\pi N\Z)$, where $N$ is a positive integer. We use $N=1$ to construct the wave and a much larger integer to include the effect of the ends of the strip. Sobolev norms on the long cylinder use \emph{unnormalized} measure $\,\dd x\dd y$. This convention will be important. On the square torus $\lambda=N=1$.

Let $\cV(Z)$ be the velocity produced by $\theta_Z$, evaluated at $(x,y+Z(x,y))$. We use either the full velocity or the one given by $K_d$ in \eqref{e:near}, in each case in the variables $(X,Y)=(x/\lambda,Y)$. For the full operator on the cylinder the potential has multiplier
\[
 ((\lambda k)^2+\xi^2)^{-1/2},\qquad k\in N^{-1}\Z,\quad \xi\in\R.
\]
We always take a derivative or discard an additive constant in the potential at $k=0$. Equivalently the velocity is computed by lifting the horizontal variable to the line and using the planar kernel. For the square torus use $\xi\in\Z$ and set the zero multiplier to zero.

Add to this velocity a horizontal shear $(\widehat B Y,0)$ and a prescribed vector field $\Phi(x,Y)$, also evaluated on the graph. Write the resulting velocity as $(A_Z,C_Z)$. A level set moves with the flow if
\begin{equation}\label{e:graphflow}
 Z_s=\mathcal F(Z):=C_Z-\lambda A_Z Z_x .
\end{equation}
The vertical velocity of a particle with fixed label $y$ is $Z_s+\lambda A_Z Z_x$. In fact, differentiating \eqref{e:graph} gives
\[
 (\partial_s\theta_Z,\partial_x\theta_Z,\partial_Y\theta_Z)(x,y+Z)
   =\frac{p(y)}{1+Z_y}(Z_s,Z_x,-1).
\]
Thus an error $F=Z_s-\mathcal F(Z)$ gives an error $p F/(1+Z_y)$ in the scalar equation, composed with the change of vertical variables. In the constant regions the scalar equation holds automatically, including at each endpoint of $E$ by flatness. The affine shear in this formula is precisely $\widehat B Y$ because of \eqref{e:affine} and \eqref{e:phase}. The same identities hold for the first strip with $\widehat B=0$ and with the shear profile before its normalization to the interval $[0,1]$.

We need a formula for the linearization at a nonflat graph. Let
\begin{equation}\label{e:Tg}
 T_Z q(x,y)=\iint G\left(\frac{x-x'}{\lambda},y-y'+Z(x,y)-Z(x',y')\right)
 q(x',y')\frac{\dd x'}{\lambda}\dd y'.
\end{equation}
Here $G$ is the potential kernel, either $1/(2\pi|z|)$ on the lift, the periodic potential on the square, or $G^{\rm cut}_d$. The label $y'$ ranges over $E$. Only differences, derivatives or integrals with the divergent constant canceled are used for the full kernel on the lift. Integration by parts gives
\begin{equation}\label{e:Vgraph}
 \cV(Z)=\big(T_Z p,\ \lambda T_Z(pZ_x)\big).
\end{equation}
For example, in the first component the derivative $-\partial_Y\theta_Z=p/(1+Z_y)$ is multiplied by the Jacobian $1+Z_y$. For the full kernel both integrals are well defined since $\int p=0$ and $pZ_x$ has zero horizontal average.

\begin{lemma}\label{l:variation}
For the right hand side of \eqref{e:graphflow} we have
\begin{equation}\label{e:variation}
 \mathcal F'(Z)f=\lambda\partial_x\big(-A_Z f+T_Z(pf)\big)
     +(\lambda\partial_x\Phi_1+\partial_Y\Phi_2)(x,y+Z) f.
\end{equation}
In particular for the full velocity, $\Phi=0$ and $\widehat B=B$ the linearization at zero is
\begin{equation}\label{e:flatsymbol}
 \cL_{\lambda,B} f=\lambda\partial_x\big(-U_B f+T_0(pf)\big),
 \qquad U_B(y)=U(y)+By,\qquad U=|D_y|^{-1}p .
\end{equation}
\end{lemma}

\begin{proof}
Let $P_Z$ be the potential of $\theta_Z$ in the variables $(X,Y)$, so the velocity at any point is $(-\partial_Y P_Z,\partial_X P_Z)$. The contribution of this velocity to $\mathcal F$ is
\[
 \partial_X P_Z(x/\lambda,y+Z)+\lambda Z_x\partial_Y P_Z(x/\lambda,y+Z)
   =\lambda\partial_x\big[P_Z(x/\lambda,y+Z)\big].
\]
We can use a potential defined up to a constant, since the constant disappears on differentiation. In varying the evaluation point we get $-\cV_1(Z)f$ inside the derivative. In varying the scalar at a fixed point we get $pf/(1+Z_y)$ by \eqref{e:graph}. The Jacobian again cancels, giving $T_Z(pf)$. The external terms follow by the product rule. The derivatives of $\Phi$ in \eqref{e:variation} are taken before evaluation. Finally, the horizontal component for the flat shear is $|D_y|^{-1}p$.
\end{proof}

Multiplying \eqref{e:variation} by the fixed weight $\sg\varphi$ gives a closed equation for $v=\sg\varphi f$, since $pf=\varphi v$. In particular the potential term becomes $\lambda\sg\varphi\partial_x T_Z(\varphi v)$. We do not divide by $\varphi$ to recover an estimate for $f$.

\subsection{Estimates for the kernels}\label{s:kernelbounds}

We give the details of some estimates we will use several times. For the moment take $\lambda=1$ in a horizontal variable of period $P$ bounded below by a fixed positive constant. For the cutoff kernel assume $d$ sufficiently large compared with the vertical extent of the strip. All constants below are independent of $P,d$. A horizontal change of variables $x=\lambda X$ costs at most fixed powers of $\lambda+\lambda^{-1}$ at each fixed order. In particular it costs a bounded factor when $\lambda$ stays in a compact subset of $(0,\infty)$. Equivalently one may use the kernels with the corresponding metric in the following proof.

\begin{lemma}\label{l:kernel}
Let $m\ge7$. For $Z$ small in $C^{m+2}$ and $f$ small in $H^m$ we have
\begin{align}
 \|\cV(Z)-\cV(0)\|_{C^{m+1}}&\le C_m\|Z\|_{C^{m+2}},\label{e:smoothV}\\
 \|\cV(Z+f)-\cV(Z)\|_{H^m}&\le C_m\|f\|_{H^m},\label{e:vbound}\\
 \|\cV(Z+f)-\cV(Z)-\cV'(Z)f\|_{H^m}&\le C_m\|f\|_{H^m}^2,\label{e:vquad}\\
 \|\partial_x(T_Z-T_0)q\|_{H^m}&\le C_m\|Z\|_{C^{m+2}}\|q\|_{H^m}.\label{e:tbound}
\end{align}
In \eqref{e:tbound} we assume $q$ has zero extension in $H^m$. The same estimate holds if on both sides we take only the derivatives of total order at most $m$ with at most $j$ derivatives in $y$, for any $0\le j\le m$. With horizontal derivatives alone it holds in $H^i_x L^2_y$ for $0\le i\le m$, with no boundary condition on $q$. We also have $\|T_Z-T_0\|_{2\to2}\le C\|Z\|_{C^1}$.

The maps for the self-induced velocity and the differentiated potential have expansions in homogeneous multilinear operators at zero. At degree $n$ the estimates above hold with constants $C_m^{n+1}$ times the product of the input norms, using $C^{m+2}$ for smooth inputs and $H^m$ for the varying inputs of \eqref{e:vbound}--\eqref{e:vquad}. In estimates for positive degree terms in the velocity and for the differentiated potential, replacing the full kernel on the cylinder by the cutoff kernel changes the operators by terms with an additional factor $1/d$ in the bounds. The flat velocities differ by at most $C_m/d$ in $C^m$.
\end{lemma}

\begin{proof}
Write $a=(x,y)$, $z=(z_1,z_2)$, $\Delta_z f=f(a)-f(a-z)$, and $\mathcal R=J\grad G$. The homogeneous term of degree $n\ge1$ in the velocity, polarized, is
\begin{equation}\label{e:expansion}
 \frac1{n!}\int \partial_2^{n-1}\mathcal R(z)\,
 b'(y-z_2)\prod_{i=1}^n\Delta_z f_i\dd z .
\end{equation}
For the horizontal component this follows immediately from \eqref{e:Vgraph}. For the vertical component expand $T_Z(pZ_x)$ and integrate the input horizontal derivative by parts using
$\partial_{z_1}(\Delta_z Z)^n=n(\Delta_z Z)^{n-1} Z_x(a-z)$.
One can first omit a disk of radius $\epsilon$ in this computation. The boundary term tends to zero, since $\partial_2^{n-1}G$ is of order $|z|^{-n}$ and there are $n$ differences. The terms at horizontal infinity tend to zero as well. The Taylor series for the potential converges for small Lipschitz norm of the extension. Indeed near zero the derivative of order $i$ divided by $i!$ is bounded by $C^{i+1}|z|^{-1-i}$, and each difference supplies a factor $|z|$. Away from zero use the horizontal tail and the cancellation at degree zero. In the cutoff case the vertical cutoff is one at all the distances involved, and in the periodic case use the analytic remainder of the kernel. This justifies \eqref{e:expansion} for smooth inputs.

In \eqref{e:expansion} the size of the kernel including $1/n!$ is at most $C^{n+1}|z|^{-1-n}$. Differentiate with respect to $a$ at fixed $z$. If every input is bounded in $C^{m+2}$, every difference, even after $m+1$ derivatives, contributes a factor $|z|$. The remaining singularity $1/|z|$ is integrable. This proves \eqref{e:smoothV}.

If some inputs are only in $H^m$, differentiate at most $m$ times and choose one of the $H^m$ inputs to estimate in $L^2$. Choose the one with more than $m-4$ derivatives on it if there is one. There cannot be two since $2(m-3)>m$. All other differentiated inputs have two derivatives bounded in the uniform norm by the Sobolev embedding on fixed size rectangles. The constants are independent of the length of the cylinder.

In the unit disk, keep the full difference of the input chosen for the $L^2$ estimate. In all other factors replace the differences by $\grad f_i(a)\cdot z$, with the appropriate differentiated $f_i$, and replace the derivative of $b'$ by its value at $y$. The error is bounded by $C_m^{n+1}|z|^{-1}$ times the remaining difference and the other input bounds. It is estimated in $L^2$ by translation and integration. The leading kernel multiplying this difference is homogeneous of degree $-2$ and odd. Indeed $\partial_2^{n-1}\mathcal R$ has parity $(-1)^n$ and we multiply by $n-1$ linear factors. Expanding these factors gives at most $2^{n-1}$ convolutions with bounded coefficients at the output point.

For completeness, the Fourier multiplier of
\[
 \mathbf1_{\{\epsilon<|z|<1\}}|z|^{-2}\Omega(z/|z|)
\]
for an odd $\Omega$ has absolute value at most $C\|\Omega\|_{L^1(\mathbb S^1)}$ independently of $\epsilon$. The cosine cancels and the sine integral $\int_\epsilon^1\sin(tr)\dd r/r$ is bounded uniformly in $t$. The same calculation applies to the frequencies of a cylinder. This proves the desired $L^2$ bound by Plancherel, since the part of the remaining difference evaluated at the output integrates to zero. On $|z|\ge1$ the vertical distances are bounded and the horizontal tail is bounded by $C_m^{n+1}(1+|z_1|)^{-2}$. Its integral for $|z_1|\ge d/2$ costs $C_m^{n+1}/d$, including terms in which the horizontal cutoff was differentiated. For the square torus we only have to consider the unit disk and a smooth remainder. The latter satisfies bounds with constants $C_m^{n+1}$ after division by $n!$, as follows by summing the differentiated Euclidean kernels over the nonzero translates. The number of terms from differentiation and polarization can be absorbed into $C_m^{n+1}$. Summing the expansions proves \eqref{e:vbound} and~\eqref{e:vquad}.

Let us verify that by density we obtain the velocity of the scalar in \eqref{e:graph}. Approximate the $H^m$ inputs by smooth functions. At fixed period, the changes of vertical variable converge in $C^1$, with Jacobians between $1/2$ and $2$. The scalars converge in $L^2$ by \eqref{e:graph}, since their vertical supports stay bounded. Their velocities converge in $L^2$ by \eqref{e:riesz} and Plancherel. Composition with the changes of variable is uniformly bounded in $L^2$ and converges strongly on each fixed $L^2$ function, by approximation by continuous functions of compact support. Thus the limit in the expansion agrees with the velocity evaluated on the graph. This argument does not require uniform convergence of the changes of variable as the period increases.

For $T_Z-T_0$ the kernel of degree $n$ is
\[
 \frac1{n!}\partial_2^n G(z)\prod_{i=1}^n\Delta_z Z_i.
\]
It is bounded by $C^{n+1}|z|^{-1}\prod_i\|Z_i\|_{C^1}$ near zero, with an integrable horizontal tail. This gives the $L^2$ bound. For $\partial_x(T_Z-T_0)$ take the first derivative holding the input point fixed. This differentiates either the kernel or one graph at the output. Replacing the remaining differences by their linear parts gives odd homogeneous kernels of degree $-2$ as before, with integrable errors. There is no extra term from the boundary of an omitted disk, since the leading term before differentiation is even of degree $-1$ and the normal factor is odd. Take subsequent derivatives at fixed $z$, distributing them over the coefficients, differences and input $q(a-z)$. No more vertical derivatives on $q$ are used than on the output. This proves \eqref{e:tbound} and its stated variants. The smooth parts and the horizontal tails are estimated as in \eqref{e:expansion}. For the flat term $\partial_x T_0$ the full multiplier has modulus at most one and the discarded tail has integral $O(1/d)$. The flat velocity bound follows directly by integrating the discarded velocity kernel over the strip.
\end{proof}

\begin{remark}\label{r:period}
For $P<1$ the same proof costs a power of $1+P^{-1}$ per input, by repeating the period on a rectangle of fixed size in the Sobolev embedding. Thus for $\lambda$ between a fixed positive constant and $Q^{3000}$ we may use bounds $Q^{C_m}$ for any fixed number of derivatives and variations, in a ball of radius $Q^{-C_m}$ if necessary. For $\lambda$ in a fixed compact subset of $(0,\infty)$ the coefficients of the expansions are Lipschitz in $\lambda$ with the same types of bounds. To see this directly, differentiate $\lambda^{-1}G(z_1/\lambda,z_2)$ in $\lambda$. The homogeneous terms retain their degree and parity. For the flat differentiated potential one can also differentiate the multiplier $i\lambda k/((\lambda k)^2+\xi^2)^{1/2}$. For the cutoff kernel the extra factors from differentiating the cutoff are bounded on its transition.
\end{remark}

We record two consequences. First, if $Z$ consists of a single real harmonic, that is, the frequencies $1$ and $-1$, every term of first order in $Z$ in $\mathcal F'(Z)-\mathcal F'(0)$ for the self-induced velocity shifts a horizontal frequency by exactly $1$ or $-1$. This follows by translation invariance of the multilinear operators. In particular such a term cannot take frequencies close to $\pm1$ into the same set.

Second, it is useful to keep one real transport term separate in the nonlinear problem. For a smooth reference $Z$ we have
\begin{equation}\label{e:quasilinear}
 \mathcal F(Z+f)-\mathcal F(Z)
 =\mathcal F'(Z)f-\lambda(A_{Z+f}-A_Z)f_x+\mathcal Q_Z(f).
\end{equation}
If $\lambda$ is in a fixed compact subset of $(0,\infty)$, $Z$ small in $C^{m+2}$, and $\widehat B$ and $\|\Phi\|_{C^{m+2}}$ bounded, then
\begin{equation}\label{e:quadratic}
 \|\lambda(A_{Z+f}-A_Z)\|_{H^m}\le C_m\|f\|_{H^m},
 \qquad \|\mathcal Q_Z(f)\|_{H^m}\le C_m\|f\|_{H^m}^2 .
\end{equation}
For $m\ge8$, differences of the two expressions have bounds $C_m\|f-g\|_{H^{m-1}}$ and $C_m(\|f\|_{H^m}+\|g\|_{H^m})\|f-g\|_{H^{m-1}}$, respectively. Indeed, after the indicated term is extracted the only horizontal derivative outside the velocities falls on $Z$. Apply Lemma~\ref{l:kernel} and the ordinary estimates for composition for the prescribed field. These estimates use only uniform norms of the smooth reference, even if it is repeated many times.

In fixed time estimates involving a weight $\omega(s)>0$, we will write
\[
 \|F\|_{\omega,X;I}=\sup_{s\in I}\frac{\|F(s)\|_X}{\omega(s)}
\]
for any spatial norm $X$. We often omit $I$ if it is clear from the context. We use the corresponding essential supremum when the functions are only defined almost everywhere. No differentiability in time of the prescribed fields will be used.

\section{The linearized equation at a shear}\label{s:spectrum}

In this section we use the full velocity operator. We first consider the strip with $y\in\R$. We choose the profile $b$ once and for all. We will need estimates even for horizontal frequencies very close to zero.

\subsection{The profile in the strip}

Take $\phi\in C^\infty_c(\R)$ supported in $[0,1]$, positive in $(0,1)$, of integral one and with a smooth square root. Fix a sufficiently small $\epsilon_0>0$ and set
\begin{equation}\label{e:profile}
 p(y)=\epsilon_0^{-1}\phi((y-1)/\epsilon_0)\quad (y>0),
 \qquad p(-y)=-p(y),\qquad b(y)=\int_y^\infty p(z)\dd z .
\end{equation}
Thus $b=1$ in $[-1,1]$ and $b=0$ outside $[-1-\epsilon_0,1+\epsilon_0]$. The horizontal velocity is
\[
 U(y)=-\frac1\pi\int\log|y-z|\,p(z)\dd z.
\]
It is odd and
\begin{equation}\label{e:flatvelocity}
 U'(0)=\frac1\pi\int\frac{p(z)}z\dd z>0,\qquad
 U(y)=\frac1\pi\log(1/\epsilon_0)+O(1)\quad (y\in E_+).
\end{equation}
The last estimate follows by scaling on $E_+=[1,1+\epsilon_0]$. In particular the sign of $U_B=U+By$ agrees with that of $p$ in the interior of $E$ for every $B\ge0$.

Consider a positive horizontal frequency $k$ in $x$ and write $\kappa=\lambda k$. We obtain the equations for the negative frequencies by conjugation. The zero frequency has zero derivative under \eqref{e:flatsymbol}. Put
\[
 G_\kappa=(\kappa^2-\partial_y^2)^{-1/2},\qquad
 \mathcal B=|U_B|-\varphi G_\kappa\varphi .
\]
Functions defined on $E$ are extended by zero before applying $G_\kappa$, then the output is restricted to $E$ when appropriate. On the mode $k$, the equation for the graph displacement and the one for $v=\sg\varphi Z$ read
\begin{equation}\label{e:unweighted}
 Z_s=-i\kappa\big(U_B Z-G_\kappa(pZ)\big),\qquad
 v_s=-i\kappa\sg\mathcal B v .
\end{equation}
Notice that the change of unknown is independent of both $\kappa$ and $B$.

Write $v=e+\sg f$ with $e,f$ even. On the even subspace of $L^2(E)$ let
\[
 \cD=\mathcal B|_{\rm even},\qquad
 \cK=(\sg\mathcal B\sg)|_{\rm even}.
\]
These are bounded self-adjoint operators for every $\kappa>0$ and $B\ge0$. We have
\begin{equation}\label{e:pair}
 e_s=-i\kappa\cK f,\qquad f_s=-i\kappa\cD e.
\end{equation}
In particular the form
\begin{equation}\label{e:form}
 \ip e{\cD e}+\ip f{\cK f}
\end{equation}
is conserved when the parameters are fixed. We take the $L^2$ inner product linear in its second argument.

\subsection{The two quadratic forms}

We use the notation
\[
 \ell_\kappa=1+\log^+(1/\kappa),\quad \mathfrak b=1+B,\quad
 \vartheta=\min(1,B+\kappa^2\ell_\kappa),\quad
 u=\varphi/\|\varphi\|_2,\quad \Pi=u\otimes u.
\]

\begin{lemma}\label{l:blocks}
With $\epsilon_0$ in \eqref{e:profile} sufficiently small the following bounds hold uniformly for $\kappa>0$, $B\ge0$,
\begin{align}
 \cD/\mathfrak b&=A-m_*\Pi,\qquad
 m_*=\frac{\|\varphi\|_2^2}{\pi\mathfrak b}\log^+(1/\kappa),\qquad
 \|A\|\le C,\quad A|_{u^\perp}\ge c\,\id ,\label{e:blocksD}\\
 c(\vartheta\Pi+\id-\Pi)&\le\cK/\mathfrak b
             \le C(\vartheta\Pi+\id-\Pi),\qquad
 \|(\id-\Pi)\cK u\|\le C\mathfrak b\vartheta.\label{e:blocksK}
\end{align}
A restriction in a form inequality means that the inequality holds on the indicated subspace. The least spectral value
\[
 \Delta(\kappa,B)=\inf\spec(\cD/\mathfrak b)
\]
is a simple isolated eigenvalue whenever it is smaller than a fixed positive constant. For each $B$ it vanishes at exactly one $\kappa_c(B)>0$, with $\partial_\kappa\Delta>0$ there. It is negative for $0<\kappa<\kappa_c(B)$.
\end{lemma}

\begin{proof}
The kernel of $G_\kappa$ at vertical distance $v$ is
\[
 \frac1{2\pi}\int_0^\infty e^{-t-\kappa^2 v^2/(4t)}\frac{\dd t}t .
\]
For $r=\kappa|v|$ small it is
\begin{equation}\label{e:logkernel}
 \frac1\pi\big(\log(1/\kappa)-\log|v|+c_0\big)
       +O(r^2(1+|\log r|)).
\end{equation}
The error satisfies the same bound after $\kappa\partial_\kappa$. In fact $r\partial_r$ of the integral including the constant in front equals $-\pi^{-1}\int_0^\infty e^{-u-r^2/(4u)}\dd u$. Split this integral at $r^2$ and 1 to estimate its difference from $-1/\pi$, then integrate in $r$. For large $\kappa$ we have $\|G_\kappa\|_{2\to2}\le1/\kappa$.

The only unbounded part of the integral operator in $\cD$ as $\kappa\to0$ is the first term in \eqref{e:logkernel}. It gives exactly the term $-m_*\Pi$ in \eqref{e:blocksD}. To see the lower bound on $u^\perp$, take $F$ even and orthogonal to $\varphi$. Both $\varphi F$ and $\sg\varphi F$ have mean zero on \emph{each} interval. Their quadratic forms for $G_\kappa$ are bounded above by the corresponding forms for the logarithmic kernel at $\kappa=0$, by monotonicity of the multiplier. On each interval we can subtract the constant $\pi^{-1}\log(1/\epsilon_0)$ from this kernel. The remaining kernel with the two factors $\varphi$ has Hilbert--Schmidt norm bounded independently of $\epsilon_0$, by scaling and the square integrability of the logarithm. The cross terms between the intervals have the same bound. In view of \eqref{e:flatvelocity}, this proves a lower bound $c\mathfrak b$ on $u^\perp$ for both $\cD$ and $\cK$. From now on we fix $\epsilon_0$ and allow the constants to depend on it.

For $\cK$ the constant term in \eqref{e:logkernel} cancels by oddness. At $\kappa=B=0$ we have $\cK u=0$, because $G_0 p=U$ in the odd space. The change of $\cK$ in operator norm near this point is $O(B+\kappa^2\ell_\kappa)$ by \eqref{e:logkernel}. Its quadratic form on $u$ increases by an amount comparable to $B+\kappa^2\ell_\kappa$. Indeed the contribution of $B$ is immediate, and
\[
 \int_{\R}|\widehat p(\xi)|^2
 \left(\frac1{|\xi|}-\frac1{\sqrt{\xi^2+\kappa^2}}\right)\frac{\dd\xi}{2\pi}
 \asymp \kappa^2\ell_\kappa .
\]
Here $\widehat p(\xi)=-i\xi\int b+O(|\xi|^3)$ at zero and the logarithm comes from $\kappa<|\xi|<c$. The off-diagonal block is bounded by the norm of the change and its square is absorbed using the positive lower bound on $u^\perp$. This proves \eqref{e:blocksK} near $(0,0)$. Away from this point use strict increase of the form in $\kappa$ or $B$, the compactness of the integral operator on the intervals and the bounds for large parameters. In particular $\cK$ is positive invertible for $\kappa>0$.

Finally $\cD/\mathfrak b$ is a compact perturbation of multiplication by a uniformly positive function. The gap on $u^\perp$ gives simplicity below this gap by the variational characterization. The least value tends to $-\infty$ as $\kappa\to0$ with $B$ fixed and is positive for large $\kappa$. At every isolated lowest eigenvalue below the gap its derivative in $\kappa$ is strictly positive, by the strictly negative derivative of the multiplier of $G_\kappa$ and $\varphi>0$ almost everywhere on $E$. This proves the last assertions.
\end{proof}

\subsection{The growing and decreasing solutions}

Set $\mathcal H=\cK^{1/2}\cD\cK^{1/2}$. In the variables $(\cK^{-1/2}e,\cK^{1/2} f)$ the matrix on the right of \eqref{e:pair} for fixed parameters is
\[
 -i\kappa\begin{pmatrix}0&\id\\ \mathcal H&0\end{pmatrix}.
\]
If $\Delta<0$, the operator $\mathcal H$ has one simple negative eigenvalue, say $-z^2$, $z>0$. Write $\sigma=\kappa z$. We put $\sigma=0$ when $\Delta\ge0$. For a real unit eigenvector $w$ of the negative eigenvalue set
\[
 q=\cK^{1/2}w/z,\qquad P=\cK^{-1/2}w.
\]
Then
\begin{equation}\label{e:critical}
 \cD q=-zP,\qquad \cK P=zq,\qquad
 \ip q{\cD q}=-1,\quad \ip P{\cK P}=1,\quad \ip qP=1/z.
\end{equation}
The two solutions $(q,\pm iP)e^{\pm\sigma s}$ have exponential growth and decay, respectively. The complementary space is given by
\[
 e\perp P,\qquad f\perp q .
\]
It is invariant and \eqref{e:form} is positive there. We give quantitative estimates, since the lower bound for $\cK$ on the whole space degenerates at small frequencies.

\begin{lemma}\label{l:complement}
Throughout the region $\Delta<0$,
\begin{equation}\label{e:complement}
 \ip e{\cD e}\asymp\mathfrak b\|e\|^2\quad(e\perp P),\qquad
 \ip f{\cK f}\asymp\mathfrak b\|f\|^2\quad(f\perp q).
\end{equation}
For bounded $m_*$ as in \eqref{e:blocksD}, the following estimates hold with constants depending on the bound,
\begin{equation}\label{e:nearcrit}
 z\asymp\mathfrak b\sqrt{|\Delta|},\qquad
 \|q\|\asymp(\mathfrak b|\Delta|)^{-1/2},\qquad
 \|P\|\asymp\mathfrak b^{-1/2}.
\end{equation}
For $m_*$ larger than a fixed constant we have
\begin{equation}\label{e:deep}
 z\asymp\mathfrak b\sqrt{m_*\vartheta},\qquad
 \|q\|\asymp(\mathfrak b m_*)^{-1/2},\qquad
 \|P\|\asymp(\mathfrak b\vartheta)^{-1/2}.
\end{equation}
Here the norms are in $L^2(E)$.
\end{lemma}

\begin{proof}
When $m_*$ is bounded, $\vartheta$ is bounded below. Thus $\cK/\mathfrak b$ and its inverse are uniformly bounded. Congruence by $(\cK/\mathfrak b)^{1/2}$ shows that the magnitude of the negative eigenvalue of $\mathcal H/\mathfrak b^2$ is comparable to $|\Delta|$, by testing the two Rayleigh quotients in both directions. There is a uniform positive gap on $w^\perp$ by the lower bound on a subspace of codimension one in \eqref{e:blocksD}. Since $e\perp P$ is equivalent to $\cK^{-1/2}e\perp w$, the estimates follow.

For large $m_*$ use the splitting $\R u\oplus u^\perp$ and write $q=q_0 u+q_1$. By \eqref{e:blocksK} and the block inverse formula, the lower right block of $(\cK/\mathfrak b)^{-1}$ is bounded above and below by positive constants, its off-diagonal blocks are bounded, and its upper left entry is comparable to $1/\vartheta$. Indeed the off-diagonal block of $\cK/\mathfrak b$ is $O(\vartheta)$ and the scalar Schur complement is comparable to $\vartheta$. Project the equation
\[
 \left(\cD/\mathfrak b+(z/\mathfrak b)^2(\cK/\mathfrak b)^{-1}\right)q=0
\]
onto $u^\perp$. The operator on $q_1$ is bounded below by $c(1+(z/\mathfrak b)^2)$ and the off-diagonal block is bounded by $C(1+(z/\mathfrak b)^2)$. Thus $\|q_1\|\le C|q_0|$, which proves the second estimate of \eqref{e:complement} by \eqref{e:blocksK}.

Now $-1=\ip q{\cD q}$ gives $|q_0|\asymp(\mathfrak b m_*)^{-1/2}$. The identity $\ip q{\cK^{-1}q}=z^{-2}$ gives the estimate on $z$. Finally $P=-\cD q/z$ gives the estimate on $P$ and
$\|(\id-\Pi)P\|\le C m_*^{-1}\|P\|$.
Consequently if $e\perp P$, $|\ip ue|\le C m_*^{-1}\|e\|$. In \eqref{e:blocksD} the negative term on these vectors is bounded by $C m_*^{-1}\|e\|^2$ and the positive lower bound on $u^\perp$ gives the first estimate in \eqref{e:complement}.
\end{proof}

\subsection{Bounds for the evolution with constant parameters}

Let $\lambda_c=\kappa_c(0)$. We describe the bounds needed for $\cJ$, where the parameters will first be frozen at $B=0$ and $\lambda=\lambda_f$ close to $\lambda_c$. In this subsection $\mathcal S_\kappa(t)$ denotes the evolution of \eqref{e:pair} with $B=0$. For $\sigma>0$ let $\mathcal P_\pm$ denote the projections onto the two solutions with rates $\pm\sigma$, along the other solution and the space in \eqref{e:complement}. We take norms on the pair of $L^2$ spaces, or equivalently on $v$.

\begin{cor}\label{c:frozen}
At small $\kappa>0$ we have
\begin{equation}\label{e:smallgroup}
 \sigma\asymp\kappa^2\ell_\kappa,\qquad
 \|\mathcal P_\pm\|\le C/\kappa,\qquad
 \|\mathcal S_\kappa(t)\|\le C(1+|t|\kappa\ell_\kappa)e^{|t|\sigma}.
\end{equation}
Near the upper endpoint $\lambda_c$, on the unstable side, we have
\begin{equation}\label{e:uppergroup}
 \sigma\asymp\sqrt{\lambda_c-\kappa},\qquad
 \|\mathcal P_\pm\|\le C/ \sqrt{\lambda_c-\kappa}.
\end{equation}
On both sides and at the endpoint,
\begin{equation}\label{e:jointgroup}
 \|\mathcal S_\kappa(t)\|\le
 C\big(1+\min(|t|,|\lambda_c-\kappa|^{-1/2})\big)e^{|t|\sigma}.
\end{equation}
Wherever $\sigma>0$ the complementary evolution and the joint projection $\mathcal P_++\mathcal P_-$ are uniformly bounded. Away from the two endpoints the separate projections are bounded on the unstable side and the evolution is uniformly bounded on the stable side.
\end{cor}

\begin{proof}
In the unstable region write
\begin{equation}\label{e:xy}
 x_1=-\ip{\cD q}e=z\ip Pe,\qquad x_2=\ip{\cK P}f=z\ip qf,\qquad
 e_c=e-x_1q,\quad f_c=f-x_2P .
\end{equation}
The joint projection is bounded since $z\|q\|\|P\|\le C$ by Lemma~\ref{l:complement}. The complement preserves a uniformly equivalent norm by \eqref{e:complement}. The two scalar equations are $(x_1)'=-i\sigma x_2$, $(x_2)'=i\sigma x_1$. In the original norm the off-diagonal entries in the evolution of this pair cost at most
\[
 z(\|q\|^2+\|P\|^2)|\sinh(\sigma t)|.
\]
The bounds in \eqref{e:smallgroup} follow from \eqref{e:deep}, using $m_*\asymp\ell_\kappa$, $\vartheta=\kappa^2\ell_\kappa$ and $|\sinh(\sigma t)|\le\min(1,\sigma|t|)e^{\sigma |t|}$. Equation \eqref{e:nearcrit} gives the estimates near the upper endpoint from below.

In a neighborhood of $\lambda_c$, $\cK$ and its inverse are uniformly bounded and the simple eigenvalue of $\mathcal H$ through zero has strictly positive derivative there. This follows by differentiating the quadratic form at its null vector, since the terms differentiating $\cK^{1/2}$ vanish. The remaining spectrum has a positive gap. In the coordinates preceding \eqref{e:critical} the distinguished two dimensional equation on the stable side has the same bound with sine in place of hyperbolic sine. At zero use the limit, which is linear in $t$. Elsewhere the result follows from the positive form or Lemma~\ref{l:complement}.
\end{proof}

\begin{remark}\label{r:smallasymptotic}
At the lower end of the interval of instability we can compute the leading term explicitly. With $B=0$ we have
\begin{equation}\label{e:leading}
 \lim_{\kappa\downarrow0}
 \frac{\sigma(\kappa,0)}{\kappa^2\log(1/\kappa)}
 =\frac1{\sqrt{2}\,\pi}\int_\R b(y)\dd y .
\end{equation}
In fact, put $M_b=\int_\R b$ and $a_b=\|\varphi\|_2^2$. The integral used in the proof of Lemma~\ref{l:blocks} gives
\[
 \ip u{\cK u}=
 \frac{M_b^2}{2\pi a_b}\,\kappa^2\log(1/\kappa)+O(\kappa^2).
\]
To check the constant, on $\kappa<|\xi|<1$ replace $|\widehat p(\xi)|^2$ by $M_b^2\xi^2$ and the difference of the multipliers by $\kappa^2/(2|\xi|^3)$. The errors have integral $O(\kappa^2)$, as do the two omitted regions. The off-diagonal entries of $\cK$ in the splitting $\R u\oplus u^\perp$ have size $O(\kappa^2\ell_\kappa)$. Thus the reciprocal of the upper left entry of $\cK^{-1}$ differs from $\ip u{\cK u}$ by $O(\kappa^4\ell_\kappa^2)$. Taking the component along $u$ in $(\cD+z^2\cK^{-1})q=0$ and using $\|q_1\|\le C|q_0|$ as in Lemma~\ref{l:complement} gives
\[
 z^2\left(\frac{1+o(1)}{\ip u{\cK u}}\right)
 =\frac{a_b}\pi\log(1/\kappa)+O(1).
\]
This proves \eqref{e:leading}.

We can also see exactly how large the projections become. By \eqref{e:xy}, the growing coefficient is $(x_1-ix_2)/2$. Thus
\[
 \|\mathcal P_\pm\|=\frac z2(\|q\|^2+\|P\|^2),\qquad
 \lim_{\kappa\downarrow0}\kappa\|\mathcal P_\pm\|
 =\frac{a_b}{\sqrt2\, M_b}.
\]
Indeed $m_*|q_0|^2=1+O(1/m_*)$ by $\ip q{\cD q}=-1$ and \eqref{e:blocksD}. Hence $z^2\|P\|^2=\|\cD q\|^2=m_*+O(1)$, and we use \eqref{e:leading}. This is why we kept the two solutions together in the last bound in \eqref{e:smallgroup}.
\end{remark}

The multiplier $G_\kappa$ depends smoothly in operator norm on $\kappa>0$. Simple isolated eigenvalues and their projections are smooth there, as is seen by integrating the resolvent on a small circle. By the nonzero derivative at the crossing there is a choice
\begin{equation}\label{e:tuning}
 \lambda_f=\lambda_c-c_*\mu^2+O(\mu^4),\qquad c_*>0,\qquad
 z(\lambda_f,0)=\mu .
\end{equation}
This specifies the frequency used in \eqref{e:phase}. In particular the mode $k=1$ has growth rate exactly $h=\lambda_f\mu$.

\begin{remark}\label{r:thin}
To get an idea of the size of the interval of instability, let us compute its limit as $\epsilon_0\to0$, with $B=0$. In this limit the scalar is the characteristic function of a strip. We recover the growth rate for two fronts studied in \cite{Juckes,HSZ}, with our normalization of the kernel. See Figure~\ref{f:growth}.

Write the kernel of $G_\kappa$ as $\mathrm K_0(\kappa |y|)/\pi$, where $\mathrm K_0$ is the modified Bessel function. Put
\[
 d_\kappa=\frac{\log(2\kappa)-c_0-\mathrm K_0(2\kappa)}\pi,\qquad
 c_\kappa=\frac{\log(2\kappa)-c_0+\mathrm K_0(2\kappa)}\pi
\]
with $c_0$ from \eqref{e:logkernel}. For every $\kappa>0$ we have
\begin{equation}\label{e:thin}
 \lim_{\epsilon_0\to0}\sigma(\kappa,0)=
 \kappa\sqrt{\max(0,-d_\kappa c_\kappa)} .
\end{equation}
Indeed, on the upper interval we have
\[
 \frac{\cD u(y)}{u(y)}=\frac1\pi\int_{E_+}
 \left[\log\frac{y+y'}{|y-y'|}-\mathrm K_0(\kappa|y-y'|)
                       -\mathrm K_0(\kappa(y+y'))\right]p(y')\dd y' .
\]
For $\cK$ the last minus sign changes to a plus sign. The logarithms of $|y-y'|$ cancel. The two quotients tend uniformly in the interior of the interval to $d_\kappa$ and $c_\kappa$ respectively. We have $c_\kappa>0$, since it vanishes in the limit $\kappa\to0$ and $-r\mathrm K_0'(r)<1$ by the integral in the proof of Lemma~\ref{l:blocks}. Also $d_\kappa$ increases from $-\infty$ to $+\infty$.

To pass from these calculations on a single vector to \eqref{e:thin} observe that on $u^\perp$ the lower bounds for both forms tend to infinity like $\log(1/\epsilon_0)$, by the proof of Lemma~\ref{l:blocks}. The off-diagonal blocks are $o(1)$ since $\cD u=d_\kappa u+o(1)$ and $\cK u=c_\kappa u+o(1)$ in $L^2$. Thus $\cK^{-1}$ is uniformly bounded for fixed $\kappa>0$, and $\cK^{-1}u=c_\kappa^{-1}u+o(1)$. For any fixed $\xi\ge0$ we have
\[
 \inf\spec(\cD+\xi\cK^{-1})=d_\kappa+\xi/c_\kappa+o(1).
\]
Indeed, the upper bound follows by testing on $u$ and the lower bound by completing the square on $u^\perp$. The operator on the left is nonnegative if and only if $\mathcal H+\xi\id$ is nonnegative, that is, if and only if $\xi\ge\sigma^2/\kappa^2$. This proves \eqref{e:thin}, including the case $d_\kappa=0$. Taking $\xi=0$ and testing at two frequencies on opposite sides of the zero of $d_\kappa$ gives convergence of $\lambda_c$ to this zero.

For the drawing we used $c_0=\log 2+\int_0^\infty e^{-t}\log t\dd t$. To see this, split the integral defining $\mathrm K_0(r)$ at $r/2$ and change variables $t\mapsto r^2/(4t)$ in the first part. This gives $\int_{r/2}^\infty e^{-t-r^2/(4t)}\dd t/t$. Dropping $r^2/(4t)$ in the exponent costs $O(r)$. Integrate by parts to obtain the formula for $c_0$.
\end{remark}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=14.6cm,y=48cm]
 \fill[band!10] (.275917,.04) -- plot coordinates {
  (0.275917,0.0400000) (0.280000,0.0406803) (0.290000,0.0423257) (0.300000,0.0439388) (0.310000,0.0455164)
  (0.320000,0.0470552) (0.330000,0.0485523) (0.340000,0.0500045) (0.350000,0.0514087) (0.360000,0.0527617)
  (0.370000,0.0540604) (0.380000,0.0553016) (0.390000,0.0564821) (0.400000,0.0575985) (0.410000,0.0586475)
  (0.420000,0.0596255) (0.430000,0.0605289) (0.440000,0.0613540) (0.450000,0.0620966) (0.460000,0.0627527)
  (0.470000,0.0633177) (0.480000,0.0637871) (0.490000,0.0641555) (0.500000,0.0644177) (0.510000,0.0645677)
  (0.520000,0.0645989) (0.530000,0.0645042) (0.540000,0.0642756) (0.550000,0.0639043) (0.560000,0.0633801)
  (0.570000,0.0626914) (0.580000,0.0618252) (0.590000,0.0607657) (0.600000,0.0594944) (0.610000,0.0579892)
  (0.620000,0.0562226) (0.630000,0.0541601) (0.640000,0.0517568) (0.650000,0.0489527) (0.656620,0.0468361)
  (0.662862,0.0446165) (0.668726,0.0423000) (0.673978,0.0400000)
  } -- cycle;
 \draw[gray!42] (0,.02)--(.771,.02) (0,.06)--(.771,.06);
 \foreach \x in {.2,.4,.6}{
   \draw[gray!42] (\x,0)--(\x,.069);
   \draw (\x,0)--(\x,-.0016) node[below] {$\x$};
 }
 \foreach \y in {.02,.04,.06}{
   \draw (0,\y)--(-.006,\y) node[left] {$\y$};
 }
 \draw[->] (0,0)--(.8,0) node[below right] {$\kappa$};
 \draw[->] (0,0)--(0,.078) node[above] {growth rate};
 \node[below left] at (0,0) {$0$};
 \draw[marking,dashed] (0,.04)--(.78,.04) node[right] {$h$};
 \draw[band,very thick] plot coordinates {
  (0.000000,0.0000000) (0.010000,0.0002026) (0.020000,0.0006847) (0.030000,0.0013751) (0.040000,0.0022357)
  (0.050000,0.0032399) (0.060000,0.0043675) (0.070000,0.0056017) (0.080000,0.0069288) (0.090000,0.0083366)
  (0.100000,0.0098146) (0.110000,0.0113536) (0.120000,0.0129450) (0.130000,0.0145812) (0.140000,0.0162552)
  (0.150000,0.0179605) (0.160000,0.0196911) (0.170000,0.0214415) (0.180000,0.0232064) (0.190000,0.0249808)
  (0.200000,0.0267602) (0.210000,0.0285400) (0.220000,0.0303162) (0.230000,0.0320846) (0.240000,0.0338415)
  (0.250000,0.0355830) (0.260000,0.0373056) (0.270000,0.0390059) (0.275917,0.0400000) (0.280000,0.0406803)
  (0.290000,0.0423257) (0.300000,0.0439388) (0.310000,0.0455164) (0.320000,0.0470552) (0.330000,0.0485523)
  (0.340000,0.0500045) (0.350000,0.0514087) (0.360000,0.0527617) (0.370000,0.0540604) (0.380000,0.0553016)
  (0.390000,0.0564821) (0.400000,0.0575985) (0.410000,0.0586475) (0.420000,0.0596255) (0.430000,0.0605289)
  (0.440000,0.0613540) (0.450000,0.0620966) (0.460000,0.0627527) (0.470000,0.0633177) (0.480000,0.0637871)
  (0.490000,0.0641555) (0.500000,0.0644177) (0.510000,0.0645677) (0.520000,0.0645989) (0.530000,0.0645042)
  (0.540000,0.0642756) (0.550000,0.0639043) (0.560000,0.0633801) (0.570000,0.0626914) (0.580000,0.0618252)
  (0.590000,0.0607657) (0.600000,0.0594944) (0.610000,0.0579892) (0.620000,0.0562226) (0.630000,0.0541601)
  (0.640000,0.0517568) (0.650000,0.0489527) (0.656620,0.0468361) (0.662862,0.0446165) (0.668726,0.0423000)
  (0.673978,0.0400000) (0.674211,0.0398923) (0.679318,0.0373995) (0.684047,0.0348276) (0.688397,0.0321827)
  (0.692370,0.0294707) (0.695963,0.0266977) (0.699179,0.0238697) (0.702016,0.0209930) (0.704475,0.0180734)
  (0.706556,0.0151172) (0.708258,0.0121305) (0.709582,0.0091192) (0.710528,0.0060897) (0.711095,0.0030479)
  (0.711285,0.0000000)
  } -- (.77,0);
 \draw[marking,densely dotted] (.275917,0)--(.275917,.04) (.673978,0)--(.673978,.04);
 \fill[marking] (.275917,.04) circle(1.6pt) (.673978,.04) circle(1.6pt);
 \draw[marking,->] (.733,.065) node[above] {chosen wave} -- (.678,.0415);
 \draw (.711285,0)--(.711285,-.0016) node[below] {$ .7113$};
\end{tikzpicture}
\caption{The limiting growth rate in \eqref{e:thin}. The horizontal line is drawn at $h=.04$ to separate the two intersections. We choose the frequency at the right intersection, close to the end of the interval of instability. The shaded part corresponds to waves which grow faster. In the proof we fix a smooth profile and take $h$ very small.}\label{f:growth}
\end{figure}

\subsection{The shear on the square torus}\label{s:squareshear}

We want the same conclusion for a first shear on the square torus. Here we cannot vary the horizontal frequency continuously. Instead we vary the shear. Take a smooth even nonnegative cutoff $\chi_a$ of period $\pi$, equal to zero within distance $a$ of $\pi\Z$, positive elsewhere, and equal to one at distance at least $2a$. Take it to be a fixed rescaled cutoff near each endpoint. Put
\[
 p_\alpha(y)=\sin y\,\chi_a(y)^2(1+\alpha\cos 2y),\qquad
 b_\alpha'=-p_\alpha,\qquad \int_\T b_\alpha=0 .
\]
Use the square root and sign convention of Section~\ref{s:graphs}. We take $a>0$ small and fixed and $|\alpha|$ small. In this subsection $a$ denotes only the width of the cutoff. The velocity $U_\alpha=|D_y|^{-1}p_\alpha$ is positive on $E_+=[a,\pi-a]$, bounded away from zero there for fixed $a$, and $U_\alpha'(0)\ge c>0$. To see this, without the cutoff the velocity is
\[
 U_{\alpha,0}=\sin y+\frac\alpha2\left(\frac{\sin 3y}3-\sin y\right).
\]
The omitted part of $p_\alpha$ has size $O(a)$ and support of length $O(a)$. The periodic logarithmic kernel $-\pi^{-1}\log(2|\sin(y/2)|)$ therefore gives an error $O(a^2(1+|\log a|))$ uniformly in $y$, also after an $\alpha$ derivative. At $y=0$ the error in the first spatial derivative is $O(a)$, by the linear vanishing of the omitted function at zero and the bound $C/|y|$ on the kernel derivative. These estimates give the assertions.

On the circle take $G_k=(k^2-\partial_y^2)^{-1/2}$, $k=1,2,\ldots$. To locate the zero eigenvalue use the congruent form
\[
 \id-S_\alpha G_k S_\alpha,\qquad
 S_\alpha=\sqrt{p_\alpha/U_\alpha}\ \text{on } E,\qquad S_\alpha=0\ \text{off } E .
\]
Indeed $\mathcal B$ is this form on $E$ multiplied on both sides by $|U_\alpha|^{1/2}$. At $a=0,\alpha=0$ the first form for $k=1$ is $\id-G_1$. It has the simple kernel of constants and is positive with a gap on the complement. For $k\ge2$ it is at least $\id/2$. At $a=0$ the derivative at $\alpha=0$ of $S_\alpha^2$ is
\[
 \frac{\sin3y}{3\sin y}=\frac{1+2\cos2y}3 .
\]
The derivative of the least eigenvalue at $k=1$ is thus $-1/3$.

For small positive $a$, the factors $S_\alpha$ and their first parameter derivatives are uniformly bounded and converge away from the endpoints to their uncut versions, uniformly for small $\alpha$. This follows from the estimates above and $|\sin y|\ge c a$ on $E$. Since $G_1$ is compact, the operators $S_\alpha G_1 S_\alpha$ converge in norm together with their parameter derivatives. For example one can use the square integrable kernel and dominated convergence. Thus there is a simple zero at $\alpha_c$ near zero, with negative derivative, and the gap off this even line persists. Positivity at $k=2$ and monotonicity give the bound at all higher modes. Returning by congruence with $|U_\alpha|^{1/2}$ on $E$ preserves the signs, the gap for fixed $a$ and the nonzero derivative at the zero. In particular $\cK$ is positive with a uniform gap.

As before, the simple eigenvalue of $\mathcal H$ has nonzero derivative, this time negative in $\alpha$. Consequently we can take
\begin{equation}\label{e:tuningsquare}
 \alpha=\alpha_c+c_{**}\mu^2+O(\mu^4),\qquad c_{**}>0,
\end{equation}
so it equals $-\mu^2$ at $k=1$. Thus the growth rate is $h=\mu$. The estimates for the joint pair near the crossing in Corollary~\ref{c:frozen} apply with $|\lambda_c-\kappa|$ replaced by $\mu^2$. All other nonzero harmonics have a uniformly positive form. We now fix $\gamma$ sufficiently small that both scalar profiles are constant in $|y|\le 10\gamma$.

\section{A slowly growing perturbation}\label{s:wave}

We apply the calculation in the preceding section to both shears. In this section $B=0$, $\lambda=\lambda_f$, and the self-induced velocity is the full one. For the square $\lambda_f=1$ and the parameter in the profile is chosen by \eqref{e:tuningsquare}. We denote by $\mathcal F_f$ the right hand side of \eqref{e:graphflow} with these choices and with no prescribed velocity. We take $N=1$.

\subsection{The sign of the perturbation}

Let $q,P$ be as in \eqref{e:critical} at the first harmonic. Set
\begin{equation}\label{e:firstharmonic}
 v_+=\mu(q+i\sg P),\qquad
 F=\frac{G_{\lambda_f}(\varphi v_+)}{U-i\mu},\qquad
 Z_1(x,y)=-\Rea(e^{ix}F(y)).
\end{equation}
It follows from \eqref{e:unweighted} that $\sg\varphi F=v_+$. In general this formula recovers a graph eigenfunction from any growing eigenvector, with denominator $U_B-iz$. It involves no division by the weight at the endpoints. We have $F(-y)=-\overline{F(y)}$ and $Z_1(-x,-y)=-Z_1(x,y)$. Also $\cL_{\lambda_f,0} Z_1=h Z_1$.

The functions $F$ are uniformly bounded in every fixed $C^m(E)$. In fact $|U|$ is bounded below on $E$ and $\|v_+\|_2\asymp1$. First use the order one gain of $G_{\lambda_f}$ on $\varphi v_+$, then write the input as $pF$ and repeat, using the zero extension. At the crossing $\mu q$ tends, up to sign, to a nonzero null vector of $\cD$, and $\mu P$ tends to zero. We choose the sign to make the limiting null vector positive in the interior of $E$. To justify this, the kernel of $G_{\lambda_c}$ is strictly positive, by the heat kernel formula, also on the circle with the corresponding parameter. Replacing a real null vector at the crossing by its absolute value decreases the nonnegative quadratic form strictly if the vector changes sign. The integral equation then gives strict positivity in the interior. It follows by continuity and symmetry that
\begin{equation}\label{e:saddlepositive}
 G_{\lambda_f}(p F)(0)=G_{\lambda_f}(\varphi v_+)(0)\ge c>0 .
\end{equation}
The value is real since the imaginary part is odd.

The scalar with displacement $rZ_1$ has first variation $-r\Rea(e^{ix}pF)$. Recall that the vertical component of the velocity is the horizontal derivative of the potential. Hence the $21$ entry of its velocity derivative at the origin, in the variables $(X,Y)$, is
\begin{equation}\label{e:saddlesign}
 r\lambda_f^2 G_{\lambda_f}(p F)(0)+O(r^2).
\end{equation}
This explains the minus sign in \eqref{e:firstharmonic}. The upper right entry is $U'(0)+O(r)$, and the diagonal entries are $O(r)$. These Taylor estimates can be obtained just by integration away from the origin, since the scalar stays constant on the gap.

\subsection{An approximate solution to any fixed order}

A first order approximation would suffice for the sign in \eqref{e:saddlesign}. For estimating the actual solution we want a smaller error. It is convenient to use a finite expansion. The following lemma explains why we may use an amplitude considerably larger than $\mu^2$.

\begin{lemma}\label{l:series}
Given any fixed positive integers $m,A$, for $L$ large enough there is a trigonometric polynomial in $x$,
\[
 Z^a(s,x,y)=\sum_{j=1}^n r(s)^j Z_j(x,y),\qquad r(s)=L^{-22} e^{hs},\quad s\le0,
\]
real and odd under simultaneous reflection, with first term as in \eqref{e:firstharmonic}, such that
\begin{align}
 \|Z^a-rZ_1\|_{C^m}&\le C_{m,A}(r^2+r^3/\mu^2),\label{e:approxwave}\\
 \|\partial_s Z^a-\mathcal F_f(Z^a)\|_{H^m}&\le L^{-A}r(s).\label{e:approxres}
\end{align}
The coefficients are smooth on the closed intervals $E$. The degree $n$ can be chosen independently of $L$.
\end{lemma}

\begin{proof}
Insert the polynomial in \eqref{e:graphflow} and match powers of $r$. For $j\ge2$ this gives
\begin{equation}\label{e:coeff}
 (jh-\cL_{\lambda_f,0})Z_j=
 \sum_{\substack{i_1+\cdots+i_d=j\\ d\ge2,\ i_a\ge1}}
 \mathcal F_{f,d}(Z_{i_1},\ldots,Z_{i_d}),
\end{equation}
where $\mathcal F_{f,d}$ is the homogeneous coefficient of degree $d$. The right hand side uses only harmonics $|k|\le j$ with $k\equiv j\pmod 2$, by horizontal translation invariance. Its zero mode vanishes since the self-induced graph velocity is the total horizontal derivative of a periodic potential. Equivalently this follows term by term by varying the potential as in Lemma~\ref{l:variation}. We take the mean of $Z_j$ to be zero.

For each fixed $j$, inversion in \eqref{e:coeff} costs a bounded factor for $2\le |k|\le j$, and at most $C_j\mu^{-2}$ for $|k|=1$, in every fixed vertical Sobolev order with constants depending also on that order. To see this, weight the unknown by $\sg\varphi$ and use \eqref{e:pair} with $\kappa=|k|\lambda_f$. In the coordinates involving $\mathcal H$, elimination amounts to inverting
\[
 \mathcal H+(jh/\kappa)^2\id .
\]
On $|k|=1$ its one small eigenvalue is $(j^2-1)\mu^2$. All other eigenvalues, and the forms for $|k|\ge2$, are bounded below by a fixed positive constant. The changes by $\cK^{\pm1/2}$ are bounded here. To pass back to the displacement, if the unweighted right hand side is $g$, write for positive $k$
\[
 Z_j=\frac{G_\kappa(\varphi v)+g/(i\kappa)}{U-ijh/\kappa},
\]
where $v$ is the weighted solution in this mode. Substitution gives $\sg\varphi Z_j=v$. This proves the $L^2$ estimate and, inductively using the order one gain on $pZ_j$, the higher order estimates with the same power of $\mu$. The inverse preserves the required reality and reflection symmetry.

We claim that for every fixed $i,j$,
\begin{equation}\label{e:seriesbound}
 \|Z_j\|_{C^i}\le C_{i,j}\mu^{-2\lfloor (j-1)/2\rfloor}.
\end{equation}
The bound for $j=1$ was proved above. The operators in \eqref{e:coeff} cost a finite number of derivatives with bounded constants by Lemma~\ref{l:kernel} and \eqref{e:graphflow}. The induction is in $j$ at all fixed derivative orders. In a product on the right we use
\[
 \sum_{a=1}^d\left\lfloor\frac{i_a-1}2\right\rfloor
 \le \left\lfloor\frac{j-d}2\right\rfloor .
\]
If $j$ is even, no first harmonic occurs, so there is no additional cost. If $j$ is odd, the bound on the right is at most $(j-3)/2$, and we can afford $\mu^{-2}$ in the last inversion. This proves \eqref{e:seriesbound}. In particular all terms starting with degree two have total size bounded by the right hand side of \eqref{e:approxwave} since $r_0/\mu=L^{-10}$.

All unmatched terms have degree at least $n+1$. Bounding each coefficient with the weaker bound $C_{i,j}\mu^{1-j}$ shows that their sum in $H^m$ is at most $C_{m,n} r(r/\mu)^n$. For example, expand the right hand side through degree $n$ in $Z^a$ and use the multilinear estimates on the remainder, which is $O_{m,n}(r^{n+1})$. Taking $10n>A$ proves \eqref{e:approxres}.
\end{proof}

We do not need convergence of this expansion as $n\to\infty$. We choose the number of terms after estimating the inverse of the linearized equation at the required order of differentiation.

\section{Passing through the endpoint of instability}\label{s:passage}

We now work on $\cI=[s_0,s_e]$. The horizontal frequency in units of the width of the strip decreases with time. A mode which is unstable near the end of this interval may have been stable during a good part of the interval. We need to prescribe a component of the solution at the right endpoint and to go backwards through the change of stability. There will also be modes which grow very fast for a while but very slowly towards the end.

Fix a small $\alpha>0$, with $\alpha<c_1/4$, and put
\begin{equation}\label{e:earlyweight}
 \omega(s)=\exp\big(-\min(\alpha L,h(s_e-s))\big),\qquad
 s_b=s_e-\alpha L/h .
\end{equation}
The length $s_e-s_b$ is of order $L^{13}$. By \eqref{e:freeze}, throughout this interval the coefficients are very close to the final ones. We will use the same weight for every frequency.

Let $\sigma_f(k)=\sigma(|k|\lambda_f,0)$ for $k\ne0$, $\sigma_f(0)=0$. For any fixed symmetric set $\mathcal A_+$ of frequencies with $\sigma_f(k)\ge h$, let $\mathcal P$ be the growing projection $\mathcal P_+$ at these frozen parameters on the modes in $\mathcal A_+$, and zero on the others. Its range consists of functions on the cylinder, in the weighted variable $v$. Let $\mathcal Z$ be the lift of these functions to graphs by \eqref{e:unweighted}. More explicitly, for $k>0$ and $a$ in the range,
\begin{equation}\label{e:lift}
 (\mathcal Z a)_k=
 \frac{G_{\lambda_f k}(\varphi a_k)}
 {U-i\sigma_f(k)/(\lambda_f k)} .
\end{equation}
Use conjugation at negative frequencies. In particular $\sg\varphi\mathcal Z a=a$.
On the prescribed modes $|k|\ge L^{-C}$ and $1-|k|\ge -C\mu^2$ by Corollary~\ref{c:frozen} and \eqref{e:tuning}. We have
\begin{equation}\label{e:liftbound}
 \|\mathcal P\|_{2\to2}+\|\mathcal Z\|_{L^2\to H^m}\le L^{C_m}
\end{equation}
by that corollary, \eqref{e:logkernel}, and the bootstrap using $p\mathcal Z a=\varphi a$ in the proof of Lemma~\ref{l:series}.

\begin{prop}\label{p:earlylow}
On the horizontal frequencies $|k|\le 3/2$ there is a linear choice of solution of
\begin{equation}\label{e:earlylow}
 Z_s=\cL_{\lambda,B} Z+F,\qquad \mathcal P(\sg\varphi Z(s_e))=a
\end{equation}
satisfying, for each fixed nonnegative integer $m$,
\begin{align}
 \|Z\|_{\omega,H^m;\cI}&\le Q^{C_m}(\|F\|_{\omega,H^m;\cI}+\|a\|_2),\label{e:earlybound}\\
 \|Z(s_e)-\mathcal Z a\|_{H^m}
 &\le Q^{C_m}\|F\|_{\omega,H^m;\cI}+\frac{L^{C_m}}Q\|a\|_2.\label{e:alignment}
\end{align}
The constants are independent of $N$ and of the choice of $\mathcal A_+$. For any compact set of histories at fixed $L,N$ the choice can be made continuous in the histories and the data, simultaneously at any fixed finite list of orders.
\end{prop}

We give the proof in several steps. We first obtain an estimate without the time weight, up to any endpoint $s'\le s_e$, and describe which component to prescribe. We then use the estimates near $s_e$ to obtain both the time weight and \eqref{e:alignment}.

\subsection{The stable part of the interval}

Fix $0<k\le3/2$ and write $\kappa=k\lambda$. We have
\[
 -\kappa_s/\kappa=\eta\asymp\frac{\sqrt{\kappa/k}}{Q l^{11}},
 \qquad -B_s\asymp\eta B,\qquad \int_\cI\eta\dd s\le C\log Q.
\]
If $k<Q^{-3010}$ we can take zero initial data and integrate forwards in the unweighted graph variable. Indeed the multiplication by $-i\kappa U_B$ is skew, and by \eqref{e:logkernel} the norm of $\kappa G_\kappa p$ on $E$ is at most $C\kappa\ell_\kappa$. Its time integral is bounded since $\kappa\le Q^{-10}$ and $|\cI|\le Q^2$. Mode zero is immediate. Henceforth $\kappa,\kappa^{-1},\mathfrak b$ are bounded by fixed powers of $Q$ and $\ell_\kappa\le C\log Q$.

The advantage of \eqref{e:pair} with a fixed weight is that both operators decrease as quadratic forms. In fact
\begin{equation}\label{e:decreasing}
 0\le-\cD_s\le C\eta\mathfrak b\,\id,\qquad
 0\le-\cK_s\le C\eta\cK .
\end{equation}
The signs follow from the multiplier of $\partial_s G_\kappa$ and $B_s\le0$. For the second upper bound note that on odd inputs the constant term in $\kappa\partial_\kappa G_\kappa$ cancels. For small $\kappa$ the remaining norm on $E$ is $O(\kappa^2\ell_\kappa)$ by \eqref{e:logkernel}. Thus $\|-\cK_s\|\le C\eta\mathfrak b\vartheta$ and we can use \eqref{e:blocksK}.

Initially $\Delta$ is bounded below by a positive constant since $B(s_0)\gg \log Q$. For a fixed sufficiently small $\delta_0>0$, when $|\Delta|\le\delta_0$ we have
\begin{equation}\label{e:transverse}
 -\Delta_s\asymp\eta,\qquad \mathfrak b\asymp\ell_\kappa,\qquad
 \cK/\mathfrak b\asymp\id,\qquad \kappa\le C .
\end{equation}
Indeed, \eqref{e:blocksD} gives the upper bound for $\ell_\kappa/\mathfrak b$ by testing on $u$. For the lower bound use the positive lower bound on $|U_B|/\mathfrak b$ and $\|\varphi G_\kappa\varphi\|\le C\ell_\kappa$. Large $\kappa$ is excluded by $\|G_\kappa\|\le1/\kappa$. These estimates imply the assertion about $\cK$ by \eqref{e:blocksK}. If $v_0$ is the unit eigenvector of $\cD/\mathfrak b$ then
\[
 -\Delta_s=\frac{-B_s}{\mathfrak b}\big(\ip{v_0}{|y|v_0}-\Delta\big)
       +\frac1{\mathfrak b}\ip{\varphi v_0}{(\partial_s G_\kappa)\varphi v_0}.
\]
For $B\ge1$ the first term suffices for the lower bound. For $0\le B\le1$ the parameters are in a compact range with $\kappa>0$, so the second term divided by $\eta$ has a positive minimum by strict positivity of the multiplier and continuity of the simple eigenprojection. The upper bound follows from \eqref{e:decreasing}. It follows in particular that $|\Delta|\le\delta_0$ is traversed at most once.

On $\Delta>0$ use the energy \eqref{e:form}. Its logarithmic derivative for a homogeneous solution is bounded in absolute value by $C\eta(1+1/\Delta)$ by \eqref{e:decreasing}. By \eqref{e:transverse} this integrates to at most $C'\log Q$ until $\Delta$ reaches any fixed inverse power of $Q$. The energy is equivalent to the squared norm up to powers of $Q$ there. Thus evolution in either direction costs at most a power of $Q$. This gives what we need if we stay away from the crossing.

\subsection{The short interval around the crossing}

If $\Delta$ reaches $\delta_0$ before $s'$, put a star on quantities at $\Delta=0$, or at $s'$ if the value zero has not yet been attained. Define
\begin{equation}\label{e:crossingsize}
 T_c=Q l^{11}\sqrt{k\kappa_*}\,\mathfrak b_* .
\end{equation}
Throughout $|\Delta|\le\delta_0$, $T_c\asymp\kappa\mathfrak b/\eta$ by \eqref{e:transverse}. In fact $\int\eta\dd s$ in this region is bounded. If $T_c$ is bounded by a sufficiently large fixed constant, we can integrate forward directly from $\Delta=\delta_0$ to the end. For the graph equation, the contribution of the potential has integral in operator norm bounded by
\begin{equation}\label{e:taildirect}
 C\int_{\kappa\le C\kappa_*}\kappa\ell_\kappa\dd s
 \le C Q l^{11}\sqrt{k\kappa_*}\,\ell_{\kappa_*}\le C' T_c ,
\end{equation}
by integration in $\log\kappa$. The multiplication term is skew. We explain below how to recover the graph up to the start of this interval.

Otherwise put $\varepsilon=C_0 T_c^{-2/3}$, with a sufficiently large fixed $C_0$. Take the preceding fixed cutoff on $T_c$ so large that $\varepsilon<\delta_0/4$. Use the stable bound down to $\Delta=\varepsilon$ if reached. In the interval $|\Delta|\le\varepsilon$ let
\[
 K_0=\cK/\mathfrak b,\qquad D_0=\cD/\mathfrak b,\qquad
 H_0=K_0^{1/2}D_0 K_0^{1/2},\qquad
 a_0=K_0^{-1/2} e,\quad c_0=K_0^{1/2} f.
\]
The principal equations are
\[
 (a_0)_s=-i\kappa\mathfrak b c_0,\qquad
 (c_0)_s=-i\kappa\mathfrak b H_0 a_0.
\]
The terms omitted on differentiating the change of variables are bounded by $C\eta(\|a_0\|+\|c_0\|)$, since $K_0\asymp\id$ and $\|(K_0)_s\|\le C\eta$. The bounds for the derivatives of its square root and inverse follow for example by the resolvent formula. By the gap on a subspace of codimension one, $H_0$ has a simple eigenvalue $\delta$ with $|\delta|\le C\varepsilon$ and is uniformly positive on the complement. Its eigenprojection $\Pi_0$ satisfies $\|(\Pi_0)_s\|+|\delta_s|\le C\eta$, since also $\|(D_0)_s\|\le C\eta$ here.

We use the positive energy
\[
 \|c_0\|^2+\ip{a_0}{(H_0+(\varepsilon-\delta)\Pi_0)a_0}.
\]
The terms from the principal equations would cancel if we had kept $\delta$ on the exceptional line. The cost of the change in logarithmic rate is at most $C\kappa\mathfrak b\sqrt\varepsilon$, since the energy controls $\varepsilon\|\Pi_0 a_0\|^2$. The other terms cost at most $C\eta/\varepsilon$. Both integrate to a constant, because
\[
 \int_{|\Delta|\le\varepsilon}\eta\dd s\le C\varepsilon,\qquad
 T_c\varepsilon^{3/2}=C_0^{3/2}.
\]
This proves an estimate in either direction, including on any subinterval, with a polynomial cost for converting the norms. If $\Delta$ never reaches $-\varepsilon$, we use the forward solution from zero. Otherwise denote the first time it does by $s_-$.

\subsection{The change of the growing direction}

On $[s_-,s']$ use the coordinates \eqref{e:xy}. We will estimate the cost of differentiating them. The estimate is particularly useful when $\cK$ is almost degenerate.

Write
\[
 B_e=-\cD_s,\qquad B_o=-\cK_s,\qquad
 b_e=\ip q{B_e q},\qquad b_o=\ip P{B_o P}.
\]
We fix the sign by $\ip uq>0$, where $u=\varphi/\|\varphi\|_2$, also for the frozen vectors. Indeed $\ip q{\cD q}=-1$ and $\cD$ is positive on $u^\perp$. This makes $q,P$ locally absolutely continuous by the simple eigenvalue property. Differentiating the normalizations \eqref{e:critical} gives
\begin{equation}\label{e:basisderiv}
 q_s=-b_e q/2+\tilde q,\qquad P_s=b_o P/2+\tilde P,\qquad
 \tilde q\perp P,\quad\tilde P\perp q,\qquad
 (\log z)_s=(b_e-b_o)/2 .
\end{equation}
For the last equality use $\ip qP=1/z$. In particular
\begin{equation}\label{e:bcost}
 0\le b_o\le C\eta,\qquad 0\le b_e\le C\eta(1+|\Delta|^{-1}),\qquad
 \int_{s_-}^{s'}(\eta+b_e+b_o)\dd s\le C\log Q .
\end{equation}
Indeed the pointwise bounds follow from \eqref{e:decreasing} and Lemma~\ref{l:complement}. The integral bound follows by integrating the last equation of \eqref{e:basisderiv}, since $z$ and $1/z$ are at most powers of $Q$ by \eqref{e:nearcrit} and~\eqref{e:deep}.

There is a useful cancellation in the other two derivatives in \eqref{e:basisderiv}. Differentiate $\cD q=-zP$, $\cK P=zq$, pair the resulting equations with $\tilde q,\tilde P$ and add. The terms containing $z_s$ vanish and the mixed terms with coefficient $z$ cancel. This gives
\begin{equation}\label{e:tilde}
 \ip{\tilde q}{\cD\tilde q}+\ip{\tilde P}{\cK\tilde P}
 =\ip{\tilde q}{B_e q}+\ip{\tilde P}{B_o P}\le C\eta(b_e+b_o).
\end{equation}
In the last step apply Cauchy--Schwarz to the two nonnegative forms on the right and use \eqref{e:decreasing} and \eqref{e:complement} to absorb the square root of the left hand side.

For clarity, in a homogeneous solution \eqref{e:xy} gives
\begin{align*}
 (x_1)_s&=-i\sigma x_2+\tfrac12b_e x_1-\ip{\cD\tilde q}{e_c}+\ip{B_e q}{e_c},\\
 (x_2)_s&= i\sigma x_1-\tfrac12b_o x_2+\ip{\cK\tilde P}{f_c}-\ip{B_o P}{f_c}.
\end{align*}
In differentiating $E_c=\ip{e_c}{\cD e_c}+\ip{f_c}{\cK f_c}$ the components parallel to $q,P$ disappear by form orthogonality. The terms from the moving vectors are $-x_1\tilde q,-x_2\tilde P$. Consequently
\[
 |(E_c)_s|\le C\eta E_c+
 C\sqrt{\eta(b_e+b_o)}(|x_1|+|x_2|)\sqrt{E_c}.
\]
The four pairings in the preceding two equations are bounded by $C\sqrt{\eta(b_e+b_o)}\sqrt{E_c}$ as well. Here we use the upper and lower bounds on the complementary forms in \eqref{e:complement}. Thus all changes of coordinates and energy after removing the frozen evolution cost at most
\begin{equation}\label{e:defcost}
 \mathscr E=C(\eta+b_e+b_o)
\end{equation}
in logarithmic rate. In particular we did not divide the rate of change of the coordinates by the least eigenvalue of $\cK$.

\subsection{An interval on which the growing component can be prescribed}

We choose $s_+\in[s_-,s']$ such that
\begin{equation}\label{e:domination}
 \sigma\ge100\mathscr E\quad\text{on }[s_-,s_+],\qquad
 \int_{s_+}^{s'}\sigma\dd s\le C .
\end{equation}
On $\varepsilon\le-\Delta\le\delta_0$ this pointwise estimate follows by increasing $C_0$. In fact $\sigma/\eta\asymp T_c\sqrt{|\Delta|}$ there and $T_c\varepsilon^{3/2}=C_0^{3/2}$. For $-\Delta\ge\delta_0$ we have $\mathfrak b\le C\ell_\kappa$ and, by \eqref{e:nearcrit} and \eqref{e:deep},
\[
 \frac{\sigma}{\eta}\asymp
 \mathscr T:=Q l^{11}\sqrt{k\kappa\,\mathfrak b\,\ell_\kappa\,\vartheta}.
\]
Here $\mathscr T$ is nonincreasing, since $\kappa\ell_\kappa$ and $\kappa^2\ell_\kappa$ are nondecreasing functions of $\kappa$. Moreover, for $s_2\ge s_1$,
\[
 \frac{\mathscr T(s_2)}{\mathscr T(s_1)}
 \le C\left(\frac{\kappa(s_2)}{\kappa(s_1)}\right)^{1/4}
\]
by $\ell_{\kappa(s_2)}/\ell_{\kappa(s_1)}
\le1+\log(\kappa(s_1)/\kappa(s_2))$.
Stop at the first time in this region that $\mathscr T$ reaches a sufficiently large fixed constant, or at $s'$ if it does not. At entry $\mathscr T\asymp T_c$ and we took the cutoff for $T_c$ in \eqref{e:taildirect} large enough. Integration in $-\log\kappa$ after the stopping time proves the second assertion of \eqref{e:domination}. By \eqref{e:bcost} the whole forward evolution after $s_+$ therefore costs at most $Q^C$.

Write the solution as
\[
 (e,f)=u_+(q,iP)+u_-(q,-iP)+(e_c,f_c).
\]
On $[s_-,s_+]$ write $u=u_+$, $Y=(u_-,e_c,f_c)$ with squared norm $|u_-|^2+E_c$. By the preceding estimates the forced equations are of the form
\begin{equation}\label{e:split}
 \begin{aligned}
 u'&=(\sigma+\alpha_0)u+\beta Y+F_+,\\
 Y'&=\mathscr L Y+\zeta u+F_c,
 \end{aligned}
\end{equation}
where $|\alpha_0|+\|\beta\|+\|\zeta\|\le\mathscr E$ and
\[
 \frac{\dd}{\dd s}\|Y\|\le\mathscr E\|Y\|+\|\zeta u+F_c\|.
\]
The nonpositive rate of the decreasing component has been dropped. The second equation is in a moving subspace. It can be read in the ambient space by differentiating $e_c,f_c$ as above. The norm derivative includes the derivative of the forms. The source coordinates are bounded by $Q^C\|F_k\|_{L^2(E)}$. These are bounded operator equations for each fixed frequency on this interval.

Consider first the homogeneous solution with $u(s_-)=1$, $Y(s_-)=0$. Its ratio $\Gamma=Y/u$ satisfies, almost everywhere as long as $u\ne0$,
\[
 \frac{\dd}{\dd s}\|\Gamma\|\le-\sigma\|\Gamma\|+\mathscr E(1+\|\Gamma\|)^2 .
\]
By \eqref{e:domination}, $\|\Gamma\|\le1/10$ and $|u|$ increases at logarithmic rate at least $\sigma/2$. In particular the ratio is defined throughout. For any source and any scalar $b$ we can therefore solve successively
\begin{equation}\label{e:mixed}
 \begin{aligned}
 \widetilde Y'&=(\mathscr L-\Gamma\beta)\widetilde Y+F_c-\Gamma F_+,
 &\widetilde Y(s_-)&=0,\\
 u'&=(\sigma+\alpha_0+\beta \Gamma)u+\beta\widetilde Y+F_+,
 & u(s_+)&=b,\\
 Y&=\Gamma u+\widetilde Y .
 \end{aligned}
\end{equation}
Indeed differentiation of $\widetilde Y=Y-\Gamma u$ cancels the terms containing $u$. This simple triangular system is useful because the first equation can be solved forwards and the second one backwards. The forward kernel is bounded by $\exp(2\int\mathscr E)\le Q^C$, and the backward one, from $v$ to $s\le v$, by
\begin{equation}\label{e:backkernel}
 Q^C\exp\left(-\int_s^v\sigma(w)\dd w\right).
\end{equation}

At $s_-$ the solution is a multiple of the growing vector. Continue it backwards through the crossing and the stable interval with the given source. After $s_+$ continue it forwards. See Figure~\ref{f:mixed}. Together with the earlier cases this gives the unweighted bound
\begin{equation}\label{e:permode}
 \sup_{s_0\le s\le s'}\|v_k(s)\|_2
 \le Q^C\left(|b|+\int_{s_0}^{s'}\|F_k(u)\|_2\dd u\right).
\end{equation}
Take $b=0$ when no component is prescribed. In cases without \eqref{e:mixed} there is only the forward solution and no term $b$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
 \fill[gray!13] (2.27,-.65) rectangle (3.65,1.54);
 \draw[thin,dashed,gray] (2.27,-.68)--(2.27,1.54);
 \draw[thin,dashed,gray] (3.65,-.68)--(3.65,1.54);
 \draw[thin,dashed,gray] (9.05,-.68)--(9.05,1.54);
 \draw[->] (0,-.66)--(12.35,-.66) node[right] {$s$};
 \foreach \x/\t in {.22/s_0,3.65/s_-,9.05/s_+,11.76/{s'}} {
   \draw (\x,-.74)--(\x,-.58);
   \node[below] at (\x,-.75) {$\t$};
 }
 \node[font=\footnotesize] at (1.13,1.42) {Stable};
 \node[font=\footnotesize] at (2.96,1.42) {$|\Delta|\le\varepsilon$};
 \node[font=\footnotesize] at (6.35,1.42) {$\sigma\ge100\mathscr E$};
 \node[font=\footnotesize] at (10.51,1.42) {$\int_{s_+}^{s'}\sigma\le C$};
 \draw[band,thick,->] (3.65,.66)--(9.05,.66) node[midway,above,inner sep=2pt] {$\widetilde Y(s_-)=0$};
 \fill[band] (3.65,.66) circle (1.5pt);
 \draw[marking,thick,->] (9.05,-.09)--(3.65,-.09) node[midway,below,inner sep=2pt] {$u(s_+)=b$};
 \fill[marking] (9.05,-.09) circle (1.5pt);
 \draw[->,thick] (3.65,.27)--(.22,.27) node[midway,above=1pt] {$(e,f)$};
 \draw[->,thick] (9.05,.27)--(11.76,.27) node[midway,above=1pt] {$(e,f)$};
\end{tikzpicture}
\caption{The directions of integration in \eqref{e:mixed}. We first solve for $\widetilde Y$ starting from zero at $s_-$, then for $u$ starting from $b$ at $s_+$. This determines both components at both endpoints. The last interval on the right is absent for the frequencies on which we prescribe data at $s_e$.}\label{f:mixed}
\end{figure}

\subsection{Recovering the graph}

At $s_-$ take the graph corresponding to the multiple of the growing vector just found. It is given by \eqref{e:lift} with the current parameters, $U_B-iz$ in the denominator and $G_\kappa$ in the numerator. This costs at most a power of $Q$ in any fixed $H^m(E)$ by the same argument as for \eqref{e:liftbound}. Solve the graph equation from there in both directions. In the forward-only cases start with the zero graph. The solution, multiplied by $\sg\varphi$, is the one constructed above by uniqueness in \eqref{e:pair}.

At order zero, the multiplication term in \eqref{e:unweighted} is skew and
\[
 \|\kappa G_\kappa(pZ_k)\|_2\le\|\varphi v_k\|_2 .
\]
Integration gives \eqref{e:permode} for the graph with a possibly larger exponent. For vertical derivatives, differentiating $U_B$ costs at most $C_i\mathfrak b$ times a lower derivative of the graph, and
\begin{equation}\label{e:triangular}
 \|\partial_y^i\kappa G_\kappa(pZ_k)\|_2\le
 \kappa\|\partial_y^{i-1}(pZ_k)\|_2,\qquad i\ge1 .
\end{equation}
Thus induction in $i$ costs only fixed powers of $Q$. In the direct cases of \eqref{e:taildirect} or very small $k$ one can start at order zero with the direct graph estimate. This proves \eqref{e:permode} for $Z_k$ in $H^m(E)$, using $H^m(E)$ for the source.

\subsection{The time weight and the final direction}

We return to \eqref{e:earlyweight}. Suppose first that $\sigma_f(k)\ge h$. The numbers $\kappa_f=k\lambda_f$, $-\Delta(\kappa_f,0)$, $\vartheta_f$ and $z_f$ are bounded below by inverse powers of $L$. Indeed this follows from \eqref{e:smallgroup}, \eqref{e:uppergroup} and the simplicity of the upper crossing. On $[s_b,s_e]$ the same bounds hold, and all the spectral data above have first parameter derivatives bounded by powers of $L$. To check this last assertion use \eqref{e:freeze}, the multiplier of $G_\kappa$ and the lower bound for $\cK$. The negative eigenvalue of $\mathcal H$ has gap at least $z^2$, so a resolvent circle of radius $z^2/2$ gives a polynomial bound for the derivative of its eigenprojection. The formulas for $q,P$ and the lift give the same conclusion, at every fixed order for the graph. In particular
\begin{equation}\label{e:lastI}
 |\sigma-\sigma_f(k)|+\mathscr E\le L^C/Q,\qquad
 \sigma\ge h-L^C/Q,\qquad s_b\le s\le s_e .
\end{equation}

Use the preceding construction with $s'=s_e$. For these modes $[s_b,s_e]\subset[s_-,s_+]$. In fact $T_c\ge Q/L^C$, since $k\ge L^{-C}$ and $\kappa_*\ge\kappa_f$. Hence the crossing interval ends before $s_b$, by the lower bound on $-\Delta$ there. In the region $-\Delta\ge\delta_0$ the quantity $\mathscr T$ is at least $Q/L^C$ on $[s_b,s_e]$. This proves the inclusion and in particular $s_+=s_e$.

All forward estimates still hold upon division by $\omega$, since it is nondecreasing. In \eqref{e:backkernel} the extra factor $\omega(v)/\omega(s)$ is absorbed by the exponential up to a factor bounded by
\[
 \exp\big((s_e-s_b)L^C/Q\big)\le 2,
\]
by \eqref{e:lastI}. On the interval where the graph is recovered backwards $\omega$ is constant. Thus the per mode estimate for the graph holds with $Z_k,F_k$ divided by $\omega$.

Next we show that choosing $b$ in \eqref{e:mixed} prescribes, up to a small change of coordinates, the desired projection. Take $F=0$. On the last half of $[s_b,s_e]$ we have
\begin{equation}\label{e:aligncone}
 \|\Gamma(s)\|\le L^C/Q,\qquad
 |u'-\sigma u|\le (L^C/Q)|u|,\qquad
 |u(s)|\le e^{-h(s_e-s)/2}|b|.
\end{equation}
Indeed the initial transient in the differential inequality for $\|\Gamma\|$ is bounded there by $C\exp(-c\alpha L)$, and the source term by $L^C/(h Q)$. Use \eqref{e:lastI} for the other two estimates.

Let $\mathscr Z_+(s)$ be the instantaneous lift of $q+i\sg P$. On this last half interval the difference $Z_k-u\mathscr Z_+$, after multiplication by $\sg\varphi$, is bounded in $L^2$ by $(L^C/Q)|u|$. Its graph equation has the additional source
\[
 (\sigma u-u')\mathscr Z_+-u(\mathscr Z_+)_s ,
\]
of size at most $(L^{C_m}/Q)|u|$ in $H^m(E)$ by \eqref{e:aligncone} and the bounds on the spectral derivatives. The initial difference on this half interval is bounded by $Q^{C_m}e^{-\alpha L/2}|b|$ by the time weight. Using \eqref{e:triangular} as before, we conclude that
\begin{equation}\label{e:alignmode}
 \|Z_k(s_e)-b \mathscr Z_+(s_e)\|_{H^m(E)}\le (L^{C_m}/Q)|b|.
\end{equation}
Indeed each integration now costs at most a fixed power of $L$, since the interval has length $O(L^{13})$ and $\kappa,\mathfrak b$ are bounded there. Replacing the lift by the frozen one changes this bound only by a fixed power of $L$.

On applying the frozen growing projection to the weighted graph at $s_e$, the map from $b$ differs from multiplication by $q_f+i\sg P_f$ by at most $L^C/Q$. This vector has norm bounded below by an inverse power of $L$. Thus the map is invertible onto the prescribed line at a cost $L^C$. For a nonzero source first take $b=0$, subtract its outgoing projection from the desired one, and use this homogeneous inverse. This gives \eqref{e:earlybound}--\eqref{e:alignment} on the prescribed modes. On the other modes with $\sigma_f(k)\ge h$ we can just take $b=0$.

If $\sigma_f(k)<h$, use the unweighted construction up to $s'=s_b$ with no prescribed component. On the rest of the interval solve forwards. The frozen evolution on $v$ divided by $\omega$ has norm bounded by a fixed power of $L$ for $0\le t\le s_e-s_b$, by \eqref{e:smallgroup} and \eqref{e:jointgroup}. In using \eqref{e:smallgroup} here we keep the two modes together. The generator differs in operator norm from the frozen one by at most $L^C/Q$ uniformly on $|k|\le3/2$, by \eqref{e:freeze}. This is true also at arbitrarily small frequencies, since the multiplier of $\kappa G_\kappa$ has uniformly bounded logarithmic derivative in $\kappa$. Duhamel's formula absorbs this change on an interval of length $O(L^{13})$. Recover the graph forwards as above. The time weight on the preceding interval was constant, so the two estimates join without loss.

Each of the estimates just obtained bounds the norm at any one time by a uniform constant times the norm of the prescribed coefficient plus the integral in time of the norm of the source, after the indicated weighting. Thus we can sum in $\ell^2$ in the horizontal frequencies by the integral inequality of Minkowski. We use isometric Fourier coefficients for the unnormalized $L^2$ norm. The horizontal derivatives cost bounded factors here, and replacing a time integral by the supremum costs at most $Q^2$. This proves \eqref{e:earlybound} and~\eqref{e:alignment}.

\subsection{Continuous choices}

Some choices of where to start the integration may vary discontinuously with the given functions. We describe how to make the choice of a right inverse continuous. Identify the intervals affinely with $[0,1]$. At a fixed history, fix the operator just constructed. On a small neighborhood use the difference of the two generators, including the change in length of the interval, as an extra source in this same inverse. For fixed $N,L$ there are only finitely many horizontal frequencies in question. Thus the operator difference on $H^m$ on these frequencies tends to zero in the uniform time norm, by \eqref{e:flatsymbol}. The projection and the lift specifying the data are fixed. A Neumann series gives a continuous local right inverse. Shrink the neighborhood so the weights are equivalent within a factor two, the estimates hold with doubled constants, and the change in the homogeneous trace in \eqref{e:alignment} is at most $1/Q$ in operator norm. This can be done for all the finitely many orders used at one time. A finite partition of unity on the given compact set combines these choices, since the equation and the prescribed projection are linear and common to them all. The partition coefficients are independent of time.

We can preserve real functions and the symmetry of the graphs by averaging the right inverse with its conjugates by these symmetries. The equation and the prescribed projection commute with them, using the induced action on $v$. We retain the same choice of inverse in all applications to differences of solutions. This completes the proof of Proposition~\ref{p:earlylow}.

\section{The estimates on the last interval}\label{s:terminal}

In this section we estimate the effect of the other frequencies on the wave constructed in Section~\ref{s:wave}. Our estimate must be independent of the number of periods of that wave. Even though we work on a very long cylinder, there will be just one horizontal variable. In particular, frequencies arbitrarily close to zero or to the endpoint of instability are allowed.

We first complete the estimate on $\cI$ by including high frequencies. In this section and the next, $m\ge8$ is fixed. The linear estimates below can be used also at order $m-1$ with the same choice of solution. Denote by $P_l,P_H$ the horizontal Fourier projections onto $|k|\le3/2$ and $|k|>3/2$, respectively.

\subsection{The high frequencies on the preceding interval}

\begin{lemma}\label{l:earlyall}
Consider on $\cI$ the equation
\begin{equation}\label{e:earlyall}
 f_s=\cL_{\lambda,B}f-c\partial_x f+\mathcal R f+F,\qquad
 \mathcal P(\sg\varphi f(s_e))=a .
\end{equation}
Write the real transport coefficient as $c=c_{\rm sm}+c_r$. We use a uniform norm for the smooth part and a Sobolev norm for the remaining part. Assume
\[
 \sup_\cI\left(\|c_{\rm sm}\|_{C^{m+1}}+\|c_r\|_{H^m}
             +\|\mathcal R\|_{H^i\to H^i}\right)\le Q^{-P_m}
 \quad(i=m-1,m)
\]
for a sufficiently large fixed $P_m$. For time dependence it suffices to assume strong measurability of the coefficients, the source and the action of $\mathcal R$ on each fixed function. We take the time bounds in the sense of essential suprema. There is a linear choice of solution satisfying \eqref{e:earlybound} and \eqref{e:alignment} on all frequencies, with possibly larger $C_m$. The high frequencies start from zero. The solution belongs to $L^\infty(\cI,H^m)\cap C(\cI,H^{m-1})$ when the right hand side $F$ belongs to $L^\infty(\cI,H^m)$.
\end{lemma}

\begin{proof}
First solve the high equation with just $-P_H(c\partial_x f_H)$ included in the principal operator, for a given high source $F_H$. For $Y=\partial_x^i\partial_y^j f_H$, set $v=\sg\varphi Y$ and
\[
 \mathscr N(Y)^2=\sum_{|k|>3/2}\ip{v_k}{\mathcal B_k v_k}
                      +Q^{-10}\|Y\|_2^2 .
\]
Here $\mathcal B_k$ is the form of Section~\ref{s:spectrum} at $(|k|\lambda,B)$. It is comparable to $\mathfrak b\,\id$ on these frequencies. Indeed $(3/2)\lambda_f>\lambda_c$ with a fixed margin and increasing $B$ adds $B|y|$. The first term in the energy is nonincreasing under the principal flat equation by \eqref{e:decreasing} and the cancellation in \eqref{e:form}. The last term costs at most $C Q^{-5}\mathscr N(Y)^2$ in the derivative of the squared norm, since $\|\kappa G_\kappa(pY_k)\|_2\le\|\varphi v_k\|_2$ and multiplication by $-i\lambda k U_B$ is skew.

For the transport with coefficient $c$, integrate by parts in the multiplication terms of the energy. The projection $P_H$ can be removed from the pairing. In the integral part, transfer the horizontal derivative to the potential or the coefficient, using
\[
 \|\partial_x T_0 P_H\|_{2\to2}\le1/\lambda,\qquad
 \|T_0 P_H\|_{2\to2}\le 1/\big((3/2)\lambda\big).
\]
The cost is at most $C\|c\|_{C^1}\mathscr N(Y)^2$. A source $G$ in the equation for $Y$ costs at most $Q^C\|G\|_2$ in the derivative of $\mathscr N(Y)$.

The commutators in the flat equation use at most $j-1$ vertical derivatives at the same total order. This follows by differentiating $U_B$ or $p$, using the zero extension of the products with $p$ and $\|\kappa G_\kappa\|_{2\to2}\le1$. The coefficients are bounded by powers of $Q$. The commutators with $c\partial_x$ are bounded in $L^2$ by
\[
 C_m\big(\|c_{\rm sm}\|_{C^m}+\|c_r\|_{H^m}\big)\|f_H\|_{H^m}
\]
by the Sobolev product inequality. To see the resulting bound explicitly, sum the squared energies for $i+j\le m$ with weights $Q^{-2Aj}$, choosing $A$ larger than the powers in the flat commutators and the norm comparisons, with a margin of ten. Each such commutator gains at least $Q^{-A}$ in the norm. Then choose $P_m$ large enough to absorb the losses from discarding these weights for the other commutators. The norm so obtained is equivalent to $H^m$ up to powers of $Q$, and its logarithmic growth rate without the source is at most $C_m Q^{-4}$. As $|\cI|\le Q^2$ and $\omega$ is nondecreasing, this gives a bound $Q^{C_m}\|F_H\|_{\omega,H^m}$.

These energy estimates also construct the forward high solution. For instance project onto finitely many horizontal modes, solve the resulting bounded equations on the intervals $E$ and pass to a weak limit using the estimates. Uniqueness follows by the same estimate at order zero. The integration by parts at top order can be justified by horizontal smoothing. The commutator of smoothing with $c\partial_x$ is bounded on $L^2$ by $C\|c_x\|_\infty$ and tends strongly to zero by density, using the integral formula for the commutator. For vertical derivatives one can use the distributional differentiated equations on the intervals, since there is no transport in $y$. In particular the equation bounds the time derivative in $H^{m-1}$ for fixed parameters, which gives continuity there and a weakly continuous representative in $H^m$. The $L^\infty$ estimates in $H^m$ thus apply to the traces as well.

On the low frequencies use Proposition~\ref{p:earlylow}. All remaining interactions can be put in the source of these two solution operators. In particular
\begin{equation}\label{e:projecttransport}
 \|P_l(c\partial_x f)\|_{H^m}
  +\|c\partial_x P_l f\|_{H^m}
 \le C_m(\|c_{\rm sm}\|_{C^{m+1}}+\|c_r\|_{H^m})\|f\|_{H^m}.
\end{equation}
For the first term commute the derivatives through $c$ first. In the top term use $P_l(c\partial_x Y)=\partial_x P_l(cY)-P_l(c_xY)$ for the differentiated unknown $Y$. Thus we never require $m+1$ derivatives of $c_r$. For the second term use bounded horizontal frequency on the input. All these operators, including $\mathcal R$, have norm at most $C_m Q^{-P_m}$. A Neumann series proves the first estimate. It adds at most $Q^{C_m-P_m}\|a\|_2$ to the homogeneous trace error, which is absorbed in \eqref{e:alignment} by taking $P_m$ larger.
\end{proof}

\subsection{A problem with data at both ends of the last interval}

Let $\cJ=[s_e,0]$ be as in \eqref{e:intervals}. We will also use the following estimate on the square with $s_e=-L^{12}$. In both cases put
\[
 \Omega(s)=e^{h(s-s_e)},\qquad
 \mathcal A_+=\{k:\sigma_f(k)>h\}
\]
and use $\mathcal P,\mathcal Z$ defined at the beginning of Section~\ref{s:passage} with this choice. In particular the inequality is strict. The two frequencies $1,-1$ have their data at the left endpoint. When $N=1$ the projection $\mathcal P$ is zero.

Let $Z$ be a smooth reference graph, with the following bounds uniform in time,
\begin{equation}\label{e:reference}
 \begin{gathered}
 Z=Z^{(1)}+Z^{(2)},\qquad
 \supp\widehat{Z^{(1)}}\subset\{-1,1\}\quad\text{in the horizontal variable},\\
 \|Z^{(1)}\|_{C^{m+2}}\le C_m r_0,\qquad \|Z^{(2)}\|_{C^{m+2}}\le L^{-28},\\
 |\lambda-\lambda_f|+|\widehat B|+\|\Phi\|_{C^{m+2}}\le L^{-28}.
 \end{gathered}
\end{equation}
In the graph equation we allow the full velocity or the cutoff velocity with $1/d\le L^{-28}$ on the cylinder. On the square use the full velocity. Only the spatial regularity displayed in \eqref{e:reference} is needed.

\begin{prop}\label{p:terminal}
Let $f_I\in H^m$ satisfy $\mathcal P(\sg\varphi f_I)=0$. Let $c_r$ be real with $\sup_\cJ\|c_r\|_{H^m}\le L^{-P_m}$ for a sufficiently large fixed $P_m$. The linear problem
\begin{equation}\label{e:terminal}
 \begin{aligned}
 f_s&=\mathcal F'(Z) f-c_r f_x+F,\\
 f(s_e)&= f_I+\mathcal Z a,\qquad a\in{\rm Ran}\,\mathcal P,\qquad
 \mathcal P(\sg\varphi f(0))=0
 \end{aligned}
\end{equation}
has a unique solution $f\in L^\infty(\cJ,H^m)\cap C(\cJ,H^{m-1})$, including the choice of $a$, for $F\in L^\infty(\cJ,H^m)$. We use the same measurability convention as in Lemma~\ref{l:earlyall}. It satisfies
\begin{align}
 \|\sg\varphi f\|_{\Omega,L^2;\cJ}+\|a\|_2
 &\le C L^{24.5}(\|f_I\|_2+\|F\|_{\Omega,L^2;\cJ}),\label{e:terminallow}\\
 \|f\|_{\Omega,H^m;\cJ}
 &\le L^{C_m}(\|f_I\|_{H^m}+\|F\|_{\Omega,H^m;\cJ}).\label{e:terminalhigh}
\end{align}
The same conclusions hold at order $m-1$. The weight can be multiplied by a constant provided the initial and trace norms are divided by its new value at $s_e$.
\end{prop}

\begin{proof}
We first solve the equation for $v=\sg\varphi f$ in $L^2$. By Lemma~\ref{l:variation} it has the form
\begin{equation}\label{e:terminalv}
 v_s=\mathscr L_f v-c\partial_x v+\mathscr R v+\sg\varphi F ,
 \qquad c=\lambda A_Z-\lambda_f U+c_r,
\end{equation}
where $\mathscr L_f$ is the frozen operator in \eqref{e:unweighted}, mode by mode. The operator $\mathscr R$ consists of multiplication by
\[
 -\lambda(A_Z)_x+(\lambda\partial_x\Phi_1+\partial_Y\Phi_2)(x,y+Z)
\]
and the difference of the weighted differentiated potentials
\[
 \sg\varphi\,(\lambda\partial_x T_Z-\lambda_f\partial_x T_{0,f})\,\varphi .
\]
Here $T_{0,f}$ is the flat full potential at $\lambda_f$ and the input factor $\varphi$ denotes multiplication. By Lemma~\ref{l:kernel} and Remark~\ref{r:period},
\begin{equation}\label{e:shiftop}
 \|c-c_r\|_{C^{m+1}}+\|\mathscr R\|_{H_x^i L_y^2\to H_x^i L_y^2}\le C_m r_0,
 \qquad 0\le i\le m .
\end{equation}
Moreover each of these two coefficients or operators is a sum of a part which shifts horizontal frequencies by $\pm1$ and a remainder bounded by $C_m L^{-28}$ in the same norms. This follows by expanding to first order in $Z^{(1)}$ at the flat graph. We have $r_0^2=L^{-44}$. For the extra transport we use $\|c_r\|_{C^1}\le C L^{-P_m}$ at this stage.

\medskip
\noindent\emph{The frozen equation on bounded frequencies.}
Decompose these frequencies into
\[
 \mathcal T=\{k:\ \big||k|-1\big|\le\mu\},\qquad
 \mathcal O=\{|k|\le3/2\}\setminus\mathcal T .
\]
Consider first the frozen evolution with a source. At the frequencies with $\sigma_f>h$ solve the growing component backwards from zero and the rest forwards with the given initial component. Otherwise solve the entire equation forwards. In all these estimates we divide by $\Omega$. On an individual growing line the exponential kernel after division is at most one in its direction of integration. At frequencies with $\sigma_f\le h$ we keep the two solutions together and use the forward bounds in Corollary~\ref{c:frozen}. In particular, at equality the quotient of the exponential factors for $s\ge u$ is
\[
 \frac{\Omega(u)}{\Omega(s)}e^{\sigma_f(s-u)}=1.
\]
We make no estimate by the reciprocal of $|\sigma_f-h|$ on either side of the equality.

On $\mathcal T$ the norm of each integral kernel after weighting is at most $C(1+S)$, by \eqref{e:jointgroup} in the forward case and by \eqref{e:uppergroup} and $\sigma_f>h$ otherwise. For the square we use the bound of Section~\ref{s:squareshear}. On $\mathcal O$ the distance to the upper crossing in $k$ is at least $\mu/2$ by \eqref{e:tuning}. Thus the cost there near this crossing is at most $C\mu^{-1/2}$. At small $|k|$, if $\sigma_f>h$, then
\[
 |k|^{-1}\le C\mu^{-1/2}(1+|\log\mu|)^{1/2}
\]
by \eqref{e:smallgroup}. If $\sigma_f\le h$, we have $|k|\le C\sqrt\mu$ near zero, and the joint bound costs at most $C(1+S\sqrt\mu (1+|\log\mu|))$. Mode zero is constant in the homogeneous equation.

Use these bounds at each pair of times \emph{before} taking the $\ell^2$ sum in the frequencies. Integration in time costs at most $S\le C L^{12}(\log Q)^2$. Including initial data, the solution operators from the weighted supremum norm in time with values in $L^2$ into the same norm cost at most
\begin{equation}\label{e:twocosts}
 L^{24.5}\quad\text{on }\mathcal T,\qquad
 L^{18.5}\quad\text{on }\mathcal O
\end{equation}
for large $L$. For instance the second bound includes $C S^2\sqrt\mu(1+|\log\mu|)$. In making this estimate we have allowed an arbitrary source, with no horizontal derivative in front of it.

\medskip
\noindent\emph{High frequencies and the coupling between the two sets.}
On $|k|>3/2$ use the positive energy
\[
 \sum_{|k|>3/2}\ip{v_k}{\mathcal B_{f,k}v_k}
\]
at the frozen parameters. It is uniformly equivalent to $\|P_Hv\|_2^2$. Include the real transport $-P_H(c\partial_x P_H v)$ in the evolution of the high frequencies. The contribution of the multiplication part of the energy costs $C\|c_x\|_\infty$ in logarithmic rate by integration by parts. In the nonlocal part transfer the derivative to the potential or the coefficient as in Lemma~\ref{l:earlyall}, obtaining $C\|c\|_{C^1}$. Since $r_0=o(h)$, the weight absorbs these terms. With a high source and initial data the cost is at most $C/h$, which is bounded by the second number in \eqref{e:twocosts}. The construction by horizontal projection and the uniqueness argument of Lemma~\ref{l:earlyall} apply here in $L^2$.

Write $T_1$ for the $\|\cdot\|_{\Omega,L^2}$ norm on $\mathcal T$ and $T_2$ for the sum of the norms on $\mathcal O$ and on the high modes. Write $I$ for the sum of the norms of the initial value $\sg\varphi f_I$ and the source $\sg\varphi F$ with the indicated weight. In estimating the source from other frequencies the transport is bounded from $L^2$ into either low set by integration by parts, and into the high set from the two low sets by the bound on their frequencies. The first order term from $\mathcal T$ to itself vanishes, since a shift by one cannot connect two of these frequencies. See Figure~\ref{f:shifts}. Consequently the estimates for \eqref{e:terminalv} are
\begin{equation}\label{e:twobands}
 \begin{split}
 T_1&\le C L^{24.5}\big(I+L^{-28}T_1+r_0 T_2\big),\\
 T_2&\le C L^{18.5}\big(I+r_0 T_1+r_0 T_2\big).
 \end{split}
\end{equation}
For given components in $\mathcal T$, solve for the others by a contraction, since $L^{18.5}r_0\to0$. Substitute this solution in the equation on $\mathcal T$. Its contraction constant is at most
\[
 C\big(L^{24.5-28}+L^{24.5+18.5}r_0^2\big)
 = C(L^{-3.5}+L^{-1}).
\]
This gives existence and uniqueness and the bound $T_1+T_2\le C L^{24.5}I$. The bound holds also for the endpoint traces. Indeed the low modes are continuous in $L^2$ by their integral equations. On the high modes the equation bounds the time derivative in $H^{-1}$, giving a weakly continuous $L^2$ representative to which the same bound applies. The missing initial coefficient $a$ is exactly $v(s_e)-\sg\varphi f_I$. Since this difference is in the range of $\mathcal P$, estimating it does not require another application of the possibly large projection. This proves \eqref{e:terminallow} for the weighted variable.

We can now explain the choice of exponents in \eqref{e:balance}. If we write $\mu=L^{-a}$ and insist on $\sqrt{r_0}/\mu=L$, we have $r_0=L^{2-2a}$. Up to logarithms the two estimates in \eqref{e:twocosts} would cost $\mu^{-2}$ and $\mu^{-3/2}$. The product of these estimates with $r_0^2$ is $L^{4-a/2}$. Taking $a=12$ leaves room to absorb all the logarithms. Using the worse of the two estimates twice would give $L^4$ for \emph{every} choice of $a$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.48cm,y=1cm]
 \foreach \i in {-2,-1,0,1,2}{
  \draw[gray] (\i,-.08)--(\i,.08);
  \node[below] at (\i,-.10) {$\i$};
 }
 \foreach \i in {-1,1}{
  \fill[marking!24] ({\i-.095},-.11) rectangle ({\i+.095},.11);
  \draw[marking,very thick] ({\i-.095},0)--({\i+.095},0);
  \node[marking,above] at (\i,.14) {$\mathcal T$};
  \draw[band,->,thick] ({\i-.045},.13) to[bend right=38] ({\i-1+.045},.13);
  \draw[band,->,thick] ({\i+.045},.13) to[bend left=38] ({\i+1-.045},.13);
 }
 \draw[->] (-2.32,0)--(2.4,0) node[right] {$k$};
 \draw[dashed,gray] (-1.5,-.31)--(-1.5,1.12);
 \draw[dashed,gray] (1.5,-.31)--(1.5,1.12);
 \node[band] at (0,1.15) {$\mathcal O$};
 \node[font=\footnotesize] at (-1.96,1.15) {High};
 \node[font=\footnotesize] at (1.96,1.15) {High};
\end{tikzpicture}
\caption{At first order the wave sends frequencies near $1$ and $-1$ to frequencies near $0$, $2$ or $-2$. The bound on the return to $\mathcal T$ involves the product of the two different estimates in \eqref{e:twocosts}.}\label{f:shifts}
\end{figure}

\medskip
\noindent\emph{Recovering the graph and estimating derivatives.}
The full initial trace $f_I+\mathcal Z a$ has now been determined and belongs to $H^m$ by \eqref{e:liftbound}. With this trace solve \eqref{e:terminal} forwards. At this point we only need existence on a fixed finite interval. It follows from the energy estimate for a real transport with a bounded linear source on $H^m$, by Lemmas~\ref{l:variation} and~\ref{l:kernel}. One can use the same horizontal projections as above. The product of the solution by $\sg\varphi$ is $v$ by forward uniqueness for \eqref{e:terminalv}. This also proves the stated uniqueness for $f$. We next prove the quantitative bound, for which a forward estimate alone would be much too large.

Put $I_m=\|f_I\|_{H^m}+\|F\|_{\Omega,H^m}$ and $X_m=\|f\|_{\Omega,H^m}$. On the low modes all horizontal derivatives of $v$ are already bounded by \eqref{e:terminallow} times a constant depending on $m$. Differentiate the high equation horizontally up to $m$ times and use the high energy just proved. The smooth commutators and the source from $\mathscr R$ cost at most $C_m r_0\|v\|_{H_x^mL_y^2}$ by \eqref{e:shiftop}. For the commutators containing derivatives of $c_r$ use
\[
 \|[\partial_x^i,c_r]\partial_x v\|_2
 \le C_m\|c_r\|_{H^m}\|f\|_{H^m},\qquad 0\le i\le m .
\]
The top transport is again estimated by integration by parts. Since $r_0/h=o(1)$, this gives
\begin{equation}\label{e:vhigh}
 \|v\|_{\Omega,H_x^m L_y^2}\le L^{C_m}(I_m+L^{-P_m}X_m).
\end{equation}

For the unweighted graph, in the sense of removing the spatial factor $\sg\varphi$, use
\begin{equation}\label{e:rawrecover}
 f_s+(\lambda_f U+c) f_x=\lambda_f\partial_x T_{0,f}(\varphi v)+\mathcal R_0 f+F .
\end{equation}
The operator $\mathcal R_0$ is the unweighted version of $\mathscr R$ with the potential input $pf$. It has norm at most $C_m r_0$ on derivatives of total order at most $m$ with at most $j$ vertical derivatives, for every $0\le j\le m$, by \eqref{e:tbound} and its proof. With only horizontal derivatives the first term on the right is bounded by \eqref{e:vhigh}. For one or more vertical derivatives use \eqref{e:triangular}, or in function notation
\[
 \|\partial_y^j\partial_x^i\lambda_f\partial_x T_{0,f}(pf)\|_2
 \le C\|\partial_y^{j-1}\partial_x^{i+1}(pf)\|_2,\qquad j\ge1 .
\]
This uses one fewer vertical derivative at the same total order. Commutators with $\lambda_f U$ have the same property. Commutators with $c-c_r$ cost $C_m r_0$ times the norm with at most $j$ vertical derivatives, and those with $c_r$ cost $C_m L^{-P_m}X_m$ in the time weight. The ordinary weighted transport estimate costs at most $C/h$ for a source, since $\|\partial_x c\|_\infty=o(h)$. Induction on $j$, absorbing $C_m r_0/h$ at each step, gives
\[
 X_m\le L^{C_m}(I_m+L^{-P_m}X_m).
\]
All powers here can be fixed before choosing $P_m$. Taking it sufficiently large proves \eqref{e:terminalhigh}.
\end{proof}

\section{Joining the two intervals and solving the nonlinear equation}\label{s:nonlinear}

We will use the estimates of the preceding two sections twice. We first construct a solution on a short period, with the actual time dependent shear and no other exterior field. Later on, we repeat this solution on a long cylinder and make a further correction. For the latter we will need both intervals at the same time. Let us first explain how their boundary conditions fit together.

\subsection{The data at the common endpoint}

Use $\mathcal A_+=\{\sigma_f>h\}$ as in Proposition~\ref{p:terminal}. On $\cI$ use \eqref{e:earlyall} and on $\cJ$ use the evolution equation in \eqref{e:terminal}. Assume the hypotheses of Lemma~\ref{l:earlyall} and Proposition~\ref{p:terminal} on their respective intervals. Write
\[
 W_*(s)=
 \begin{cases}
 \omega(s)&s\in\cI,\\
 \Omega(s)&s\in\cJ.
 \end{cases}
\]
Both weights take the value one at $s_e$.

\begin{lemma}\label{l:join}
For the two evolution equations with source $F$ there is a linear choice of a solution continuous at $s_e$ with $\mathcal P(\sg\varphi f(0))=0$ and
\begin{equation}\label{e:joined}
 \|f\|_{W_*,H^m}\le Q^{C_m}\|F\|_{W_*,H^m}.
\end{equation}
The same choice works at order $m-1$.
\end{lemma}

\begin{proof}
Solve on $\cI$ with the datum $a$ at $s_e$. Its trace has the form $\mathcal Z a+f_I(a)$, where
\[
 \mathcal P(\sg\varphi f_I(a))=0,\qquad
 \|f_I(0)\|_{H^m}\le Q^{C_m}\|F\|_{\omega,H^m;\cI},\qquad
 \|f_I(a)-f_I(0)\|_{H^m}\le (L^{C_m}/Q)\|a\|_2 .
\]
The last inequality is precisely the reason for proving \eqref{e:alignment}. Use $f_I(a)$ as the given part of the trace in Proposition~\ref{p:terminal}. Denote the resulting missing coefficient by $b(a)$. The linear part of this affine map has norm at most $L^{C_m}/Q<1/2$, increasing $C_m$ if necessary. Thus there is a unique $a$ such that $b(a)=a$. The two traces agree as graphs, and the bounds for the two inverses give \eqref{e:joined}.
\end{proof}

\subsection{The iteration}

We describe the nonlinear step in detail to make clear the issue of losing a derivative. In a time interval with a given reference graph $Z$ let
\[
 F_Z=\mathcal F(Z)-Z_s.
\]
We look for a correction $f$ so that $Z+f$ solves \eqref{e:graphflow}. Given an approximation $u$ to $f$, we solve for the next approximation by
\begin{equation}\label{e:iterate}
 f_s=\mathcal F'(Z)f-c(u)f_x+F_Z+\mathcal Q_Z(u),\qquad
 c(u)=\lambda(A_{Z+u}-A_Z).
\end{equation}
At a fixed point this is the desired equation by \eqref{e:quasilinear}. In particular the term containing the highest derivative is a real transport included in the linear equation.

On $\cI$ we will use references and fields satisfying, for every fixed $P$,
\begin{equation}\label{e:earlyreference}
 \sup_\cI\big(\|Z\|_{C^{m+2}}+\|\Phi\|_{C^{m+2}}+
                     |\widehat B-B|\big)\le C_{m,P}Q^{-P}.
\end{equation}
If the cutoff is used then $1/d$ has the same smallness. It follows from Lemmas~\ref{l:variation} and~\ref{l:kernel} that $\mathcal F'(Z)$ is $\cL_{\lambda,B}$ plus the admissible smooth terms in Lemma~\ref{l:earlyall}. More precisely, take $c_{\rm sm}=\lambda(A_Z-U_B)$, and put the multiplication by $-\lambda(A_Z)_x$, the divergence of the prescribed field and the difference of the differentiated potentials in $\mathcal R$. These terms are smaller than every inverse power of $Q$, since the changes of variables and the factors $\lambda,\widehat B$ cost only powers of $Q$. The less regular part of the transport is $c(u)$. On $\cJ$ we use \eqref{e:reference} and $c_r=c(u)$. The bounds \eqref{e:quadratic} hold with constants $Q^{C_m}$ on $\cI$ and $C_m$ on $\cJ$.

Here is a useful common form of the iteration argument. Let $\omega_0$ be the time weight of one of the linear estimates, and $M_0=\max\omega_0$. Use the notation $X_i=\|\cdot\|_{\omega_0,H^i}$ for the solution and source norms. We use either interval separately with the trace condition of its linear estimate, or both as in Lemma~\ref{l:join}. In all cases write $K_m$ for an upper bound for the linear solution constants at orders $m,m-1$, for the constants in the nonlinear estimates and for one. It can be taken to be $Q^{C_m}$ if $\cI$ is used and $L^{C_m}$ for $\cJ$ alone. The powers are fixed for references with the indicated bounds. Include in $d_0$ the $X_m$ norm of $F_Z$ and the norm of any given trace data divided by the weight at their endpoint.

Choose $b$ so small that $M_0 b$ lies within the radius of the expansions in Section~\ref{s:kernelbounds}. This radius can be taken to be an inverse power of $Q$ if we use $\cI$, and a fixed positive number on $\cJ$ alone. On the ball $X_m(u)\le b$ we have
\[
 \sup_s\|c(u)\|_{H^m}\le K_m M_0 b,\qquad
 X_m(\mathcal Q_Z(u))\le K_m M_0 b^2 .
\]
Require the first bound to be below the smallness thresholds for the linear estimates. Then \eqref{e:iterate} maps the ball to itself if $K_m d_0\le b/2$ and $K_m^2 M_0 b$ is sufficiently small. For two inputs $u,\tilde u$ giving $f,\tilde f$, the difference equation with coefficient $c(u)$ has extra source
\[
 \mathcal Q_Z(u)-\mathcal Q_Z(\tilde u)
     -(c(u)-c(\tilde u))\tilde f_x .
\]
At order $m-1$ its norm is bounded by $C_m K_m M_0 b X_{m-1}(u-\tilde u)$. Here we used the product inequality and only $m$ derivatives of $\tilde f$. Applying the same linear estimates gives a contraction at order $m-1$.

There is a detail concerning this last application when an inverse is not unique. On the low frequencies of $\cI$ the prescription is always to apply the \emph{same} right inverse of Proposition~\ref{p:earlylow} to the sum of the sources and the prescribed projection. Subtracting two such identities gives exactly the prescription for the difference equation. On the high frequencies the forward solution is unique and on $\cJ$ we proved uniqueness for the data in \eqref{e:terminal}. In the joined problem the difference traces satisfy the same matching identity. Thus the difference estimate uses the same choice at both orders.

Starting at zero we obtain strong convergence in $C(H^{m-1})$, since the weight at fixed $L$ is bounded above and below by positive constants. At each time the bound at order $m$ passes to the limit by weak compactness. Thus the limit belongs to the ball, including at the endpoints. The equation passes to the limit, for example in $H^{m-2}$, and the trace conditions pass by strong convergence. The coefficients at every finite iteration can be taken continuous in time at the lower order. All the estimates apply also to bounded measurable coefficients at the top order with this lower order continuity, by the same projection argument or by smoothing in time.

\subsection{Continuous dependence}\label{s:continuous}

The reason for asking for continuity in Proposition~\ref{p:one} is the use of the fixed point theorem in Section~\ref{s:fixedpoint}. Here we work at a fixed $L,N$ and on a compact set of the given functions. In particular, constants in an estimate for continuity can depend on $L,N$. We identify each of the intervals with $[0,1]$ by an affine change of time. Its length then multiplies the generator and the source.

Let us check continuity for one application of \eqref{e:iterate}. Assume the inputs are uniformly bounded in $H^m$ and converge uniformly in time in $H^{m-1}$. Take convergence of the references and prescribed fields in the indicated smooth norms, of $\lambda,B,\widehat B$ uniformly and of the errors $F_Z$ in $L^\infty(H^{m-1})$. The transport coefficients converge in $H^{m-1}$ on this fixed cylinder, by \eqref{e:quadratic} and its difference estimate. The order zero operators in the linearizations converge in the operator norm on $H^{m-1}$. For the differentiated flat potential this follows from the uniform bound on the logarithmic derivative in $\lambda$ of its multiplier. For the difference of potentials use the convergent expansions in Lemma~\ref{l:kernel} and differentiate the kernels in $\lambda$ as in Remark~\ref{r:period}. Here $\lambda$ stays in a compact subinterval of $(0,\infty)$ for the given $L$. On $\cI$ the smallness of the graphs absorbs the powers of $Q$ in these estimates.

On $\cJ$ we simply subtract two equations. The projections and lifts in \eqref{e:terminal} are fixed. On the right, the change in the transport applied to a solution bounded in $H^m$ tends to zero in $H^{m-1}$. In particular the change in the length of the interval is harmless. Proposition~\ref{p:terminal} at order $m-1$ gives the desired convergence, including that of the missing coefficient.

On $\cI$ the solutions of the equation alone with the specified projection need not be unique. To compare them, recall the proof of Lemma~\ref{l:earlyall}. First apply the chosen inverse at low frequencies and the forward evolution at high frequencies. The former is continuous as an operator by the construction at the end of Section~\ref{s:passage}. For the latter the difference estimate at order $m-1$ applies as on $\cJ$, since the high initial value is fixed. The remaining terms in the Neumann series are obtained by repeating these operations with the sources in \eqref{e:projecttransport} and $\mathcal R f$. Each finite sum is bounded at order $m$ and continuous at order $m-1$, by the same argument and the product estimate at that order. The series converges uniformly. The iteration for $b(a)=a$ in Lemma~\ref{l:join} has the same properties. Thus solving the linear equations with our prescription preserves continuity at order $m-1$ with a uniform bound at order $m$.

We can apply this argument at each step starting from zero. We lose no further derivatives as the number of iterations increases. By uniform convergence in the lower norm, the graph obtained in the limit depends continuously on the given functions. We take a few additional fixed orders whenever we need a uniform spatial norm of the graph or of its time derivative, the latter being given by the equation.

\subsection{A solution periodic in the short horizontal variable}\label{s:pure}

We first take $N=1$, the full velocity, $\Phi=0$, and the exact functions $\lambda,\widehat B$ on $[s_0,0]$ in \eqref{e:graphflow}. We write $Z_p$ for the solution we construct. For every fixed $m$, by taking $L$ sufficiently large, we obtain
\begin{align}
 \|Z_p\|_{\omega,H^m;\cI}&\le Q^{C_m} r_e,\qquad r_e=r(s_e)=L^{-22}e^{-(\log Q)^2},\label{e:pureearlier}\\
 \|Z_p(s)-r(s)Z_1\|_{H^m}&\le L^{-10}r(s)\qquad(s\in\cJ).\label{e:purelater}
\end{align}
The norms here are over one period. The functions are real and odd under simultaneous reflection. We choose the solutions continuously on the given compact set of histories.

To see this, on $\cI$ take $Z=0$ in \eqref{e:iterate} and $\mathcal A_+=\{-1,1\}$ in Proposition~\ref{p:earlylow}. Prescribe the growing projection of $\sg\varphi Z_p$ at $s_e$ to be $r_e\sg\varphi Z_1$. This is possible since $\sigma_f(1)=h$. The lift of this datum is exactly $r_e Z_1$. We have $F_Z=0$. By \eqref{e:rates} the change from $B$ to $\widehat B$ is smaller than any inverse power of $Q$. Since also $r_e$ is smaller than every inverse power of $Q$, the iteration with $\omega_0=\omega$, $M_0=1$ gives \eqref{e:pureearlier}. The trace estimate in Lemma~\ref{l:earlyall} gives
\begin{equation}\label{e:puretrace}
 \|Z_p(s_e)-r_e Z_1\|_{H^m}\le (L^{C_m}/Q)r_e+Q^{C_m} r_e^2 .
\end{equation}

On $\cJ$ take $Z=Z^a$ of Lemma~\ref{l:series}. Use a sufficient number of derivatives there for \eqref{e:reference} and a residual $L^{-A}r(s)$ with $A$ to be chosen. By \eqref{e:approxwave}, the higher terms have size at most $C_{m,A} r(s)L^{-20}$ in each of these orders. This is more than sufficient in \eqref{e:reference}. The additional error due to the actual $\lambda,\widehat B$ is at most $(L^{C_m}/Q)r(s)$ by \eqref{e:freeze} and Remark~\ref{r:period}. The flat shear has zero graph velocity for either choice of parameters, which gives the factor $r(s)$ here. At the left endpoint \eqref{e:puretrace} and \eqref{e:approxwave} give
\[
 \|Z_p(s_e)-Z^a(s_e)\|_{H^m}\le L^{-A}r_e
\]
for any fixed $A$ and large enough $L$, since $r_e/\mu$ is smaller than every inverse power of $Q$.

Apply the iteration with $\omega_0=e^{hs}$, a constant multiple of $\Omega$, so $M_0=1$. There is no missing component on this period. We have $d_0\le C L^{-A} r_0$ after increasing the accuracy in Lemma~\ref{l:series} if needed. For any prescribed $A'$ we can make the correction at most $L^{-A'}r(s)$ by taking $A$ sufficiently large depending on $m,A'$. Indeed the powers in the linear estimate and the transport smallness condition depend only on the bounds in \eqref{e:reference}, in which the constant for the first harmonic is fixed by $Z_1$. Thus there is no dependence of these powers on the degree of the approximation. Taking $A'>10$ gives \eqref{e:purelater}.

\subsection{Proof of Proposition~\ref{p:first}}\label{s:firstproof}

Use the square profile $b=b_\alpha$ of Section~\ref{s:squareshear}, with $L=L_1$, and $Z^a$ from Lemma~\ref{l:series} on $-L^{12}\le s\le0$. Put
\[
 a_1=\max b-\min b,\qquad
 q_1^0=\frac{\theta_{Z^a(-L^{12})}-\min b}{a_1}.
\]
This is a fixed smooth initial scalar, since the polynomial has smooth coefficients on the closed intervals and $p$ is flat at their endpoints. We have $a_1\asymp1$. Use $V$ as the prescribed field in \eqref{e:graphflow}. The additional residual on the square is $O_m(e^{-c_1 L})$ in any required fixed norm. Since $e^{hs}\ge e^{-1}$ here, the proof on $\cJ$ just given works with zero initial correction. Thus the resulting graph $Z$ satisfies \eqref{e:purelater} with $Z$ in place of $Z_p$.

Set $W_1=(\theta_Z-\min b)/a_1$. This solves \eqref{e:square} since $\U$ annihilates constants. Its plateau contains $|z_2|\le4\gamma$. The vertical velocity there is $O(r(s)+e^{-c_1 L})$, since the flat velocity is horizontal, so its time integral is $O(L^{-10})$. The upper right entry of the matrix is $U_\alpha'(0)+O(r(s))$ with $U_\alpha'(0)\ge c>0$ by Section~\ref{s:squareshear}. The diagonal entries are $O(r(s))$. By \eqref{e:saddlesign}, the lower left entry is $r(s)G_1(pF)(0)$ with error $O(r(s)L^{-10}+r(s)^2)$. In fact in the gap we integrate the differentiated kernel only against the difference from a constant. Finally \eqref{e:graphflow} gives $\|Z_s\|_{C^1}\le C L^{-22}$ using a fixed number of derivatives in \eqref{e:purelater}. Differentiating the integral for the matrix gives the same bound for its $s$ derivative. This uses no time derivative of $V$. The construction is continuous by the iteration argument, which proves Proposition~\ref{p:first}.

\section{The slowly varying part of the solution}\label{s:slow}

We still have to incorporate the fields in \eqref{e:givenfields}. The second one is small even compared to $\omega(s_0)$. The same cannot be said of $V_0$. On the other hand $V_0$ varies very slowly on the scale of the width of the strip. We use this property to construct an approximate solution with $V_0$ alone, in the absence of the growing wave. It is this solution that we subtract before using the time weight $\omega$.

We work with the compact profile \eqref{e:profile} and the cutoff velocity $K_d$. Write
\[
 \cM'=Q^{10001},\qquad N=\lceil D^{6/5}\rceil.
\]
In particular $\cM'\gg\cM$ and $2\pi N/\lambda$ is much larger than $R_b$ for all $t\ge t_0$. The factor $\sqrt N$ arising from integration over this period will be small compared to $D^{9/10}$.

\begin{lemma}\label{l:slow}
There are an odd vector field $V^e$ on the plane for $0\le t\le t_0$, and an odd vector field $\Phi(s,x,Y)$ of period $2\pi N$ in $x$ for $s_0\le s\le0$, such that
\begin{align}
 V^e(t,X,Y)&=V_0(t,X,Y)+O(e^{-\cM'}),\label{e:earlyfield}\\
 \nu(t)\Phi(s(t),\lambda(t) X,Y)&=V_0(t,X,Y)+O(e^{-\cM'})\label{e:latefield}
\end{align}
on $|X|,|Y|\le R_b/2$. These estimates hold with any prescribed fixed number of spatial derivatives. Globally the two fields have $C^m$ norms bounded by $Q^{C_m}D^{-9/10}$.

There is an even scalar $W_e$ in the whole plane for $0\le t\le t_0$ with $W_e(0,X,Y)=b(Y)$, given by a graph $Z_e(t,X,y)$, such that
\begin{equation}\label{e:slowearly}
 (\cA+(\nu K_d W_e+V^e)\cdot\grad_{X,Y})W_e=\mathcal E_e,
 \qquad \|\mathcal E_e\|_{C^m}\le e^{-\cM'}.
\end{equation}
On $s_0\le s\le0$ there is an odd graph $Z_b(s,x,y)$ of period $2\pi N$ in $x$ with
\begin{equation}\label{e:slowlate}
 \|(Z_b)_s-\mathcal F(Z_b)\|_{C^m}\le e^{-\cM'},\qquad
 \|Z_e\|_{C^m}+\|Z_b\|_{C^m}\le Q^{C_m}D^{-9/10}.
\end{equation}
In \eqref{e:slowlate} we use the prescribed field $\Phi$, the shear $\widehat B$ and the cutoff velocity. At the joining time
\begin{equation}\label{e:slowmatch}
 Z_b(s_0,\lambda(t_0)X,y)=Z_e(t_0,X,y)+O(e^{-\cM'})
 \qquad (|X|\le R_b/2)
\end{equation}
in $C^m$. The constructions can be made continuously in the histories. As usual $m$ is arbitrary and fixed and $L$ is sufficiently large depending on $m$.
\end{lemma}

\begin{proof}
We give the argument on the line first. All Fourier cutoffs in this proof preserve reality and the reflection symmetries.

\medskip
\noindent\emph{Truncating the field.}
Multiply $V_0$ by $\varrho(X/(2R_b))\varrho(Y/(2R_b))$ and extend by zero. By \eqref{e:givenfields} the resulting field $\widetilde V$ satisfies
\begin{equation}\label{e:fieldfourier}
 |\widehat{\widetilde V}(t,\xi,\eta)|
 \le C D^{-9/10}R_b^2
       \exp\big(-c\sqrt{d(|\xi|+|\eta|)}\big).
\end{equation}
Indeed integrate by parts $n$ times in the variable with larger frequency and take $n$ comparable to a sufficiently small multiple of $\sqrt{d(|\xi|+|\eta|)}$, using \eqref{e:gevrey}. Let $V^e$ be the restriction in Fourier variables to
\[
 |\xi|,|\eta|\le \Lambda_0=Q^{40000}/D .
\]
We also use this truncation for $t\ge t_0$ in preparing $\Phi$. Since $\sqrt{d\Lambda_0}=Q^{15000}/10$, the discarded part has norm at most $e^{-10\cM'}$ in every fixed number of derivatives. The Fourier $L^1$ norm is bounded by $C D^{-9/10}(R_b/d)^2\le Q^C D^{-9/10}$. Notice that even this very accurate approximation uses only very small frequencies. The extension need not preserve divergence. Its divergence is accounted for in \eqref{e:variation}.

\medskip
\noindent\emph{A norm for functions with small horizontal frequencies.}
For the horizontal variable $X$ on the line define
\[
 |Z|_{\rho,i}=\int e^{\rho|\xi|}\|\widehat Z(\xi,\cdot)\|_{C^i(E)}
                  \frac{\dd\xi}{2\pi}.
\]
On a periodic interval we use the sum with the usual Fourier series coefficients and the actual frequencies. Products have norm at most $C_i$ times the product of the norms. The same estimate holds for convolution of the Fourier coefficients against a finite measure with the corresponding exponential moment. We use $i\ge2$ as large as needed.

We need one estimate on the potential evaluated on the graph. Let $\mathcal D_d(Z)$ be the potential of $\theta_Z$ evaluated at $Y=y+Z$, minus the potential of $b$ at $y$, with kernel $G^{\rm cut}_d$ in the variables $(X,Y)$. The self-induced right hand side of the graph equation is $\partial_X\mathcal D_d(Z)$. At degree $n\ge1$ the polarized coefficient of $\mathcal D_d$ is
\begin{equation}\label{e:slowpot}
 \frac1{n!}\iint b'(y')\partial_2^{n-1}G^{\rm cut}_d(r,y-y')
       \prod_{j=1}^n\big(Z_j(X,y)-Z_j(X-r,y')\big)\dd r\dd y' .
\end{equation}
In using \eqref{e:slowpot} it is important that we cut off the potential in a square. The vertical distances in the formula, even for the graphs between $0$ and $Z$, are smaller than $5$. Thus the vertical cutoff is identically one on the relevant set. The horizontal cutoff is never differentiated in this expansion.

To obtain \eqref{e:slowpot}, in the integral for the potential change variables to $Y'=y'+Z(X-r,y')$ and integrate a vertical primitive of the kernel by parts in $y'$. The Jacobian $1+Z_{y'}$ is exactly the factor needed in this integration. Subtraction of the flat potential and Taylor expansion give \eqref{e:slowpot}. The integrand at each degree is bounded near the diagonal for Lipschitz inputs. The Taylor remainder is bounded by $C^{n+1}|\Delta Z|^{n+1}|(r,y-y')|^{-n-1}$ there, where $\Delta Z$ is the difference in \eqref{e:slowpot}. These estimates follow on $r\ne0$ by the ordinary one variable Taylor formula, and suffice to justify the identity by integration.

If each input has horizontal frequencies at most one in absolute value, \eqref{e:slowpot} has norm bounded by
\begin{equation}\label{e:slowpotbound}
 C_i^{n+1}(1+\log d)\prod_{j=1}^n |Z_j|_{\rho,i}.
\end{equation}
To check this on single frequencies differentiate in $y$ keeping $y-y'$ fixed and using the extensions in Section~\ref{s:graphs}. All differences except possibly one have a spare vertical derivative. They each supply a factor $C|(r,y-y')|$ near the diagonal, using $|1-e^{-i\xi r}|\le |r|$. The kernel including $1/n!$ has size at most $C^n |(r,y-y')|^{-n}$, leaving an integrable inverse distance. For $|r|\ge1$ the integral costs at most $C_i^{n+1}(1+\log d)$ by the horizontal cutoff and the bounded vertical distances. The output frequency is the sum of the input frequencies. Integration or summation of the convolution proves \eqref{e:slowpotbound}, with the same proof for every $\rho\ge0$. In the angle $x$ it suffices that the physical frequencies $\lambda |k|$ be at most one, and we can take the exponential weight in $|k|$.

\medskip
\noindent\emph{The equation before $t_0$.}
In the early variables the equation for a graph, including the imposed field $V^e$, is
\begin{equation}\label{e:slowrhs}
 \begin{split}
 (\partial_t+2\chi X\partial_X)Z
  &=\mathscr G_t(Z),\\
 \mathscr G_t(Z)&=-b_*(y+Z)\partial_X Z+\nu\partial_X\mathcal D_d(Z)\\
 &\quad+V^e_2(t,X,y+Z)-V^e_1(t,X,y+Z)\partial_X Z .
 \end{split}
\end{equation}
Here $b_*(y+Z)$ means the product of the number $b_*(t)$ and $y+Z$. We solve this equation with a Fourier projection on the right. Put
\[
 \Lambda_1=Q^{60000}/D,\qquad
 \rho(t)=D Q^{-42000}\frac{g(t)^2}{\max_{u\le t}g(u)^2}.
\]
Let $P_{\Lambda_1}$ retain $|\xi|\le \Lambda_1$. The solution operator $\mathscr S(t,u)$ for the dilation on the left takes a frequency $\xi$ to $\xi g(u)^2/g(t)^2$ and preserves the Fourier $L^1$ norm. Moreover
\[
 \rho(t)g(u)^2/g(t)^2\le\rho(u)\quad(u\le t),\qquad
 D Q^{-42000}/L^2\le\rho(t)\le D Q^{-42000}.
\]
We use the integral equation
\begin{equation}\label{e:slowintegral}
 Z_e(t)=\int_0^t\mathscr S(t,u)P_{\Lambda_1}\mathscr G_u(Z_e(u))\dd u.
\end{equation}
It takes values in the subspace with horizontal frequencies at most $L^2 \Lambda_1$.

Let us check contraction in the supremum over time of $|\cdot|_{\rho(t),i}$ on this subspace. A derivative on $Z$ costs at most $L^2 \Lambda_1$, and a projected output derivative costs at most $\Lambda_1$. By \eqref{e:slowpotbound} the potential is Lipschitz on a sufficiently small fixed ball with constant $C_i(1+\log d)$. For the composed field use its Fourier representation, expanding $\exp(i\eta Z)$ by its ordinary exponential series. We have $\rho(t)\Lambda_0\le1$ and $|\eta|\le \Lambda_0<1$. It follows from \eqref{e:fieldfourier} and the product estimate that the norm of the composition and its Lipschitz constant on the ball are at most $Q^{C_i} D^{-9/10}$. Thus the time integral at zero is at most $Q^{C_i}D^{-9/10}$, and the Lipschitz constant of \eqref{e:slowintegral} is at most
\[
 Q^{C_i}\big(L^2 \Lambda_1+D^{-9/10}\big)=o(1).
\]
We get a solution of norm at most $Q^{C_i}D^{-9/10}$. For fixed $L$ the weights are bounded above and below on these frequency supports. The integral can be read in the usual space of continuous functions of time with values in Fourier $L^1(C^i(E))$, using strong continuity of dilation. In the physical variables this is just integration along $X(t)=g(t)^2 X(0)$. In particular \eqref{e:slowrhs} with the projected right hand side holds pointwise. This argument avoids differentiating the sharp Fourier cutoff.

The error in \eqref{e:slowrhs} is $(P_{\Lambda_1}-\id)\mathscr G_t(Z_e)$. To estimate it, use half of the exponential weight for any fixed number of horizontal derivatives, including the output derivative in $\partial_X\mathcal D_d$. Before this derivative we have \eqref{e:slowpotbound} for the whole potential. The remaining half on discarded frequencies supplies the factor
\[
 \exp(-\rho(t)\Lambda_1/2)\le\exp(-Q^{18000}/(2L^2)).
\]
This proves a bound $e^{-10\cM'}$ for the residual in any required fixed number of derivatives by taking $i$ large enough. The change of variables \eqref{e:graph} then gives \eqref{e:slowearly}, including its initial value.

\medskip
\noindent\emph{Changing the horizontal variable at $t_0$.}
Multiply $Z_e(t_0,X,y)$ and $\nu^{-1}V^e(t,X,Y)$ for $t\ge t_0$ by $\varrho(X/R_b)$, express them in $x=\lambda X$ and extend periodically with period $2\pi N$. The supports fit well inside a period, and $\nu^{-1}$ is bounded by a power of $Q$ by \eqref{e:rates}. In both expressions retain the horizontal frequencies $k=n/N$ with
\[
 |k|\le \Lambda_2=Q^{70000}/D .
\]
Call the results $Z_i$ and $\Phi$, respectively.

For a single input frequency $\xi$ in $X$ the absolute value of its contribution to the Fourier coefficient at $k$ is bounded, apart from its amplitude, by
\[
 C\frac{\lambda R_b}N
       \exp\big(-c\sqrt{R_b|\lambda k-\xi|}\big)
\]
by \eqref{e:gevrey}. On the discarded frequencies $|\lambda k-\xi|\ge\lambda |k|/2$, since $|\xi|\le L^2 \Lambda_1$ and $\lambda$ has a fixed positive lower bound. Thus the sum of the tail even after any fixed number of horizontal derivatives costs at most $e^{-10\cM'}$, by comparison with the integral of a decreasing exponential times a polynomial. In fact $R_b\lambda \Lambda_2\ge c Q^{71000}$, whereas the exponent we need in the error estimate is only $10 Q^{10001}$. On the retained frequencies the sum of the prefactor alone is at most $C\lambda R_b(\Lambda_2+1/N)\le Q^C$. We conclude that the Fourier sums of the $C^i_y$ norms for $Z_i$ and of the vertical Fourier $L^1$ norms for $\Phi$ are bounded by $Q^{C_i}D^{-9/10}$. The vertical frequencies of $\Phi$ still have absolute value at most $\Lambda_0$. This proves \eqref{e:latefield} and the required matching estimate for $Z_i$.

\medskip
\noindent\emph{The equation after $t_0$.}
In the variables $s,x,y$ solve the integral equation for
\[
 (Z_b)_s=P_{\Lambda_3}\mathcal F(Z_b),\quad Z_b(s_0)=Z_i,\qquad
 \Lambda_3=Q^{90000}/D,
\]
with the constant weight radius $\rho=D Q^{-72000}$ in the Fourier sum in $x$. Here $\mathcal F$ uses $K_d$, $\widehat B$ and $\Phi$. The initial value and the field have the same bounds in the weighted sums since $\rho \Lambda_2\le1$. Every input physical frequency is bounded by $\lambda \Lambda_3\ll1$. Thus \eqref{e:slowpotbound} applies as before. There is no dilation in this equation. In place of $L^2\Lambda_1$ we use $\sup\lambda \Lambda_3$ for the horizontal derivative, and all the time lengths and coefficients cost at most powers of $Q$. We obtain by the same contraction a norm at most $Q^{C_i}D^{-9/10}$. The error of projection costs the factor $\exp(-\rho \Lambda_3/2)$, which proves \eqref{e:slowlate}. This also proves \eqref{e:slowmatch}.

All the operations are continuous in the histories. For \eqref{e:slowintegral} one can also check this by iterating from zero. For fixed parameters the frequency supports are bounded and dilations converge strongly on Fourier $L^1$, uniformly on compact sets of inputs. The convergence of the iterates is uniform on the allowed histories. The change of time and periodization use the continuous Fourier integrals just estimated. This completes the proof.
\end{proof}

\section{The solution in the strip}\label{s:finish}

We are ready to prove Proposition~\ref{p:one}. Let us first summarize the role of the estimates on the three intervals in Figure~\ref{f:time}. After $t_0$ we need a correction which is small compared to the wave at the final time and exponentially small in $L$ at $t_0$. The two different time weights give precisely these estimates. Before $t_0$ we can solve a final value problem in the original scalar variables. At this stage we can afford a loss exponential in $l$, since $l=o(L)$.

\subsection{The solution on the long cylinder}

Let $N,Z_b,\Phi$ be as in Lemma~\ref{l:slow}. Multiply $V_1$ by the two cutoffs $\varrho(X/R_b)\varrho(Y/R_b)$, divide by $\nu$, express the result in $x=\lambda X$ and extend it periodically. Denote this field by $\Psi$. From \eqref{e:givenfields} and~\eqref{e:rates},
\begin{equation}\label{e:smallfield}
 \|\Psi\|_{C^m}\le Q^{C_m}e^{-c_1 L}.
\end{equation}
In this subsection $\mathcal F$ uses the cutoff velocity, the shear $\widehat B$ and the prescribed field $\Phi+\Psi$.

Consider the graph
\[
 Z=Z_b+Z_p
\]
on the long cylinder, repeating the short-period solution of Section~\ref{s:pure} exactly $N$ times. We claim that
\begin{equation}\label{e:refresidual}
 \|\mathcal F(Z)-Z_s\|_{W_*,H^m}\le D^{-1/5}.
\end{equation}
Here and below take sufficiently many additional fixed derivatives in the constructions of $Z_b,Z_p$. We give the details of this estimate. On $\cI$ use $\omega$ and on $\cJ$ we can use the stronger unweighted norm for this particular bound.

First subtract the equation for $Z_b$ with $\Phi$ and the equation for $Z_p$ with the full velocity and no prescribed field. The error of the former and the contribution of $\Psi$ cost, in the indicated norms, at most
\[
 Q^{C_m}\sqrt N\, e^{\alpha L}\big(e^{-\cM'}+e^{-c_1 L}\big).
\]
Every other term of the difference contains a factor of $Z_p$. More precisely, the self-induced terms with the same cutoff, after subtracting the two separate velocities, contain a factor of each graph, since the flat graph has zero right hand side. This follows from the multilinear expansion in Lemma~\ref{l:kernel}. The change of the self-induced right hand side from the full kernel to $K_d$ at $Z_p$ is bounded by $Q^{C_m}\|Z_p\|_{C^{m+2}}/d$ in $C^m$, for the same reason and the tail estimate in that lemma. The full kernel on the repeated function is exactly the one for the short period, as is clear from the multiplier. The shear term leaves only the two cross products in $(Z_b+Z_p)(Z_b+Z_p)_x$. The change in the prescribed terms involving $\Phi$ is bounded by $C_m(1+\lambda)\|\Phi\|_{C^{m+1}}\|Z_p\|_{C^{m+1}}$, with the bounds on the graphs understood. We obtain a pointwise $C^m$ bound for all these remaining terms by
\begin{equation}\label{e:cross}
 Q^{C_m}\big(D^{-9/10}+d^{-1}\big)\|Z_p\|_{C^{m+2}} .
\end{equation}
For large $\lambda$ on $\cI$ the expansions apply by Remark~\ref{r:period}, since the two graphs are smaller than every inverse power of $Q$ there. On $\cJ$ the change of horizontal variable costs a bounded factor.

By \eqref{e:pureearlier} the factor $\|Z_p\|_{C^{m+2}}$ in \eqref{e:cross} includes the weight $\omega$ on $\cI$. On $\cJ$ it is bounded by $C_m r(s)$ by \eqref{e:purelater}. Converting the uniform bounds to $H^m$ on the cylinder costs at most $C_m\sqrt N\le C_m D^{3/5}$. Thus the total cost of \eqref{e:cross} in the stated norms is at most $Q^{C_m} D^{-3/10}$. This proves \eqref{e:refresidual}. Notice that the use of the actual time dependent coefficients in the construction of $Z_p$ was important. An error of order $1/Q$ on each period would have been too large after multiplication by $\sqrt N$.

On $\cI$ the bounds \eqref{e:earlyreference} hold. On $\cJ$ use $Z^{(1)}=rZ_1$ in \eqref{e:reference}. The remaining part is bounded in $C^{m+2}$ by $Q^{C_m}D^{-9/10}+C_m L^{-10}r_0\le L^{-28}$, using the higher fixed orders in \eqref{e:purelater}. The prescribed fields and $\lambda-\lambda_f$ satisfy the other bounds by \eqref{e:freeze} and Lemma~\ref{l:slow}. We can therefore apply Lemma~\ref{l:join} and the iteration \eqref{e:iterate}, with $b=D^{-1/10}$ for the radius of the ball. Indeed in this case
\[
 K_m\le Q^{C_m},\qquad d_0\le D^{-1/5},\qquad
 M_0=\exp((\log Q)^2)=D^{o(1)}.
\]
All the smallness conditions of Section~\ref{s:nonlinear} follow from \eqref{e:separations}. We obtain an exact solution of the graph equation on the long cylinder,
\begin{equation}\label{e:fullgraph}
 Z_+=Z_b+Z_p+f,\qquad \|f\|_{W_*,H^m}\le D^{-1/10}.
\end{equation}
The corrections solve the equation on the whole interval and their traces agree at $s_e$. We can require any fixed finite order in \eqref{e:fullgraph}. Since the Sobolev embedding on the cylinder is uniform in $N$, we deduce at every required fixed order $i$
\begin{equation}\label{e:fullbounds}
 \begin{split}
 \|Z_+(s)-Z_b(s)\|_{C^i}&\le
       \omega(s)(Q^{C_i}r_e+C_i D^{-1/10})\qquad(s\in\cI),\\
 \|Z_+(s)-r(s)Z_1\|_{C^i}&\le C_i L^{-10}r(s)+D^{-1/12}
                                      \qquad(s\in\cJ).
 \end{split}
\end{equation}

Use \eqref{e:graph} to define $W_+(t,X,Y)$ from $Z_+(s,\lambda X,y)$ for $t\ge t_0$. It takes values in $[0,1]$, is one for $|Y|\le1/2$ and zero for $|Y|\ge 2$. The near kernel fits in the cylinder and the equation \eqref{e:one} holds on the required box by \eqref{e:latefield}, since $\Psi$ agrees exactly with $V_1/\nu$ there. At $t=t_0$ we have
\begin{equation}\label{e:tinymatch}
 \|W_+(t_0)-W_e(t_0)\|_{C^i(\{|X|\le R_b/3\})}
 \le e^{-\alpha L/2}.
\end{equation}
Indeed use \eqref{e:slowmatch}, \eqref{e:fullbounds} and $\omega(s_0)=e^{-\alpha L}$, allowing a factor $Q^{C_i}$ in returning to physical derivatives in $X$. Inverting $y\mapsto y+Z$ costs bounded factors using a few additional derivatives and $1+Z_y\ge1/2$.

\subsection{Returning to time zero}

We now work on the whole $(X,Y)$ plane on $[0,t_0]$. The function $W_e$ is the one from Lemma~\ref{l:slow}. Extend $V_1$ by multiplying by the same cutoffs as above, without division by $\nu$, and call the result $V^1$. It has $C^m$ norm at most $C_m e^{-c_1 L}$ and $H^m$ norm at most $e^{-c_1 L+C_m l}$.

Take a correction $u$ with terminal data
\[
 u(t_0)=\varrho(4X/R_b)\big(W_+(t_0)-W_e(t_0)\big).
\]
At this time $W_e+u$ is a convex combination of the two scalars and agrees with $W_+$ for $|X|\le R_b/8$. By \eqref{e:tinymatch}, its correction $u(t_0)$ has $H^m$ norm at most $e^{-\alpha L/2+C_m l}$. We solve backwards
\begin{equation}\label{e:backscalar}
 \begin{split}
 \mathcal T u&=-(V^1+\nu K_d u)\cdot\grad W_e,\\
 \mathcal T&=\cA+(V^e+V^1+\nu K_d(W_e+u))\cdot\grad .
 \end{split}
\end{equation}
All derivatives in this subsection are in $X,Y$.

\begin{lemma}\label{l:backscalar}
For every fixed $m\ge6$, if $L$ is large enough, \eqref{e:backscalar} has a solution on the whole interval with
\[
 \sup_{0\le t\le t_0}\|u(t)\|_{H^m(\R^2)}\le e^{-c_3 L}
\]
for a fixed $c_3>0$ independent of $m$.
\end{lemma}

\begin{proof}
Local existence in either direction follows by the usual iteration for a transport equation. One can first remove the linear vector field by its linear flow, which is invertible and bounded together with its inverse at each fixed $L$. In these variables $K_d$ is still bounded on $H^m$ locally uniformly in time, by conjugation and \eqref{e:riesz}. The given velocity and its derivatives are bounded, and the given source $V^1\cdot\grad W_e$ is in $H^m$. Solve linear transport equations with the velocity of the preceding iterate. The differentiated energy inequality gives a common interval on a bounded ball of $H^m$, and the difference equation gives contraction one derivative lower. We get continuation as long as the $H^m$ norm stays bounded. The issue is a bound uniform as $L$ increases.

In the original variables define
\begin{equation}\label{e:scalarnorm}
 \begin{gathered}
 G_*=\max_{[0,t_0]}g,\qquad A(t)=g(t)^2/G_*^2,\qquad
 C_0(t)=Q^{-610}\max_{0\le t'\le t} A(t'),\\
 D_{ij}=A^i C_0^j\partial_X^i\partial_Y^j,\qquad
 \cN(t)=g(t)^{-1}\left(\sum_{i+j\le m}\|D_{ij}u\|_2^2\right)^{1/2}.
 \end{gathered}
\end{equation}
Both $A,C_0$ are at most one and bounded below by $e^{-Cl}$. Also
\[
 C_0/A\le Q^{-610}L^2,\qquad A/C_0\le Q^{610},\qquad
 A'/A=2\chi,\qquad C_0'\ge0 .
\]
The last weight, a running maximum times a constant, is absolutely continuous. Its use avoids a loss from any decrease of $g$ during the earlier part of the motion.

Commuting $\cA$ through $D_{ij}$, the term $-2i\chi D_{ij}u$ cancels the derivative of $A^i$. The term $j(C_0'/C_0)D_{ij}u$ has the favorable sign when integrating backwards. The divergence $2\chi$ of the affine velocity cancels the derivative of $g^{-2}$ in the squared norm. The remaining affine commutator is $-j b_*(C_0/A)D_{i+1,j-1}u$. Integration by parts can first be made with cutoffs on large balls, since the linear growth of the affine field is compensated by the derivative of the cutoff.

For a given bounded vector field $V$, the commutators and divergence cost at most
\[
 C_m(1+A/C_0+C_0/A)\|V\|_{C^m}
\]
in logarithmic rate. Indeed a differentiated coefficient receives at least one weight, and the gradient of $u$ loses just one. In particular we lose only the \emph{first power} of the ratio of the weights, whatever the order of differentiation. Also
\[
 \|K_d W_e\|_{C^m}\le C_m(1+\log d)\|W_e\|_{C^{m+1}},
\]
by subtracting the value at the point in the unit disk and integrating the absolute value of the kernel outside the disk. The term $\nu K_d u\cdot\grad W_e$ on the right of \eqref{e:backscalar} costs at most $C_m\nu\cN$, since $D_{ij}$ commutes with the convolution and the weights on the known factor are bounded by one. In the quadratic term use the divergence free property of $K_du$ for the undifferentiated transport and the ordinary $H^m$ commutator bound $C_m\nu\|u\|_{H^m}^2$ for the rest. Conversion to $\cN$ costs at most $e^{C_m l}$.

It follows that
\begin{align}
 -\cN'&\le a_m(t)\cN+\nu e^{C_m l}\cN^2+e^{-c_1 L+C_m l},\label{e:backineq}\\
 a_m(t)&=C_m\left[|b_*|C_0/A+
 Q^{610}\left(\nu(1+\log d)+\|V^e\|_{C^m}+\|V^1\|_{C^m}\right)\right].\notag
\end{align}
We have $\int_0^{t_0}a_m\dd t=o(1)$ by \eqref{e:tinyself}, Lemma~\ref{l:slow} and $T,|b_*|\le Q^{100}$. The final norm is at most $e^{-\alpha L/2+C_m l}$. Since $l/L\to0$, a bootstrap in \eqref{e:backineq} below $e^{-\alpha L/4}$ closes, and the conversion back to the ordinary Sobolev norm proves the assertion, for instance with $c_3=\alpha/8$.
\end{proof}

\subsection{Keeping the exact range of the scalar}

By \eqref{e:backscalar}, $\mathcal T(W_e+u)=\mathcal E_e$. We could use $W_e+u$ for most of our estimates. However, we used the sign of $q_j-1$ in the proof of Lemma~\ref{l:oldmass}. We therefore solve one more \emph{linear} transport problem with the velocity in \eqref{e:backscalar}, which is now known,
\[
 \mathcal T W=0,\qquad W(t_0)=W_e(t_0)+u(t_0).
\]
It follows that $0\le W\le1$ everywhere. The error $e=W_e+u-W$ satisfies $\mathcal T e=\mathcal E_e$, $e(t_0)=0$, and
\begin{equation}\label{e:passive}
 \sup_{0\le t\le t_0}\|e(t)\|_{C^i}\le e^{-\cM'/2}
\end{equation}
at every required fixed order. Indeed estimate along trajectories using the same $D_{ij}$ as in \eqref{e:scalarnorm} with the supremum norm. The cancellation for the dilation and the sign of the running maximum are unchanged. There is no divergence term or factor $g^{-1}$. The commutator rate is at most the one in \eqref{e:backineq} plus $C_i Q^{610}\nu\|u\|_{H^{i+2}}$ by \eqref{e:riesz} and Sobolev embedding. Use Lemma~\ref{l:backscalar} at this higher order and \eqref{e:slowearly} for the source. Conversion of the weights costs $e^{C_i l}$, which is absorbed by the size of $\cM'$.

The vertical displacement along this transport on the whole interval is $o(1)$, by \eqref{e:tinyself}, the bound on $K_d W_e$ and Lemma~\ref{l:backscalar}. Thus the support of $W$ is in $|Y|<5/2$ and its value is one on $|Y|\le 1/3$, taking $\gamma$ smaller if necessary. In the equation for $W$ we can replace $K_d(W_e+u)$ by $K_d W$ at a cost at most $C\nu(1+\log d)\|e\|_{C^1}\|\grad W\|_\infty$. We can also use $V_0,V_1$ on the box of interest by \eqref{e:earlyfield} and the definition of $V^1$. Thus \eqref{e:one} holds on the earlier interval.

For $t\ge t_0$ define $W=W_+$. The two definitions agree at $t_0$ on $|X|\le R_b/8$, which includes the whole region required in Proposition~\ref{p:one} with room for the cutoff convolution. Restrict the result to the square in that proposition. By \eqref{e:fullbounds}, even allowing for factors of $\lambda$ in horizontal derivatives, the spatial gradient is uniformly bounded on the late intervals. On $\cI$ this uses that $r_e$ is smaller than every inverse power of $Q$. On the earlier interval use Lemmas~\ref{l:slow} and~\ref{l:backscalar} and \eqref{e:passive}. The reflection symmetries have been preserved at every step.

\subsection{Estimates in the gap}

For the compact shear let $\beta_0=U'(0)>0$. At $|Y|\le3\gamma$ the difference of the velocity from the flat one can be estimated by an integral separated from the singularity. For example, if $\theta_Z$ is the scalar of a small graph, then
\begin{equation}\label{e:gapest}
 \|K_d(\theta_Z-b)\|_{C^1(\{|Y|\le3\gamma\})}
       \le C\|Z\|_\infty.
\end{equation}
Indeed the difference is bounded by $C\|Z\|_\infty$, has bounded vertical support separated from this gap, and the kernel and its first derivatives are integrable there in the lifted horizontal variable. The estimate also holds for scalar differences with the same support property. The vertical velocity of the flat shear is zero. Its horizontal velocity and derivative differ from those for the full kernel by $O(1/d)$. On the early interval $W$ is within $Q^C D^{-9/10}+C e^{-c_3 L}$ of $b$ in the uniform norm. On $\cI$ the right hand side of \eqref{e:gapest} is smaller than every power of $Q^{-1}$ by \eqref{e:fullbounds}. These facts give the assertion about $A$ before $s_e$.

On $\cJ$ the difference from the first harmonic graph has size at most $C L^{-10}r(s)+D^{-1/12}$ by \eqref{e:fullbounds}. Using \eqref{e:saddlesign}, \eqref{e:freeze} and \eqref{e:gapest} gives
\[
 A_{21}=r(s)\lambda_f^2 G_{\lambda_f}(pF)(0)+
 O\big(r(s)^2+L^{-10}r(s)+D^{-1/12}+L^C/Q\big)
\]
where $F$ is as in \eqref{e:firstharmonic}. The diagonal entries are $O(r(s))+O(L^{-100})$ and $A_{12}=\beta_0+O(r(s))+O(L^{-100})$. By \eqref{e:saddlepositive} these bounds imply \eqref{e:matrixwave}.

For the derivative of $A$, work in the fixed phase $x=\lambda X$ on the last interval. From \eqref{e:graphflow}, \eqref{e:fullbounds} and \eqref{e:freeze},
\[
 \|(Z_+)_s\|_{C^1}\le C L^{-22}
 \quad(-2\tau L^{12}\le s\le0).
\]
Here we use that the flat profile has zero graph velocity and that the prescribed fields are small in the required spatial norms. In the integral for $A$ subtract the constant one near the origin, or equivalently separate off the flat scalar and use $\theta_{Z_+}-b$. For this difference the kernel is integrated away from the singularity on a strip of bounded height. In the change of variables $X=x/\lambda$ a $\lambda$ derivative of the kernel including the Jacobian has an integrable bound there, uniformly for $\lambda$ in the fixed compact range of \eqref{e:freeze}. Indeed the factor $X$ is accompanied by a kernel derivative, also at the cutoff. We obtain $|\partial_s A|\le C L^{-22}$, with no derivative of the exterior fields.

The contribution of the prescribed fields to \eqref{e:drift} is $o(1)$ by \eqref{e:givenfields}. For the self-induced part up to $t_0$ we already proved the stronger displacement bound. On the later intervals use $\dd s=\nu\dd t$, \eqref{e:gapest} and \eqref{e:fullbounds}. We have $|\cI|\le Q^2$ and
\[
 \int_\cJ r(s)\dd s\le r_0/h\le C L^{-10}.
\]
This proves \eqref{e:drift} for sufficiently large $L$.

\subsection{The initial value and continuity}

At $t=0$, by Lemma~\ref{l:backscalar} and \eqref{e:passive}, the difference $W(0,X,Y)-b(Y)$ is at most $e^{-c_3 L/2}$ in any prescribed fixed number of derivatives on the whole plane, using the early definition of $W$. Multiply $W(0,X,Y)$ by $\varrho(4X/R_b)$ and convolve it with a nonnegative even smooth mollifier of integral one and radius $e^{-4\cM}$ in $(X,Y)$. Return to $z=w(X,Y)^t$ and extend by zero on the torus. This gives the function $q^0$ of Proposition~\ref{p:one}. The support and plateau have the stated margins and the cutoff is one on a neighborhood of $\Omega_{2D}(0)$. The uniform Lipschitz bound gives the required initial accuracy. Mollification preserves the uniform derivative bounds through the orders imposed above and gives bounds at every higher order depending only on the step. More precisely the constants $C_i$ in \eqref{e:initialbounds} can be fixed from the derivatives of the single function $b$ and the cutoff, by taking the threshold for each order sufficiently large.

We finish by checking continuity of the output. For the graph constructions this was proved in Sections~\ref{s:passage}--\ref{s:slow}. For \eqref{e:backscalar} one can remove the affine flow as in the local existence argument. On a fixed step the conjugated convolution operators are uniformly bounded and converge strongly on every $H^i$ under convergence of the linear changes of variables, by Plancherel and the bounded multiplier of $K_d$. Here one uses the continuity of the multiplier of the cut off kernel, including at zero. The known fields after composition with the linear flow converge locally uniformly with the necessary derivatives and are uniformly bounded in those orders on the whole plane.

For clarity, subtract the equations in the new variables and estimate the difference one order below the controlled order $m$. In every term with a difference of coefficients we can put the \emph{limiting} solution in the other factor. For example, if $V_n\to V$ locally with the above bounds, then $(V_n-V)\cdot\grad u\to0$ in $H^{m-1}$ for fixed $u\in H^m$, by dominated convergence. We use the same argument for multiplication by derivatives of $W_e$ against the convolution of $u$, using also strong convergence of the convolution operators. The source containing $V^1$ has uniformly bounded support at this fixed step. The transformed terminal data converge in $H^{m-1}$ by the cutoff in their definition. After identifying the time intervals, the resulting errors tend to zero in $L^1$ in time by dominated convergence. The transport estimate now gives continuity of $u$ in $H^{m-1}$. The linear transport defining $W$ has the same property in the required uniform norms on compact sets by the equation for the trajectories. The joining time varies continuously, and the definitions agree there on a neighborhood of the region used to compute $A$. Its kernel after subtraction of the constant is separated from zero. The final convolution at a fixed radius gives continuity in every derivative for $q^0$.

All the powers in \eqref{e:scales}, \eqref{e:boxes} and the definition of $t_0$ are independent of the order of differentiation. The linear estimates at any finite collection of orders require only fixed powers of $Q$ on $\cI$ and fixed powers of $L$ on $\cJ$. We first choose the orders, then the degree in Lemma~\ref{l:series}, and finally the lower bound on $L$ for these orders. This permits the choice of $m_j\to\infty$ made in Section~\ref{s:fixedpoint}. The constants in the stretch estimates depend only on the two fixed profiles with their small parameter ranges. This completes the proof of Proposition~\ref{p:one} and of Theorem~\ref{t:main}.

\section*{Notation}\label{s:index}

\begingroup\small
We collect here some of the notation used in different parts of the paper. The index $j$ refers to the strip under consideration. When there is no possibility of confusion we omit this index.

\medskip
\noindent\emph{The motion of the strip.}
\begin{itemize}
\item $L=L_j$, $l=L_{j-1}$, $Q=Q_j$, $H=H_j$, $H_p=H_{j-1}$. The sequences are given in \eqref{e:scales}. The matrix $M_j^o$ at the fixed point has size of order $H$ at time $T$.
\item $M=M_{j-1}$ is the matrix for the preceding strips. The matrices $\widehat M_j$, $M_j^o$ and $M_j$ are the prediction for the new matrix, its measurement and the one used to proceed to the next strip. See \eqref{e:newmatrix} and \eqref{e:measured}.
\item $g=|Fe_1|$, $R=g(T)$, $\chi=\dot g/g$. The frame $O$ and the shear $b_*$ are given in \eqref{e:frame}. The approximation $b_0$ to $b_*$ satisfies \eqref{e:nominal}.
\item $w=w_j$ is the initial width, $\delta=w/g$ the width at time $t$, $a=Hw/R$ the amplitude and $\nu=a/\delta$ the factor in the change of time. We use $X,Y,s$ as in \eqref{e:coords} and $x=\lambda X$ as in \eqref{e:phase}. The two shear coefficients in these variables are $\widehat B=b_*/\nu$ and $B=b_0/\nu$.
\item $K_d$ is the velocity operator defined in \eqref{e:near}. The lengths $D,D_*,d,d_1$ and the number $\cM$ are given in \eqref{e:boxes}. The rectangles $\Omega_\xi$ are defined in \eqref{e:rect}.
\item $q_j$ is transported by the solution of \eqref{e:main} starting from $q_j^0$. We compare it to $W$ of Proposition~\ref{p:one}. The three terms in \eqref{e:three} give the contributions of the older strips, of strip $j$ and of the younger strips to the scalar up to a constant.
\end{itemize}

\medskip
\noindent\emph{The equation for the level sets.}
\begin{itemize}
\item $b$ is the unperturbed scalar, $p=-b'$, $\varphi=\sqrt{|p|}$, $\sg=\sign y$, $E=\supp p$. The graph $Y=y+Z(s,x,y)$ has label $y\in E$. Its equation is \eqref{e:graphflow}.
\item $k\in N^{-1}\Z$ is a horizontal frequency in $x$, and $\kappa=\lambda |k|$. We take $N=1$ for the wave in Section~\ref{s:pure} and $N=\lceil D^{6/5}\rceil$ in Sections~\ref{s:slow} and~\ref{s:finish}.
\item $\cD,\cK$ are the operators in \eqref{e:pair}. The sign of the bottom $\Delta$ of the spectrum of $\cD/(1+B)$ determines stability. The vectors $q,P$ are normalized in \eqref{e:critical}. When $\Delta<0$ the growing solution has rate $\sigma=\kappa z$. We use $\sigma_f(k)=\sigma(\lambda_f|k|,0)$, with $\sigma_f=0$ on the stable modes and at zero.
\item $\mu,h,r,S,\cI,\cJ$ are defined in \eqref{e:intervals}. The time weights are $\omega$ in \eqref{e:earlyweight} and $\Omega(s)=\exp(h(s-s_e))$ on the last interval. We write $W_*$ for the weight on their union.
\item $\mathcal P$ is the projection onto the growing direction at the final parameters on the set $\mathcal A_+$ of horizontal frequencies. The map $\mathcal Z$ in \eqref{e:lift} takes these coefficients back to graph displacements. We use $\mathcal A_+=\{k:\sigma_f(k)>h\}$ in Lemma~\ref{l:join}, and $\mathcal A_+=\{-1,1\}$ on $\cI$ in Section~\ref{s:pure}.
\item $Z^a$ is the polynomial of Lemma~\ref{l:series}, $Z_p$ the solution on the short period, $Z_e,Z_b$ the two slowly varying graphs of Lemma~\ref{l:slow}, and $Z_+=Z_b+Z_p+f$ the solution on the long cylinder in \eqref{e:fullgraph}.
\end{itemize}
\endgroup

\end{document}